\documentclass[10pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,array}
\usepackage[a4paper,hcentering,textwidth=174mm,textheight=262mm,headsep=12pt,footskip=14pt]{geometry}
\usepackage{xcolor}
\definecolor{MarkovLinkBlue}{RGB}{0,0,255}
\definecolor{MarkovCiteRed}{RGB}{255,0,0}
\usepackage{etoolbox}
\usepackage{indentfirst}
\usepackage[pdfencoding=auto,colorlinks=true,linkcolor=MarkovLinkBlue,citecolor=MarkovCiteRed,
  urlcolor=MarkovCiteRed,linktoc=all]{hyperref}
\hypersetup{pdftitle={On the Generalized Markov Uniqueness Conjecture},pdfauthor={Zerui Lu and Qiyue Tang}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\DeclareMathOperator{\ord}{ord}

\allowdisplaybreaks[2]

\makeatletter
\pretocmd{\@setauthors}{\color{black}}{}{\PackageError{markov-layout}{Author color patch failed}{}}
\patchcmd{\@maketitle}{\global\topskip42\p@}{\global\topskip32\p@}{}{\PackageError{markov-layout}{Top spacing patch failed}{}}
\patchcmd{\@setauthors}{\@topsep30\p@}{\@topsep24\p@}{}{\PackageError{markov-layout}{Author spacing patch failed}{}}
\patchcmd{\@setabstracta}{\skip@20\p@}{\skip@17\p@}{}{\PackageError{markov-layout}{Abstract spacing patch failed}{}}

\patchcmd{\@maketitle}{\dimen@34\p@}{\dimen@15\p@}{}{\PackageError{markov-layout}{Title spacing patch failed}{}}
\patchcmd{\@starttoc}{\addvspace{32\p@\@plus14\p@}}{\addvspace{12\p@\@plus4\p@}}{}{\PackageError{markov-layout}{Contents spacing patch failed}{}}
\def\l@section{\@tocline{1}{0pt}{1pc}{1.7em}{\fontsize{9}{10}\selectfont\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{2pc}{2.5em}{\fontsize{8.5}{9.15}\selectfont}}
\patchcmd{\@tocline}{\hfil\hbox to\@pnumwidth}
  {\ifnum#1=2\relax
    \begingroup\color{black}\setbox\z@=\hbox to 0.75em{\hss\normalfont.\hss}\leaders\copy\z@\hskip 0pt plus 1fill\relax\endgroup
  \else\hfil\fi\hbox to\@pnumwidth}
  {}{\PackageError{markov-layout}{Contents leaders patch failed}{}}
\patchcmd{\subsection}{\z@}{\parindent}
  {}{\PackageError{markov-layout}{Subsection indentation patch failed}{}}
\def\@setaddresses{\par
  \nobreak \begingroup
\footnotesize
  \def\author##1{\nobreak\addvspace\bigskipamount}%
  \def\\{\unskip, \ignorespaces}%
  \interlinepenalty\@M
  \def\address##1##2{\begingroup
    \par\addvspace\bigskipamount\indent
    \@ifnotempty{##1}{(\ignorespaces##1\unskip) }%
    {\scshape\ignorespaces##2}\par\endgroup}%
  \def\curraddr##1##2{\begingroup
    \@ifnotempty{##2}{\nobreak\indent\curraddrname
      \@ifnotempty{##1}{, \ignorespaces##1\unskip}\/:\space
      ##2\par}\endgroup}%
  \def\email##1##2{\begingroup
    \@ifnotempty{##2}{\nobreak\indent\emailaddrname
      \@ifnotempty{##1}{, \ignorespaces##1\unskip}\/:\space
      \ttfamily\href{mailto:##2}{\textcolor{MarkovLinkBlue}{##2}}\par}\endgroup}%
  \def\urladdr##1##2{\begingroup
    \def~{\char`\~}%
    \@ifnotempty{##2}{\nobreak\indent\urladdrname
      \@ifnotempty{##1}{, \ignorespaces##1\unskip}\/:\space
      \ttfamily##2\par}\endgroup}%
  \addresses
  \endgroup
}
\apptocmd{\@adjustvertspacing}{%
  \abovedisplayskip=.85\abovedisplayskip
  \belowdisplayskip=.85\belowdisplayskip
  \abovedisplayshortskip=.85\abovedisplayshortskip
  \belowdisplayshortskip=.85\belowdisplayshortskip
}{}{\PackageError{markov-layout}{Display spacing patch failed}{}}
\AtBeginDocument{\normalsize}
\makeatother
\begin{document}
\title{On the Generalized Markov Uniqueness Conjecture}
\author{Zerui Lu}
\address{Dalian University of Technology, Dalian 116024, Liaoning, China}
\email{2479225756@qq.com}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\date{December 23, 2026}
\begin{abstract}
We prove that every sufficiently large $k$-Markov number is the largest entry of a unique nondecreasing $k$-Markov triple. The bound $m\ge 2^{2^{2^{70}}}$ is independent of the nonnegative integer $k$.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}\label{sec:intro}

For a nonnegative integer $k$, put $c=3(k+1)$. A \emph{$k$-Markov triple}
is a positive integral solution of
\begin{equation}\label{eq:gen}
 a^2+b^2+m^2+k(ab+am+bm)=cabm.
\end{equation}
We order the entries so that $a\le b\le m$. Let $r_k(m)$ count the pairs
$(a,b)$ in this ordering. We call $m$ a \emph{$k$-Markov number} if
$r_k(m)>0$. Descent shows that every entry of a triple occurs as the
maximum of some triple.

\begin{conjecture}[Gyoda--Maruyama {\cite[Conjecture 1.8]{GM}}]\label{conj:main}
Every $k$-Markov number $m$ satisfies $r_k(m)=1$.
\end{conjecture}

For $x>0$ and integers $j\ge0$ write
\[
 T_0(x)=x,\qquad T_{j+1}(x)=2^{T_j(x)},\qquad Z=2^{900\cdot10^{18}}.
\]
We use natural logarithms unless a base is indicated.

\begin{theorem}\label{thm:main}
If $r_k(m)\ge2$, then
\[
 m\le \bigl(3(k+1)\bigr)^Z,\qquad
 \log(1+k)\le Z^{1/4},\qquad
 \max\{k,m\}<T_3(70).
\]
\end{theorem}

Thus one threshold for the maximum works for every $k$. For
$k>\exp(Z^{1/4})-1$ the conjecture holds for all $m$.

\subsection{The classical equation}
Markoff encountered the equation with $k=0$ in his study of minima of
indefinite binary quadratic forms \cite{Mar79,Mar80}. His descent
\cite[pp.~397--398]{Mar80} generates the triples from $(1,1,1)$ by
permutations and exchanges of the two roots in one coordinate. In 1913
Frobenius considered the orbits obtained by fixing one coordinate $m$
and allowing exchanges and permutations of the other two
\cite[pp.~461, 474]{Fro}. To see the connection with
Conjecture~\ref{conj:main}, order the other entries as $x\le z$.
If $z>m$, exchanging $z$ decreases the maximum, whereas
$3mz-x\ge2z$. Once $z\le m$, either exchange gives an entry larger
than $m$, since the product of the two roots exceeds $m^2$. Each orbit
therefore contains exactly one ordered pair with both entries at most
$m$. For the history of the problem see \cite{Aig}.

Congruences give uniqueness in several cases. Baragar
\cite[Theorem 0.1]{Bar} treated maxima for which one of
$m,3m-2,3m+2$ is a prime, twice a prime or four times a prime.
For primes and prime powers see also \cite{Sch,But,LT}.
Zagier \cite{Zag} counted triples up to a bound $X$ on the maximum.
He obtained an asymptotic of the form $C_0(\log X)^2$ with $C_0>0$.
Chen \cite[Theorem 1.1]{Che} obtained the same asymptotic for the
number of distinct maxima. Doan \cite[Theorem 1]{Doa} gave an explicit
bound on each repeated maximum. Fang and Tang obtained
$T_3(150)$ in \cite{FT}. Fang, Li, Liao and Tang
\cite{FLLT} lowered the classical threshold to $T_3(59)$.
The labels on the descent tree and the quadratic algebras attached
to its paths vary with $k$. For instance, the discriminant of
$t^2+kt+1$ changes sign at $k=2$.

\subsection{Generalized triples}
For $k=1$, twice \eqref{eq:gen} reads
\[
 (a+b)^2+(b+m)^2+(m+a)^2=12abm.
\]
Gyoda \cite[Conjecture 1.3]{Gyo} asked the uniqueness question for
this equation. Gyoda and Matsushita \cite{GMat} interpreted root
exchanges as mutations in generalized cluster algebras and constructed
the solution tree for
\[
 x^2+y^2+z^2+k_1yz+k_2zx+k_3xy=(3+k_1+k_2+k_3)xyz
\]
with nonnegative integral parameters. The symmetry in
\eqref{eq:gen} matters. For $(k_1,k_2,k_3)=(1,2,0)$ the triples
$(1,81,17)$ and $(7,81,2)$ of \cite[Remark 10]{GMat} have the same
maximum. Indeed,
\begin{align*}
 1+6561+289+81\cdot17+2\cdot17&=8262=6\cdot81\cdot17,\\
 49+6561+4+81\cdot2+2\cdot2\cdot7&=6804=6\cdot7\cdot81\cdot2.
\end{align*}
For $(2,2,2)$, squaring the three entries gives a bijection from
classical triples to $2$-Markov triples \cite[Theorem 11]{GMat}.

For equal parameters the entries are pairwise coprime, so reduction
modulo $m>1$ gives a root $t=ba^{-1}$ of
$t^2+kt+1\equiv0\pmod m$. Gyoda and Maruyama
\cite[Theorems 1.5--1.7]{GM} used generalized Cohn matrices to prove
uniqueness for $m\notin\{1,k+2\}$ whenever this congruence has at
most two roots. They proved uniqueness for $m=p,2p$ with $p$ prime.
For $m=p^e,2p^e$ with $e\ge2$ their sufficient conditions include $k=2$,
odd $k$ with $p^2$ dividing neither $k-2$ nor $k+2$, and even $k\ge4$
with $p^2$ dividing neither $k/2-1$ nor $k/2+1$.
Chen and Huang \cite[Conjecture 7.3]{CH} restated the conjecture in
the study of mutation invariants. For orderings of the labels along
lines in the lattice parametrizing the tree see \cite{Ban,BH}.

For each fixed $k$, Tang \cite[Theorem 1.1]{Tdensity} proved that
both the number of ordered triples with $a\le b\le m\le X$ and the
number of distinct maxima are asymptotic to $C_k(\log X)^2$ for a
positive $C_k$. Their difference is
\[
 \sum_{\substack{m\le X\\ r_k(m)\ge2}}\bigl(r_k(m)-1\bigr).
\]
Each summand accounts for at least half the triples at that maximum.
Thus the proportion of triples with repeated maximum tends to zero.
Theorem~\ref{thm:main} shows that the difference is constant for
$X\ge T_3(70)$, with this range independent of $k$.

\subsection{Uniform bounds}
Tang \cite{Tfirst} gave uniform bounds in this family.
For comparison, put $A_0(x)=x$, $A_{j+1}(x)=4^{A_j(x)}$.
The relative bounds in \cite[Theorems 1.2 and 1.3]{Tfirst} have the form
$m\le c^{A_j(10^{30})}$ for $j=400,600$, respectively.
The previous version \cite{LTprev} gave
\[
 m\le c^{Z_{\rm old}},\qquad \log(1+k)\le Z_{\rm old}^{1/3},
 \qquad \max(k,m)<T_3(95),\qquad Z_{\rm old}=2^{5\cdot2^{92}}.
\]
Here the three conclusions follow with the smaller constants of
Theorem~\ref{thm:main}. In particular the set of pairs $(k,m)$
with $r_k(m)>1$ is contained in a single finite square.
For each such pair the remaining search for $a,b$ is finite, since
$(k+2)ab\le m$ by the descent below.

\subsection{Outline of the proof}
Suppose that $(a_i,b_i,m)$, $i=1,2$, are distinct representations.
Write $L=\log m$ and $h=\log c$. The first problem is to show that
$L\le Zh$. The case $k=2$ reduces by square roots to $k=0$.
For $k\ne2$ suppose that $L>Zh$. We seek rational approximations
$r_i/s_i$ to $\log a_i/L$ with controlled denominators on both sides.
For the labels $X_{r,s}$ defined in Section~\ref{sec:descent}
by root exchanges we have
\[
 \log X_{s_i-r_i,r_i}(a_i,b_i,m)
 \le |s_i\log a_i-r_iL|+2s_i h
\]
where the indices are nonnegative. A good approximation gives a
small entry from which a path of controlled length recovers $m$.
Sections~\ref{sec:descent} and~\ref{sec:conic} develop this construction
and express the reverse paths by Laurent polynomials on conics.
The use of the extreme coefficients goes back to Doan
\cite{Doa} and was developed for the symmetric family in \cite{Tfirst}.

The proof of simultaneous approximation develops the tangent and
Witt vector methods used for the classical equation in
\cite{FT,FLLT}. Sections~\ref{sec:tangent} and~\ref{sec:interp}
bound the product of the relative lengths of two independent integral
tangent vectors. For $k\ne2$ the two distinct roots of $t^2+kt+1$ govern interpolation
on the fibre at zero.

Section~\ref{sec:projection} replaces the two paths by one equation.
When both sides require a quadratic algebra, a common norm saves one
coordinate. Four coordinates suffice for the congruence lattice.
Section~\ref{sec:witt} eliminates the positive Witt components.
In Section~\ref{sec:chain}, quadratic corrections in four columns
increase the order of vanishing in ten steps. Three more steps improve
the valuation bound. Small displacements in the auxiliary coordinates
force the resulting relation to involve the original logarithms.

Section~\ref{sec:height} compares the leading terms of the two paths.
A second application of the vanishing argument, now with just two
components, forces a common leading term. The adjacent terms then
identify the paths. This gives the relative bound. In
Section~\ref{sec:param} we separate the path polynomials modulo $81$.
Retaining eight long segments controls the order of their difference
at $-1$ and hence the size of an integral root.

The arithmetic input consists of three declarations in the fixed
Lean development \cite{Lean}. We state their common specialization
in Section~\ref{subsec:input}. The internal vanishing theorem applies
with the integer base and the common denominator specified together.
This order of choice allows one of the coordinates to depend on the
base. Sutherland \cite{Sut} describes the verification of the development.

\section{Descent and polynomial labels}\label{sec:descent}

Throughout, $c=3(k+1)$ and
\[
 F(a,b,m)=a^2+b^2+m^2+k(ab+am+bm)-cabm.
\]
For two distinct representations write $(a_i,b_i,m)$, $i=1,2$, and put $L=\log m$, $h=\log c$. Write $\|J\|_1$ for the sum of the absolute values of the coefficients of a polynomial or Laurent polynomial.

\subsection{Root exchanges}
For a solution $x\le y\le z$ the monic quadratic $F(x,y,Z)$ has value
\[
 x^2+2kxy+(k+2-cx)y^2\le c(1-x)y^2
\]
at $y$. Equality with zero requires $x=y=1$, when the roots are $1,k+2$. In all other cases the second root satisfies
\[
 0<w=cxy-k(x+y)-z=\frac{x^2+kxy+y^2}{z}<y<z.
\]
Thus except at $(1,1,1)$ we have $w\le y$ and
\begin{equation}\label{eq:growth}
 (k+2)xy\le z<cxy ,
\end{equation}
since $k(x+y)+w\le(2k+1)xy$. Replacing the largest entry and reordering gives a unique descent to $(1,1,1)$. Each exchange is an integral polynomial involution preserving $F$ and the gcd of the entries. A prime dividing two entries divides the third by the equation, so the entries are pairwise coprime. Replacing a smaller entry when $z>1$ increases the maximum by the quadratic test at $z$. By \eqref{eq:growth}, a triple with maximum $k+2$ has $xy=1$, so the two initial maxima are unique and a repetition has $m>k+2$. For fixed $a,m$ the two roots in $b$ have product $a^2+kam+m^2>m^2$, so $a_1\ne a_2$.

For $k=2$ the equation reads $(a+b+m)^2=9abm$. Every prime exponent in $abm$ is even, so coprimality makes each entry a square. Positive square roots give a classical triple. Conversely, on the classical surface
\[
 (3xy-u)^2=9x^2y^2-2(x^2+y^2)-u^2 ,
\]
so squaring carries root exchanges to those for $k=2$. This equality follows by subtracting twice the classical equation and hence holds on differentiating along that surface as well.

At $(a,b,m)$ write
\[
 T=cm-k,\qquad A=2a-Tb+km,\qquad B=2b-Ta+km,\qquad
 Z_m=2m+k(a+b)-cab .
\]
Then $(A,B,Z_m)=\nabla F(a,b,m)$. For $m>k+2$,
$-B\ge((2k+1)m-k)a\ge ma$ since $2b+km\le(k+2)ma$. Similarly $-A\ge mb$, and $Z_m=m-w\ge m/2$ by \eqref{eq:growth}.

\subsection{Labels based at a representation}
The length of a vector $(r,s)\in\Z_{\ge0}^2$ is $r+s$.
Start with the ordered vectors $(1,0),(0,1)$ carrying $a,b$ and opposite entry $m$. Between two adjacent vectors insert their sum, carrying the exchange $cxy-k(x+y)-z$ of the opposite entry $z$ across the two labels $x,y$. In each subinterval the discarded endpoint is now opposite. Adjacent vectors have determinant one. In their basis a primitive interior target has positive integral coordinates. If unequal, the larger coordinate selects the endpoint to retain and decreases by the smaller one. If equal, both are one. This proves existence and uniqueness of the path to every primitive nonnegative vector. Denote its polynomial by $X_{r,s}$. For $g=\gcd(r,s)>1$ take the $g$-th power of $X_{r/g,s/g}$, and set $X_{0,0}=1$.

\begin{lemma}\label{lem:labels}
For $q=r+s>0$, $g=\gcd(r,s)$ and $\xi^2+k\xi+1=0$ we have
\begin{align}
 \deg X_{r,s}&\le q,\qquad \|X_{r,s}\|_1\le(2c)^{q-1},\nonumber\\
 X_{r,s}(X,\xi X,0)&=c^{q-g}\xi^sX^q+\text{terms of lower degree},\label{eq:edge0}\\
 \log X_{r,s}(a,b,m)&\le|q\log a-sL|+2qh.\label{eq:tiny}
\end{align}
\end{lemma}
\begin{proof}
The first opposite entry has degree one. Subsequently its vector length is the absolute difference of the endpoint lengths. The leading term on the line in \eqref{eq:edge0} therefore comes from the product. For lengths $r',s'$ the sum of coefficient norms is bounded after exchange by
$(c+2k+1)(2c)^{r'+s'-2}\le(2c)^{r'+s'-1}$, proving the algebraic assertions by induction.

For the last estimate approximate $r\log a-s\log b$ by a signed logarithm of the label within $(q-1)h$. The initial signs are $+,-$. While the opposite entry is maximal, if the right endpoint $y$ is larger, the triangle after exchange has maximum $y$, with other entries $x$ and the new label $f$. Thus $|\log y-\log x-\log f|\le h$, and the new sign is minus. The left subinterval continues descent and the right one has equal signs. When $x>y$ the new sign is plus, the right subinterval continues descent, and the left one has equal signs. At two equal endpoints both are one. The exchange from $(1,1,k+2)$ gives one, and at $(1,1,1)$ signs on the zero logarithms can be chosen equal. On a branch of ascent the signs stay equal and the new logarithm differs from the sum of the two old ones by at most $h$ by \eqref{eq:growth}. The next step retains the new maximum, so ascent persists. Errors therefore add with at most $h$ extra at each insertion. Powers multiply the error by $g$. Finally $|\log a+\log b-L|\le h$.
\end{proof}

\subsection{Elimination}
\begin{lemma}\label{lem:elim}
Suppose $J$ is an integral polynomial of total degree at most $r$ in $s$ variables.
\begin{enumerate}
\item If $J\ne0$, any integral factor $G$ satisfies
\[
 \log\|G\|_1\le\log\|J\|_1+sr\log 2+s\log(r+1).
\]
\item For two polynomials $J,H$ of total degrees $r,t$ and degrees $e,f$ in the eliminated variable, $e+f>0$, the resultant belongs to their ideal. Its total degree is at most $fr+et-ef\le rt$ and its norm is at most $(e+f)!\|J\|_1^f\|H\|_1^e$. It is nonzero if the polynomials are coprime over the fraction field of the other variables.
\item With $m,a_1,a_2$ indeterminate, form $\mathcal B(J)$ by multiplying the four evaluations of $J$ over the two choices of each root $b_i$ of $F(a_i,b_i,m)=0$. Other variables are unchanged. Then
\[
 \mathcal B(J)\in\Z[m,a_1,a_2,\ldots],\quad
 \deg\mathcal B(J)\le8r,\quad
 \|\mathcal B(J)\|_1\le4(4c)^{4r}\|J\|_1^4 .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Write $J=GH$ and denote by $\|\,\cdot\,\|_\infty$ the supremum
on the product of unit circles. Fix all variables except $z$ on their
circles. If the resulting $J$ vanishes identically, so does one factor.
Otherwise write it as $a\prod_\nu(z-\alpha_\nu)$.
Indeed a nonconstant complex polynomial has modulus tending to
infinity at infinity and hence attaining a minimum. A positive minimum,
after translation and division by the value there, would give
$1+bz^d+O(z^{d+1})$, $b\ne0$, $d>0$. Taking $bz^d$ negative real
and sufficiently small decreases the modulus. Division by the
resulting linear factor and induction give the factorization.

For every $|\alpha_\nu|\le1$ replace $z-\alpha_\nu$ by
$1-\overline{\alpha_\nu}z$, preserving the modulus on $|z|=1$.
The new constant coefficient is the average of the new polynomial
at the $(r+1)$st roots of unity, by the geometric sum. Consequently
\[
 |a|\prod_\nu\max(1,|\alpha_\nu|)\le\|J\|_\infty .
\]
The product of any coefficient of $G$ in $z$ with any coefficient
of $H$ in $z$ has modulus at most $2^r$ times the left side, by
expanding the two lists of linear factors with multiplicity.
Thus the supremum of that coefficient product in the
remaining variables is at most $2^r\|J\|_\infty$. Repeat in each variable.
Pair any coefficient of $G$ with a fixed nonzero integral coefficient
of $H$. The latter has modulus at least one, so the former has
modulus at most $2^{sr}\|J\|_\infty\le2^{sr}\|J\|_1$.
There are at most $(r+1)^s$ coefficients, giving (1).

We use primitive factors, whose coefficients have no common
nonunit factor. In $\Z$ and in a univariate polynomial ring over a
field, division with remainder gives a greatest common divisor as
a linear combination by back substitution. Thus each irreducible
dividing a product divides one factor. Repeated proper factorization
terminates by absolute value or degree and gives uniqueness.
Over a ring with unique factorization, reduction modulo each prime
shows that products of primitive polynomials are primitive.
Clearing denominators and extracting common factors makes any
factorization over the fraction field a product of primitive factors
times a scalar. For a primitive polynomial the scalar is a unit, by
comparing prime exponents in the coefficients. This proves the
factorization rule inductively in the variables.

For (2) use the determinant with rows the coefficients of $X^iJ$, $0\le i<f$, and $X^iH$, $0\le i<e$. Multiplication on the left by the adjugate gives its
determinant times the identity. Indeed each diagonal entry is
a cofactor expansion and each off-diagonal entry is the same
expansion with two equal columns. The row for the constant term
gives the ideal assertion. In any determinant term the sum of the indices taken in the two original polynomials equals
$\binom{e+f}{2}-\binom e2-\binom f2=ef$.
This gives the degree estimate, and taking absolute values gives the norm estimate. A row dependence would express $UJ=-VH$ with $\deg_X U<f$, $\deg_X V<e$. Coprimality forces $H\mid U$ and $J\mid V$, whence both vanish.

For (3) group monomials symmetric in each pair of roots $b,b'$. Unequal exponents $i>j$ give $(bb')^j(b^{i-j}+b'^{i-j})$, and equal exponents give $(bb')^j$. The sum $(cm-k)a-km$ and product $a^2+kam+m^2$ have degree at most two and norm at most $2c$. Power sums start with $2,b+b'$ and satisfy the recurrence with coefficients $b+b',-bb'$, so their norms are at most $2(4c)^i$ at index $i$. Each original root degree at most doubles. The product before grouping has degree at most $4r$ and norm at most $\|J\|_1^4$, giving the assertions.
\end{proof}

\section{Reversing the path on a conic}\label{sec:conic}

Fix a primitive label $u=X_{r,s}(a,b,m)$, $q=r+s$. For $q=1$ the
reverse path is empty. Take $x=m$ and let $y$ be the remaining entry
of the triple. For $q>1$ let $x,y$ be the parents of $u$ and reverse
the insertion path, first exchanging $u$ and then successively
exchanging the entry opposite the preceding interval. No step undoes
the previous step. In both cases assign $x,y$ the vectors $(1,0),(0,1)$
and each new entry the sum of the two retained vectors.

The final vector, attached to $m$, has length $q$. This is immediate
for the empty path. For a nonempty path let $v,w$ be the original
parent vectors in order. Each reverse step before the last subtracts
one endpoint vector from the other. In the basis $v,w$ the two
endpoints have sign patterns $(+,-),(-,+)$ allowing zeros, so
subtraction adds the absolute values in each position. At the final
exchange the difference of the two original unit vectors is $(1,-1)$,
whose coordinates in the basis $v,w$ are the length of $w$ and the
negative length of $v$, by determinant one. Thus the absolute
coordinates record exactly the new sum rule and their sum is the
length of $v+w$. If $x=y$, both are one, giving $m\le c^{q-1}$ by
induction from the upper bound for each exchange. Hence for $L>qh$
we may order $x,y$ so that $x>y$, interchanging the two vector
coordinates if necessary. Write the final vector as $(q-p,p)$ with
$0<p<q$ for a nonempty path and $p=0$ for $q=1$. It is primitive
and determines the path by the subtraction rule of Section~\ref{sec:descent}.

\begin{lemma}\label{lem:conic}
Put $(k',\nu)=(2,2)$ for $k=0$ and $(k,1)$ otherwise. Set $c'=3(k'+1)$,
\[
 b^0=c'u^\nu,\quad C=b^0-k',\quad U=c'x^\nu-k',\quad V=c'y^\nu-k',
 \quad K=k'(k'+2),\quad I_0=k'^2(2k'+3).
\]
For $L>qh$ define
\begin{align*}
 S&=\sqrt{C^2-4},& \lambda&=(C+S)/2,& h_0&=K/(C-2),\\
 P&=\frac{(C+k')^2(C+k'^2-2)}{(C-2)^2(C+2)},&
 z&=\frac{\lambda(U-h_0)-(V-h_0)}S,& D_0&=(C-2)^2(C+2).
\end{align*}
Then $P>1$ is strictly decreasing in $C$ for fixed $k'$, and
\begin{equation}\label{eq:conic}
 U=h_0+z+P/z,\qquad V=h_0+\lambda^{-1}z+\lambda P/z,\qquad
 zz^*=P,\qquad z/\sqrt P>\sqrt\lambda ,
\end{equation}
where $*$ is conjugation in $\Q(\lambda)$. We have $D_0z\in\Z[\lambda]$. Replacing $z$ by $Z$ in these formulas and performing the reversed exchanges gives a Laurent polynomial $L_i(Z)$ for representation $i$ with
\begin{equation}\label{eq:path}
 L_i(z)=c'm^\nu-k',\quad
 D_0^q L_i\in\Z[\lambda][Z,Z^{-1}],\quad
 \|L_i\|_1\le(b^0)^{9q-1},\quad
 \nu L\le q\log z+10q\log b^0 .
\end{equation}
The norm bound holds at both embeddings. In $L_i(\sqrt P\,T)$ the coefficients at exponents $\pm q$ and $\pm(q-1)$ are respectively $A_\pm$ and $A_\pm R_\pm$, where
\begin{equation}\label{eq:edges}
 A_\pm=P^{q/2}\lambda^{\mp p},\qquad
 R_\pm=\frac{h_0}{\sqrt P}(q-p+p\lambda^{\pm1}).
\end{equation}
\end{lemma}
\begin{proof}
The squaring identity of Section~\ref{sec:descent} allows the same exchanges with parameter $k'$ throughout. Multiplication of the equation by $c'^2$ and substitution of the three shifted coordinates gives
\[
 U^2+V^2+C^2-UVC+K(U+V+C)+I_0=0,
\]
so the exchange of $C$ is $UV-K-C$. We have $C\ge2k'+3\ge5$, $U>V\ge2k'+3>h_0>0$. Since $(C-1)^2<C^2-4<C^2$, $\lambda$ is a real quadratic unit with conjugate $\lambda^{-1}$. The identity
\[
 (C-2)(C^2+KC+I_0)+K^2=(C+k')^2(C+k'^2-2)
\]
gives, upon completing the square,
\[
 \big(V-h_0-\lambda(U-h_0)\big)\big(V-h_0-\lambda^{-1}(U-h_0)\big)=-S^2 P.
\]
Thus $z>0$, $zz^*=P$ and the two linear equations give \eqref{eq:conic}, the inequality following from $U-V=(1-\lambda^{-1})(z-\lambda P/z)>0$. Also $D_0=(C-2)S^2<(b^0)^3$ clears the denominator of $z$. The product
\[
 P=\left(1+\frac{k'+2}{C-2}\right)^2\left(1+\frac{k'^2-4}{C+2}\right)
\]
decreases strictly to one for $k'\ge2$. For $k'=1$ its logarithmic derivative is $-6/((C-2)(C+1))+3/((C-1)(C+2))<0$.

For $q=1$ we have $p=0$ and $L_i(Z)=h_0+Z+P/Z$, so both
expressions $A_\pm R_\pm$ in \eqref{eq:edges} give the same
constant term $h_0$. For $q>1$, when the retained weights are
$r',s'$, the opposite weight is $|r'-s'|$, initially zero.
The subtracted polynomial and $K$ have exponents of absolute value
at most $r'+s'-2$. The two outer layers at each end therefore agree
with those of $U^{q-p}V^p$ in the variable $T$. Taking the outer
monomial in every factor, then replacing precisely one by its
constant term gives \eqref{eq:edges}.

Finally $h_0<b^0$, $P\le2(b^0)^4$, $\lambda^{\pm1}\le b^0$, so each initial norm in $Z$ is at most $(b^0)^7$, and $D_0$ clears both polynomials. At weight $j=r'+s'$ the product has norm at most $(b^0)^{9j-2}$ by induction. The discarded term together with $K$ satisfies the same bound by its smaller weight or the initial bound $C+K$. The denominators divide $D_0^j$ and the new norm is at most $(b^0)^{9j-1}$. Since $z>1$ and $c'm^\nu-k'\ge m^\nu$, evaluation gives the last inequality in \eqref{eq:path}.
\end{proof}

\section{Integral tangent vectors and short relations}\label{sec:tangent}

In this section and Section~\ref{sec:interp} suppose that $k\ne2$ and
$(a_i,b_i,m)$, $i=1,2$, are distinct representations of $m>k+2$.
Let $v_1,v_2\in\Z^5$ be linearly independent in the coordinates
$(a_1,b_1,m,a_2,b_2)$ and satisfy
\[
 A_i\,da_i+B_i\,db_i+Z_{m,i}\,dm=0\qquad(i=1,2).
\]
Here $dx=(v_{1,x},v_{2,x})$ is a row, and we differentiate functions of
the coordinates in these two directions. Define
\[
 E_j=\max_x |v_{j,x}|/x,\qquad
 \ell=\log\max(1,E_1E_2),\qquad H_*=\ell+h+\log(2L+2).
\]
The following bound will be proved in Section~\ref{sec:interp}.

\begin{proposition}\label{prop:tangent}
We have $L\le 10^{83}H_*$.
\end{proposition}

\subsection{Transport of tangent vectors}

\begin{lemma}\label{lem:rootbasis}
Along any ascending path from $(1,1,1)$ with maximum at most $m$, transport
by the derivatives of exchanges and permutations identifies the integral
tangent lattices. Between any two points of the path the relative length
$\max_x |dx|/x$ of a single vector increases by a factor at most
$10^6(L+1)^{20}$ in either direction.
\end{lemma}

\begin{proof}
Each map has an integral inverse and preserves $F$. At the root the
gradient is $-(k+1)(1,1,1)$, so a lattice basis is
$(1,0,-1),(0,1,-1)$. For either transported basis vector we claim
$|dx|/x\le100H_x^{10}$ for each coordinate $x$, where $H_x=\log(2x)$.
This holds at the root. When $w$ is exchanged for a new maximum $z$
across $x,y$, the coefficient of $dx/x$ in $dz/z$ is
\[
 -\frac{xF_x}{zF_z}
 =1+\frac{kyz+2y^2+kxy}{z(z-w)}\le1+\frac6x .
\]
Indeed, add $2F=0$ to $-xF_x-zF_z$ and use $z-w\ge z/2$,
$z\ge(k+2)xy$, $x\le z$, and $y/z\le 1/((k+2)x)$.
The coefficient of $dy/y$ satisfies the exchanged bound.
As $2^x\ge2x$ for integral $x\ge1$,
\[
 (1+H_y/H_x)^9\ge 1+9\log(2)/H_x\ge1+6/x .
\]
The two contributions are thus at most
$100(H_x+H_y)^9(H_x+H_y)\le100H_z^{10}$, proving the claim.

The cross product of the transported basis vectors is
$\pm\nabla F/(k+1)$. Indeed a Jacobian $J$ transforms a cross product
by $(\det J)J^{-t}$ and the gradient by $J^{-t}$, with $\det J=\pm1$.
At a nonroot point $(x,y,z)$ with maximum $z$, the determinant formed
from the two relative rows for $x,y$ therefore has modulus
$(z-w)/((k+1)xy)\ge1/2$. At the root its modulus is one.
By the inverse matrix formula the basis coefficients of a vector
of relative length $E$ are bounded by $1000(L+1)^{10}E$.
Multiplying by the two basis images at the other point proves the bound.
\end{proof}

\begin{lemma}\label{lem:independent}
If $L>10^6H_*$, the projections of $v_1,v_2$ onto each triple are
independent. At any point of either descent their relative lengths
are at most $e^{45H_*}$.
\end{lemma}

\begin{proof}
On either side omit the subscript and set
\[
 \delta=k^2-4,\quad K=|\delta|(k-2)^2,\quad n=T-2+k^2,\quad
 g=\gcd(A,B).
\]
Eliminating $b^2$ with $F=0$ gives
\[
 B^2=(T^2-4)a^2-2km(T+2)a+\delta m^2.
\]
Modulo $m$ this is $\delta a^2$, and modulo $T+2$ it is $\delta m^2$.
Since $\gcd(a,m)=1$ and $\gcd(m,T+2)\mid k-2$, it follows that
\begin{equation}\label{eq:tgcd}
 \gcd(g,m)\mid |\delta|,\qquad \gcd(g,T+2)\mid K .
\end{equation}
For the latter use $\gcd(g,T+2)\mid\delta m^2$ and cancel its gcd with
$m^2$, which divides $(k-2)^2$. Substituting
$-2A-TB=(T+2)((T-2)a-km)$ into the preceding square identity gives
\[
 (2A+TB)^2-(T^2-4)B^2=4m^2(T+2)n.
\]
Hence $g^2\mid4m^2(T+2)n$. Its gcd with $m^2(T+2)$ divides
$\gcd(g,m)^2\gcd(g,T+2)^2$ by comparing prime exponents.
Thus $g^2\le4\delta^2 K^2n$ with $n\le2cm$ since $m>k+2$.

If the first projected pair is dependent, its two columns of integral
root coefficients have rank at most one. For a nonzero row $(d_1,d_2)$
of these coefficients, $d_2v_1-d_1v_2$ is nonzero, has zero first
projection and has relative length at most $2000(L+1)^{10}e^\ell$
by Lemma~\ref{lem:rootbasis} and its proof. If both columns vanish,
use the shorter of $v_1,v_2$. The second projection is nonzero with
$dm=0$, so $(da,db)$ is a nonzero integral multiple of $(B,-A)/g$.
Since $-B\ge ma$,
\[
 \frac{\sqrt m}{3|\delta|K\sqrt c}\le \frac m g
 \le 2000(L+1)^{10}e^\ell .
\]
Using $|\delta|\le c^2$, $K\le c^4$ gives
$L/2\le\log6000+7h+10\log(L+1)+\ell<30H_*$, a contradiction.
Interchanging the sides proves independence on both.

For each $j$ at least one root coefficient is a nonzero integer.
Consequently $E_j\ge1/(1000(L+1)^{10})$, and the product bound gives
$E_j\le1000(L+1)^{10}e^\ell$. Transport now gives at most
$10^9(L+1)^{30}e^\ell\le e^{45H_*}$, using $e^{H_*}\ge6(L+1)$.
\end{proof}

\subsection{Two primitive labels}

\begin{lemma}\label{lem:twolabels}
On each side choose a primitive label $u_i=X_{r_i,s_i}(a_i,b_i,m)$ of
length $q_i=r_i+s_i\le D$, $D\ge1$. Use $(\nu,k')=(2,2)$ if $k=0$
and $(1,k)$ otherwise. Put $c'=3(k'+1)$, $b_i^0=c'u_i^\nu$ and
$M=\max_i\log b_i^0$. Then
\[
 L\le10^6H_*\qquad\text{or}\qquad
 \nu L\le D(300H_*+120M).
\]
\end{lemma}

\begin{proof}
Suppose both inequalities fail. Then $D\le e^{H_*}$ since $\nu\le2$.
We use the reversed paths of Lemma~\ref{lem:conic}. On either side
suppress the index and write $b=b_i^0$ locally. Since $M\ge\nu h$,
the second strict inequality gives $L>Dh\ge qh$. We may therefore
order the parents as $x>y$ as in that lemma.

Use the shifted coordinates $C=b-k'$, $U=c'x^\nu-k'$, $V=c'y^\nu-k'$
and $\lambda,S,h_0,P,z$ of Lemma~\ref{lem:conic}. Write $(q-p,p)$ for
the terminal vector, including $(1,0)$ for the empty path. Then
\[
 \log z\ge \nu L/q-10\log b>300H_*+110M .
\]
In particular $V>z/\lambda>C$, so $u<y<x$. In a nonempty reversal the
first exchange removes the smallest coordinate, and every subsequent
exchange retains the preceding new maximum. Thus the whole path is
ascending. Lemma~\ref{lem:independent} applies to all its coordinates,
whose relative lengths after taking $\nu$-th powers are at most
$e^{46H_*}$. The two projected directions remain independent under
these maps since each exchange is invertible and the power map has
nonzero diagonal derivatives.

\smallskip
\noindent\textit{The first two coefficients.}
Put
\[
 B_0=e^{H_*+M},\quad \tau=z^{-1},\quad t=p/q,\quad
 W=\lambda^{-p}z^q,\quad \alpha=h_0(1-t+t\lambda).
\]
We have $B_0\ge36$, $D,b\le B_0$, $\tau<B_0^{-110}$. Both conjugates
of $\alpha$ lie in $[b^{-2},b^2]$ since $h_0=k'(k'+2)/(C-2)$ is
between $b^{-1}$ and $b$ and $1<\lambda<b$.
For each shifted Laurent expression $L_j^\circ$ on the path with
vector $(j-p_j,p_j)$ form the polynomial
\[
 f_j(\tau)=\lambda^{p_j}\tau^j L_j^\circ(1/\tau).
\]
Indices refer to entries, so equal weights may have different expressions.
At the terminal entry write $f=f_q$. By the outer coefficients in
Lemma~\ref{lem:conic},
\[
 \Lambda=c'm^\nu-k'=Wf(\tau),\qquad f(0)=1,\qquad f'(0)=q\alpha .
\]

Differentiate coefficients with respect to the real variable $C$ at
fixed $k'$ and fixed path, writing $\partial=\partial_C$.
For $\rho=(100Db^8)^{-1}$ give a polynomial $\sum a_j\tau^j$ the norm
$\sum (|a_j|+|\partial a_j|)\rho^j$, submultiplicative by the product rule.
We claim $\|f_j\|\le e^{(2j-1)/D}$ for all $j>0$. The two initial forms are
$1+h_0\lambda^{p_j}\tau+P\lambda^{2p_j}\tau^2$, $p_j=0,1$.
Since $P\le2b^4$, $|\partial\log h_0|\le1$, $\partial\log\lambda=1/S<1$
and $|\partial\log P|\le6$ by the rational expression for $P$, their
norms are at most $1+3b^2\rho+18b^6\rho^2\le1+1/D$.
For retained weights $a,d$, new weight $j=a+d$, and old weight
$l=|a-d|$, the recursion reads
\[
 f_j=f_af_d-\lambda^{p_j-p_l}\tau^{j-l}f_l
            -k'(k'+2)\lambda^{p_j}\tau^j .
\]
Use $f_0=C,p_0=0$ initially. The old vector after the first step is
the componentwise nonnegative difference of the retained vectors.
Thus $0\le p_j-p_l\le j-l$ and $j-l\ge2$.
For $0\le v\le u$, $u\ge2$, the norm of $\lambda^v\tau^u$ is at most
$(1+u)(b\rho)^u\le3(b\rho)^2$. The last two terms have combined norm
at most $3(b\rho)^2(e^2+b+1+b^2)<1/D$, and the product has norm at most
$e^{(2j-2)/D}$. This proves the claim.

As $\rho^{-1}\le B_0^{11}$ and $j(\tau/\rho)^{j-2}\le2$ for $j\ge2$,
the tails satisfy
\begin{equation}\label{eq:ttails}
 \max\{|f-1-q\alpha\tau|,\ |\partial f-q(\partial\alpha)\tau|,
       \ |\tau f'-q\alpha\tau|\}
 \le 2e^2\rho^{-2}\tau^2\le B_0^{24}\tau^2.
\end{equation}

\smallskip
\noindent\textit{Differentials and their denominators.}
Write $r=dz/z$ and
\[
 w=dW/W=q r-p\,dC/S .
\]
All row estimates below hold componentwise. With $E=e^{46H_*}$ we have
$|dC|\le bE$, $|dU|,|dV|\le2UE$ and $V<U=h_0+z+P/z\le2z$.
Since $C\ge2k'+3$, $S^2=C^2-4$, we have $b/S,bC/S^2\le3$.
Thus $|d\lambda/\lambda|,|dS/S|\le3E$,
$|dh_0|\le b^2E\le zE$. Differentiate
$Sz=\lambda(U-h_0)-(V-h_0)$ and use $\lambda/S<2$ to get
\[
 |r|\le (3+2\cdot3\cdot2+2\cdot5+5)E\le 100E,\qquad
 |w|\le103DE\le e^{52H_*}.
\]
The star denotes conjugation in $\Q(\lambda)$. Differentiation commutes
with this substitution since $dC,dU,dV$ are integers and
$d\lambda=\lambda\,dC/S$. From $zz^*=P$ we obtain
$r^*=dP/P-r$, with $|dP/P|\le6bE$, so in both embeddings
\begin{equation}\label{eq:twbound}
 |w|\le b^{13}e^{52H_*}.
\end{equation}
Set $K'=k'(k'+2)$ and
\[
 N_z=S(C-2)z=\lambda((C-2)U-K')-((C-2)V-K').
\]
Then $N_z,S\,dN_z$ belong to $\Z[\lambda]$, and
$|N_zN_z^*|=S^2(C-2)^2P=(C-2)(C+k')^2(C+(k')^2-2)$.
Using
$r=dN_z/N_z-C\,dC/S^2-dC/(C-2)$, we see that
\[
 B=S^2|N_zN_z^*|\le b^8,\qquad Bw\in\Z[\lambda]^2 .
\]
Indeed $1/N_z=N_z^*/(N_zN_z^*)$, $S^2$ is divisible by $C-2$,
and $C+(k')^2-2\le b^2$.

Put
\[
 J=\frac{\tau f'}{qf},\qquad
 R=\frac{\partial\log\alpha-t/S}{\partial\log P},\qquad
 \widetilde R=\frac{(\partial f)/(\tau f')-t/S}{\partial\log P}.
\]
The rational number $\partial\log P$ is negative by
Lemma~\ref{lem:conic}. Its denominator divides
$(C+k')(C-2)(C+(k')^2-2)(C+2)\le2b^5$, so
$|\partial\log P|^{-1}\le B_0^6$. In either embedding
$|\partial\log\alpha|\le2$ because the logarithmic derivative of
$1-t+t\lambda$ has modulus at most $1/|S|$. Thus $|R|\le B_0^8$.
By \eqref{eq:ttails}, $|f-1|\le2B_0^3\tau<1/2$ and
$\tau f'\ge q\alpha\tau/2$. Subtracting the leading terms gives
\begin{align*}
 |J-\alpha\tau|&\le 2(B_0^{24}+2B_0^5)\tau^2\le B_0^{27}\tau^2,\\
 \left|\frac{\partial f}{\tau f'}-\partial\log\alpha\right|
 &\le \frac{3 B_0^{24}\tau^2}{q\alpha\tau/2}\le 6 B_0^{26}\tau .
\end{align*}
In particular $|\widetilde R-R|\le B_0^{40}\tau$ and
$\alpha\tau/2\le J\le2\alpha\tau$.
By $d\tau=-\tau r$ and $qr=w+p\,dC/S$,
\begin{equation}\label{eq:tline}
 d\Lambda/\Lambda=(1-J)w+J\widetilde R\,q\,dP/P .
\end{equation}
Here $|\widetilde R\,q\,dP/P|\le 5qbE$ since
$|(\partial f)/(\tau f')|\le3$. Consequently
\[
 |d\Lambda/\Lambda-w|\le 2b^2(e^{52H_*}+5DbE)/z
 \le e^{54H_*+3M}/z .
\]
As $\Lambda$ is common to the two paths, the bound for $\log z$ implies
$|w_1-w_2|\le e^{-245H_*-107M}$.

We use the following elementary norm observation. A nonzero element
of $\Z[\lambda_1,\lambda_2]$ has product of its conjugates in the
compositum of modulus at least one. Indeed, the ring is spanned over
$\Z$ by $1,\lambda_1,\lambda_2,\lambda_1\lambda_2$ by their monic
quadratic equations. Multiplication by any element on these generators
is given by an integral matrix, so the element satisfies a monic integral
equation by taking a characteristic polynomial. For distinct fields
adjoining the second root still gives a quadratic extension, with the
two conjugations independent. For equal fields use simultaneous
conjugation. In either case the product lies in the ring and is fixed,
hence rational. A rational root of a monic integral polynomial is integral
by clearing its reduced denominator.

Apply this to a putative nonzero component of $B_1B_2(w_1-w_2)$.
The degree is at most four and \eqref{eq:twbound} bounds the remaining
conjugates of the difference by $e^{53H_*+13M}$. Thus on this component
\[
 \log|w_1-w_2|\ge-4\cdot16M-3(53H_*+13M),
\]
contradicting the upper bound. Hence $w_1=w_2$.
Distinct quadratic fields would intersect in $\Q$, making $w=w^*$
on each side. Since $w+w^*=q\,dP/P$ this would make $dz$ proportional
to $dC$. But the expressions for $U,V$ in terms of $C,z$ would then
make $dC,dU,dV$ have rank at most one, contrary to independence.
Thus the fields agree.

\smallskip
\noindent\textit{Two equalities in the common field.}
The rows $w$ and $\theta=w+w^*=q\,dP/P$ are now common and independent,
since $\partial P\ne0$ and $dC,dz$ are independent. Comparing their
coefficients in \eqref{eq:tline} gives $J_1=J_2>0$ and
$\widetilde R_1=\widetilde R_2$. We claim
\begin{equation}\label{eq:tinv}
 z_1/\alpha_1=z_2/\alpha_2,\qquad R_1=R_2 .
\end{equation}
Indeed
\[
 |1/J-z/\alpha|\le 2B_0^{27}/\alpha^2\le B_0^{32},
 \qquad |(z/\alpha)^*|=P/(z\alpha^*)\le B_0^8/z .
\]
The integer $(C-2)^2(C+2)$ clears the denominator of $z$ by the
formula for $N_z$. Also $K'(q^2+(C-2)p(q-p))$ clears that of
$1/\alpha$ by taking the product of $q-p+p\lambda$ with its conjugate.
Together they give a denominator at most
$2b^3 b^2(1+b)D^2\le B_0^{10}$. If the two ratios differed, the
norm of their difference after multiplying by both denominators
would have modulus at least one. The upper bound is
$4B_0^{40+32+8-110}<1$.

For the second equality put $X=C-2$, $n=k'+2$, $v=t(1-t)$. We have
\[
 d_X=-X\partial\log P=
 \frac{2n}{X+n}+\frac{((k')^2-4)X}{(X+4)(X+(k')^2)},\qquad
 R=\frac{1-Xv\lambda/((\lambda+1)(1-t+t\lambda))}{d_X}.
\]
For the last identity subtract $t/S$ from
$-1/X+t\lambda/(S(1-t+t\lambda))$ and use
$(\lambda-1)/S=\lambda/(\lambda+1)$.
The subtracted term in the numerator of $R$ has denominator
$q(\lambda+1)(q-p+p\lambda)$, cleared by
$q^2(X+4)(q^2+Xp(q-p))$ by conjugation.
Multiply this integer by the positive numerator of $d_X$ over
$(X+n)(X+4)(X+(k')^2)$. This numerator is at most
$2b(2b)b^2+b^2 b^2=5b^4$, so the resulting denominator of $R$
is at most $D^2(2b)(1+b)D^2\,5b^4\le B_0^{15}$.
As $|\widetilde R-R|\le B_0^{40}\tau$ and $|R^*|\le B_0^8$,
the analogous upper bound for the cleared norm of $R_1-R_2$ is
$4B_0^{60+40-110+8}<1$. This proves \eqref{eq:tinv}.

\smallskip
\noindent\textit{Recovery of the path.}
Set
\[
 A_X=X^2P=\frac{(X+n)^2(X+(k')^2)}{X+4},\qquad
 \omega=\frac1{1+Xv}.
\]
The norm of $z/\alpha$ is $A_X\omega/(K')^2$, so $A_X\omega$ is
common. Write $D_\pm=1-t+t\lambda^{\pm1}$.
Since $D_+D_-=1+Xv$, $\lambda D_-+D_+=1+\lambda$ and
$\lambda D_--D_+=(1-2t)(\lambda-1)$, we get
\[
 R+R^*=\frac{1+\omega}{d_X},\qquad
 R-R^*=-\frac{1-\omega}{d_X}(1-2t)\frac{\lambda-1}{\lambda+1}.
\]
In particular $(1-2t)^2=1-4v$ and
$(\lambda-1)^2/(\lambda+1)^2=X/(X+4)$ give the same value on both sides for
\begin{equation}\label{eq:tG}
 G_X=\left(\frac{R-R^*}{R+R^*}\right)^2
 =\left(\frac{1-\omega}{1+\omega}\right)^2
   \left(1-\frac4{\omega(X+4)}\right).
\end{equation}

If the two values of $C-2$ differ, order them as $X<Y$ and denote
the corresponding units by $\lambda_X,\lambda_Y$.
Their ratio $\lambda_Y/\lambda_X>1$ has norm one and belongs to
$\Z[\lambda_X,\lambda_Y]$ since $\lambda_X^{-1}=C_X-\lambda_X$,
where $C_X=X+2$. Its trace is a rational algebraic integer greater
than two, hence at least three. Thus the ratio exceeds two.
Since $X=\lambda_X(1-\lambda_X^{-1})^2$, we have $Y>2X$.

For $Y\ge2X$, $X\ge2k'+1$ and $k'\ge1$ we use the inequalities
\begin{equation}\label{eq:tpos}
 \begin{gathered}
 A_Y>A_X,\qquad d_X>d_Y,\\
 (d_X-d_Y)^2 A_X(A_Y-A_X)(Y+4)>4(d_YA_Y-d_XA_X)^2 .
 \end{gathered}
\end{equation}
Put $r_0=(X+4)(Y+4)$,
$a_0=(k'-2)^2((k')^2-4)$ and
\begin{align*}
 D_0&=2nr_0(X+(k')^2)(Y+(k')^2)
        +((k')^2-4)(XY-4(k')^2)(X+n)(Y+n),\\
 A_0&=r_0(X+Y+K')-a_0,\qquad
 B_{\rm pol}=K'r_0^2-2a_0 r_0+a_0(16-XY).
\end{align*}
Subtracting over common denominators gives
\begin{align*}
 \frac{d_X-d_Y}{Y-X}
 &=\frac{D_0}{(X+n)(Y+n)r_0(X+(k')^2)(Y+(k')^2)},\\
 \frac{A_Y-A_X}{Y-X}&=\frac{A_0}{r_0},&
 \frac{d_YA_Y-d_XA_X}{Y-X}&=\frac{B_{\rm pol}}{r_0^2}.
\end{align*}
For the first identity the numerator from the second fraction in
$d_X$ uses $X(Y+4)(Y+(k')^2)-Y(X+4)(X+(k')^2)=(Y-X)(XY-4(k')^2)$.
For the others divide $A_X$ to obtain
$X^2+K'X+n^2+2n(k')^2-4K'+a_0/(X+4)$ and use
$d_XA_X=2A_X-X\,dA_X/dX$.
Multiplying the difference of the last two sides of \eqref{eq:tpos} by
$r_0^4(X+(k')^2)(Y+(k')^2)^2(Y+n)^2/(Y-X)^2$ gives
\[
 P_0=D_0^2A_0(Y-X)(Y+4)^2-4(B_{\rm pol})^2(X+(k')^2)(Y+(k')^2)^2(Y+n)^2 .
\]
After substituting $k'=1+l$, $X=2k'+1+i$, $Y=2X+j$, the polynomials
$A_0,D_0,P_0$ have respectively $24,60,1272$ nonzero coefficients,
all positive, with constant terms $843,9492,8256347076096$.
The following SageMath computation checks the coefficient counts,
minimum coefficients and constant terms over $\Z$. Its variables $k,r,A,D,B,P$
stand for $k',r_0,A_0,D_0,B_{\rm pol},P_0$.
\begingroup\small
\begin{verbatim}
from sage.all import PolynomialRing, ZZ
R = PolynomialRing(ZZ, names=('i','j','l'))
i,j,l = R.gens()
k=1+l
X=2*k+1+i
Y=2*X+j
r=(X+4)*(Y+4)
n=k+2
a=(k-2)**2*(k*k-4)
A=r*(X+Y+k*n)-a
D=2*n*r*(X+k*k)*(Y+k*k)+(k*k-4)*(X*Y-4*k*k)*(X+n)*(Y+n)
B=k*n*r**2-2*a*r+a*(16-X*Y)
P=D**2*A*(Y-X)*(Y+4)**2-4*B**2*(X+k*k)*(Y+k*k)**2*(Y+n)**2
for f,N,v in zip((A,D,P),(24,60,1272),(843,9492,8256347076096)):
    assert len(f.dict())==N and min(f.dict().values())==1
    assert f.constant_coefficient()==v
\end{verbatim}
\endgroup
As $i,j,l$ are nonnegative this proves \eqref{eq:tpos}.

Write $\omega_X,\omega_Y$ for the two values of $\omega$.
The common norm and trace give
\[
 \omega_Y=\frac{A_X}{A_Y}\omega_X,\qquad
 \omega_X=\frac{(d_X-d_Y)A_Y}{d_YA_Y-d_XA_X}.
\]
In fact the second formula follows by substituting the first in
$d_Y(1+\omega_X)=d_X(1+\omega_Y)$, so its denominator is positive.
Then $0<\omega_Y<\omega_X\le1$ and the last inequality of
\eqref{eq:tpos} reads $(\omega_X-\omega_Y)\omega_Y(Y+4)>4$.
Multiply by $1-\omega_X\omega_Y\ge1-\omega_Y$ and use
$(1+\omega_X)^2\le4$ to get
\[
 (\omega_X-\omega_Y)(1-\omega_X\omega_Y)\omega_Y(Y+4)
 >(1-\omega_Y)^2(1+\omega_X)^2 .
\]
Since $(1-y)^2(1+x)^2-(1-x)^2(1+y)^2=4(x-y)(1-xy)$, division yields
$G_Y>((1-\omega_X)/(1+\omega_X))^2\ge G_X$, contradicting
\eqref{eq:tG}.

Thus $C$ and $\omega$ agree on both sides. If $\omega<1$, the common
value of $R-R^*$ determines $t$. If $\omega=1$ then $t=0$ since
$0<p<q$ for a nonempty path. The terminal vector is primitive, so
$t$ determines $p,q$. Now $\alpha$ agrees on both sides and
\eqref{eq:tinv} gives equal $z$. Hence $U,V$ and the three initial
positive entries agree. The terminal vector determines all the
exchanges by the subtraction procedure at the start of
Section~\ref{sec:conic}.
The two representations coincide, a contradiction.
\end{proof}

\begin{lemma}\label{lem:tworel}
Let $D\ge2$, $H\ge h$. If for each $i=1,2$ a nonzero polynomial
$F_i\in\Z[X,Y]$ of total degree at most $D$ satisfies
$F_i(m,a_i)=0$ and $\log\|F_i\|_1\le H$, then
\[
 L\le(10^6+300D)H_*+120D\bigl(H+(2D+1)h\bigr).
\]
\end{lemma}

\begin{proof}
We may assume $L>10H$. Give a term $X^jY^s$ weight $jL+s\log a_i$.
There are at least two terms, and the greatest and second greatest
weights differ by at most $H$. Otherwise the leading monomial with
its nonzero integral coefficient exceeds the sum of the absolute
values of all the others. Their $s$ differ since $L>H$.
Subtract the exponent pairs, choosing positive difference in $s$,
and divide by the gcd of the two differences. The resulting pair
$(-p_i',q_i)$ satisfies
\[
 1\le q_i\le D,\qquad |q_i\log a_i-p_i'L|\le H,\qquad
 0\le p_i'\le q_i/2.
\]
Indeed $0\le\log a_i\le L/2$ by \eqref{eq:growth}, so a violation of
the last bound gives error at least $L/2$.
Take $u_i=X_{q_i-p_i',p_i'}(a_i,b_i,m)$. By \eqref{eq:tiny},
$\log u_i\le H+2Dh$. Since $\log c'=\nu h$ in both cases of
Lemma~\ref{lem:twolabels}, we have $M\le\nu(H+(2D+1)h)$.
Applying that lemma and dividing the second bound by $\nu$ proves
the assertion.
\end{proof}

\section{Interpolation on the fibre at zero}\label{sec:interp}

We prove Proposition~\ref{prop:tangent}. Suppose that
\[
 L>10^{83}H_*,\qquad H_0=2\cdot10^6 H_*,\qquad H_c=60000 H_*.
\]
Write $H(J)=\log\|J\|_1$ for a nonzero polynomial, with $H(0)=-\infty$. Whenever we obtain
a nonzero integral relation on each $(m,a_i)$, with degree at most $D\ge2$ and
$H(J)\le H$, $H\ge h$, Lemma~\ref{lem:tworel} gives
\begin{equation}\label{eq:interpbound}
 L\le(10^6+300D)H_*+120D\big(H+(2D+1)h\big).
\end{equation}

\subsection{A quadratic congruence}
Put $q=k+1$, $T=cm-k$, $n=T-2+k^2$, $\mathcal N=m^2n$ and
$\delta=k^2-4$. For now $dx$ denotes the row of the two given tangent
vectors at coordinate $x$, and the wedge of two rows is their determinant.
On either side write $(A,B,Z_m)$ for the gradient in the order $(a,b,m)$.
Set $p_i=(dm\wedge da_i)/B_i$. Then
\[
 (db\wedge dm,dm\wedge da,da\wedge db)=p_i(A,B,Z_m).
\]
Both $p_i$ are nonzero by Lemma~\ref{lem:independent}.
The gradient has gcd $q$, since at $(1,1,1)$ its entries are $-q$
and each root exchange preserves $F$ and has integral invertible Jacobian.
Hence $qp_i$ is integral. The estimate $-B\ge ma$ of
Section~\ref{sec:descent} gives $|p_i|\le2e^\ell$.

On each side define
\[
\begin{aligned}
 \alpha&=(T-2)a-km,&\beta&=(T-2)b-km,\\
 W&=\alpha\,db-\beta\,da,& J&=k(k-2)(a-b)+c(2a^2+kab),\\
 W^*&=(k-2)W-J\,dm,&
 G&=(ca)^2+k(k-2)ca-(k-2)^2q+cZ_m .
\end{aligned}
\]
Expansion gives
\[
\begin{aligned}
 A\alpha+B\beta+2\mathcal N&=2(T-2)F,\\
 -(k-2)\alpha Z_m-JB-2maG&=-2k(ca-k+2)F.
\end{aligned}
\]
Using $B\,db=-A\,da-Z_m\,dm$ gives $dm\wedge W=2\mathcal N p_i$ and
$BW^*=2(k-2)\mathcal N\,da+2maG\,dm$.
With $C=(W_2^*\wedge W_1^*)/(2(k-2)m\mathcal N)$ we obtain
\begin{equation}\label{eq:areaC}
 CB_1B_2=-2(k-2)mn(da_1\wedge da_2)
      -2a_1G_1B_2p_2+2a_2G_2B_1p_1 .
\end{equation}
Here $ab\le m/(k+2)$ by descent, $n\ge cm/2$ and $|J|\le4c^2m$.
On the $j$th vector, $W$ and $W^*$ have absolute values at most
$4cmab E_j$ and $8c^2m^2 E_j$, respectively.
Thus $|C|\le400c^4e^\ell$.

We show that $d_0 C$ is integral, where $d_0=q\delta^4$.
Put $g_i=\gcd(A_i,B_i)$, $K=|\delta|(k-2)^2$.
By \eqref{eq:tgcd}, $\gcd(g_i,T+2)\mid K$. From $(T+2)\alpha=-2A-TB$
and its analogue for $\beta$ we get $g_i\mid K\alpha_i,K\beta_i$.
Write $v_p$ for the prime exponent normalized by $v_p(p)=1$,
with $v_p(0)=+\infty$. At each prime $p$, order the sides locally so that
$v_p(g_1)\le v_p(g_2)$. If $v_p(B_1)=v_p(g_1)$, use
\[
 W_1=(2\mathcal N\,da_1-\alpha_1 Z_{m,1}\,dm)/B_1.
\]
After wedging with $W_2$ and dividing by $2\mathcal N$, the first
term is $p$-integral upon multiplication by $K$ since $KW_2$ has
both entries divisible by $g_2$. For the second term use
$dm\wedge W_2=2\mathcal N p_2$ and multiply by $qK$.
If $A_1$ realizes the minimum, interchange $a_1,b_1$, changing the
sign of $W_1$. Hence $qK(W_1\wedge W_2)/(2\mathcal N)$ is integral.
Expanding $W_i^*$ now gives $qKmC\in\Z$.
If $v_p(m)\le v_p(\delta)$ then $v_p(Km)\le4v_p(\delta)$.
Otherwise $B_i^2\equiv\delta a_i^2\bmod m$ and $\gcd(m,a_i)=1$
give $2v_p(B_i)=v_p(\delta)$. In this case \eqref{eq:areaC} shows
that $q\delta C$ is $p$-integral. This proves the claim.

Write $u_i=d_0p_i$ and $w=d_0 C$. These integers are bounded in
absolute value by $c^{20}e^\ell$. In the free rank four algebra
\[
 \mathcal R=\Z[\xi_1,\xi_2]/(\xi_1^2+k\xi_1+1,\xi_2^2+k\xi_2+1),
 \qquad s_i'=2\xi_i+k ,
\]
use the basis $1,\xi_1,\xi_2,\xi_1\xi_2$ over $\Z$. For a polynomial
with coefficients in $\mathcal R$, $\|\cdot\|_1$ sums the absolute
values of all the integer coordinates of its coefficients in this
basis. In the quadratic quotients below use the basis $1,\xi_1$
in the same way. In each case $H$ is the logarithm of this norm.
Define
\[
\begin{aligned}
 G_i^0(X)&=c^2(1-\xi_i)X^2+ck(k-1+\xi_i)X-(k-2)^2q,\\
 Q(X,Y)&=w s_1's_2'+2u_2G_1^0(X)s_2'-2u_1G_2^0(Y)s_1'.
\end{aligned}
\]
The substitutions $\xi_i\mapsto b_i/a_i\bmod m$ define a homomorphism
to $\Z/m\Z$. Multiply \eqref{eq:areaC} by $d_0$, reduce modulo $m$
and divide by $a_1a_2$ to get
\begin{equation}\label{eq:Qzero}
 Q(a_1,a_2)\equiv0\pmod m.
\end{equation}
On each of the four complex choices of the roots the coefficients of
$X^2,Y^2$ are nonzero, since $(s_i')^2=\delta\ne0$, $\xi_i\ne1$ and
$u_1u_2\ne0$. The four evaluations together are injective by linear
interpolation in each root. Thus multiplication by $Q$ is injective.

\subsection{The first surface}
Write $\theta_i=(\log a_i)/L\in[0,1/2]$. For each $0\le j\le20$
take a nearest integer $s$ to $j\theta_i$ and use the label $X_{j-s,s}$
on side $i$, with $X_{0,0}=1$. Call $j$ bad on this side if the distance
to the nearest integer exceeds $0.49$. Two consecutive bad indices
would give $\theta_i<0.02$, whence all the distances would be at most
$0.4$. Thus the $v$th bad index is at least $2v-1$. Among the pairs
$j+l\le20$ of nonnegative indices at most
$\#\{v,w\ge1:v+w\le11\}=55$ are bad on both sides.
Choose $176=231-55$ of the remaining products of labels, denoted $M_e$.
By Lemma~\ref{lem:labels}, each has degree at most $20$, norm at most
$c^{40}$, and value at most $\exp(0.99L+40h)$.

For a polynomial $M$ write $M^0$ for the substitution
$m=0$, $(a_1,b_1)=(X,\xi_1 X)$, $(a_2,b_2)=(Y,\xi_2Y)$.
Seek integers $h_e$ and $R\in\mathcal R[X,Y]$ of degree at most $18$
satisfying
\begin{equation}\label{eq:tri}
 \sum_e h_e M_e^0=QR .
\end{equation}
There are $4\cdot231=924$ rows and $176+4\cdot190=936$ columns.
Every entry has absolute value at most $e^\ell c^{60}$.
Indeed, powers $\xi_i^j$ have norm at most $c^j$ by the quadratic
relation, $\|G_i^0\|_1\le c^6$ and $\|s_i'\|_1\le c$.
Multiplying two basis elements costs at most $c^2$ in norm.
For rank $v$ take $v$ independent columns, one more column and
$v$ rows preserving the rank. The signed maximal minors give a
nonzero integral kernel vector, with the empty minor equal to one.
Its entries are bounded by
$924!\exp(924(\ell+60h))\le\exp(10^5 H_*)$.
Injectivity of multiplication by $Q$ implies that some $h_e\ne0$.

The value of $J=\sum h_e M_e$ is divisible by $m$ by
\eqref{eq:Qzero} and \eqref{eq:tri}. Its absolute value is at most
$176\exp(10^5 H_*+0.99L+40h)<m$, so it vanishes.
On each complex branch $J^0\ne0$, since the lexicographic leading
monomials of the $M_e^0$ have distinct exponent pairs $(j,l)$ by
Lemma~\ref{lem:labels}. Hence the product $\mathcal B(J)$ of
Lemma~\ref{lem:elim} is nonzero, as seen at $m=0$.
It has degree at most $160$ and logarithmic norm at most
\[
 \log 4+80\log(4c)+4(\log176+10^5H_*+40h)<10^6H_*.
\]
The factor estimate of that lemma gives a primitive irreducible factor
$P(m,a_1,a_2)$ vanishing at the point, with $d=\deg P\le160$,
$H(P)\le H_0$.

\subsection{Projections and elimination}\label{subsec:igerms}
We record the argument for any such $P$. If $P$ depends only on $m$,
comparison of its highest term with the rest gives $L\le H_0$.
Suppose first it involves both $a_1,a_2$. If $P_{a_i}$ vanishes at the
point, this nonzero derivative of smaller degree is coprime to $P$.
Eliminating either small coordinate between them by Lemma~\ref{lem:elim}
gives \eqref{eq:interpbound} with $D=160^2$, $H=10^6 H_0$, since
$H(P_{a_i})\le H_0+\log160$ and the determinants have order at most
$320$. The right hand side is less than $10^{20}H_*$.

Thus both partial derivatives are nonzero at the point.
Regard $m,a_1$ as independent, and expand $a_2$ as a formal power
series in the two increments at this point using $P=0$. Do the same
for $b_i$ using $F=0$. At each positive degree the unknown homogeneous
part is determined by multiplication by the corresponding nonzero
partial derivative at the point. Write $\mathcal F$ for the field
generated over $\Q$ by the five germs in the fraction field of $\Q[[u,v]]$,
where $u,v$ are the increments of $m,a_1$. We evaluate regular expressions
by taking constant terms. On this fixed branch the two partial derivatives
refer to $u,v$, independently of the integral tangent directions. By irreducibility, $P$ generates
the polynomial relations among $m,a_1,a_2$ over $\Q$ (divide over
$\Q(m,a_1)$ and clear denominators). Thus each $m,a_i$ is a
transcendence basis. On each side, root exchanges and permutations
preserve the generated field of transcendence degree two, with any two
entries determining the third up to a quadratic. Consequently any pair
of entries obtained in this way is algebraically independent.

Suppose $J\in\Z[m,a_1,b_1,a_2,b_2]$ has degree at most $r$,
$1\le r\le10^{60}$, and $H(J)\le U$, $U\ge0$. For either $i$ there
is a primitive irreducible polynomial $P_J(m,a_i,Z)$ annihilating
$J$ in $\mathcal F$ with
\begin{equation}\label{eq:ielim}
 \deg P_J\le8dr,\quad \deg_Z P_J\le4d,\quad
 H(P_J)\le4dU+10rH_P ,
\end{equation}
where $H_P=H_0$, or $H_P=H_c$ if $d\le37$ and $H(P)\le H_c$.
Indeed $\mathcal B(Z-J)$ is monic of degree four in $Z$, has total
degree at most $8r$ and logarithmic norm at most $4U+20rh$.
The resultant with $P$ in the other small coordinate is nonzero,
since $P$ cannot divide its leading coefficient in $Z$.
Take an irreducible factor vanishing at $J$. In the bound from
Lemma~\ref{lem:elim} the cost beyond $8rH_P+4dU$ is at most
\[
 20drh+(8r+d)\log(8r+d)+24dr\log2+3\log(8dr+1)<2rH_P,
\]
using $\log(8r+d)<150$ and the respective bounds for $d$.
If $J$ is nonzero in the field but vanishes at the point,
$P_J(m,a_i,0)$ is a nonzero relation there. If $J$ is nonconstant
with positive integral value $u$, substitute $Z=u$, adding at most
$4d\log u$ to the bound. A zero polynomial after substitution would
imply the factor $Z-u$ and hence $J=u$.

\subsection{Interpolation on one side}
Fix $i$. Suppose $P$ involves both small coordinates, or only $a_{3-i}$
and possibly $m$. We derive a contradiction if there is a nonzero $R\in\Z[X]$ with
\begin{equation}\label{eq:ioneside}
 \deg R\le10^6,\quad H(R)\le10^{13}H_0,\quad
 g\mid m,\quad g\mid R(a_i),\quad g\ge\exp(L/10^9).
\end{equation}
Set $D'=10^{18}$. Divide $[0,1)$ into $3\cdot10^9$ equal intervals
and group the fractional parts of $j\theta_i$, $0\le j\le D'$.
In a largest group subtract the smallest index from every index and
likewise subtract the corresponding integer parts. The differences
$j',s'$ satisfy $0\le s'\le j'$ and
$|j'\theta_i-s'|\le1/(3\cdot10^9)$.
We have at least $\lfloor D'/(3\cdot10^9)\rfloor>4\deg R$
distinct lengths $j'$. Each label $X_{j'-s',s'}$ has logarithmic
value at most $L/(3\cdot10^9)+2D'h$.

Require an integral combination of their restrictions to the zero
fibre to equal $R$ times a polynomial over $\mathcal R$ of degree at
most $D'-\deg R$, using $X$ for the coordinate on side $i$.
The $4(D'+1)$ equations have $4(D'-\deg R+1)$ multiplier coefficients
in addition to the label coefficients. All entries have absolute value
at most $\exp(10D'H_0)$ by the power reduction used in \eqref{eq:tri}.
The same minor argument gives a nontrivial combination with coefficients
bounded by $\exp(50(D')^2 H_0)$, since multiplication by $R$ is
injective. Its value is divisible by $g$ and has absolute value at most
\[
 (D'+1)\exp\big(50(D')^2 H_0+L/(3\cdot10^9)+2D'h\big)<g .
\]
Thus the combination vanishes at the integral point. Its norm is at
most $(D'+1)\exp(50(D')^2H_0+2D'h)$. Form its fourfold product
as in Lemma~\ref{lem:elim}. This is the square of the product over
the two roots in $b_i$, which is nonzero as a polynomial by the
distinct leading degrees at zero. The lemma gives a polynomial in
$m,a_i$ of degree at most $8D'$ and logarithmic norm at most
$300(D')^2 H_0$ that vanishes at the point.
If $P$ involves both sides, this polynomial
is nonzero in $\mathcal F$ by algebraic independence of $m,a_i$.
Applying \eqref{eq:ielim} with $r=8D'$ and $U=300(D')^2 H_0$ and
setting $Z=0$ gives a nonzero relation on the other side at the point.
If $P$ already gives a relation on the other side, we keep it.
In either case we may take
$D=2\cdot10^{22}$ and $H=3\cdot10^{41}H_0$
in \eqref{eq:interpbound}, giving $L<10^{74}H_*$.

If $P$ involves only one small coordinate, say $a_1$, then
$P(0,X)\ne0$ by irreducibility and $m\ne0$ at the point.
Take the resultant of $P(0,X)$ and $Q(X,Y)$ in $X$,
or take $P(0,X)$ itself if constant. It vanishes at $Y=a_2$
modulo $m$ by the determinant identity. On each complex branch it
is nonzero because the coefficient of $Y^2$ in $Q$ is a nonzero
constant. Its degree is at most $2d$ and logarithmic norm at most
$10^4H_0$ by the determinant bound of order at most $162$, allowing
$c^2$ per multiplication in $\mathcal R$. Multiply the four conjugates
under the changes $\xi_i\mapsto-k-\xi_i$ to obtain an integer polynomial
(invariance forces both linear coefficients successively to vanish).
The product has degree at most $8d$, logarithmic norm at most
$10^6H_0$ and satisfies \eqref{eq:ioneside} with $i=2$, $g=m$.
This rules out the remaining projection case.

\subsection{A surface of degree at most 37}
If $1\le j\le14$ and $|j\theta_i-s|\le10^{-11}$ for some integer $s$,
then $X_{j-s,s}$ is nonconstant in $\mathcal F$, being a positive
power of a coordinate after exchanges. Its logarithmic value is at most
$10^{-11}L+28h$. By \eqref{eq:ielim} with $r=14$ and $U=28h$ we can take
\[
 D=17920,\qquad H=10^6H_0+6400L/10^{12}.
\]
The right hand side of \eqref{eq:interpbound} is less than
$10^{20}H_*+0.014L$.

Hence for each side the distances $\epsilon_{i,j}$ of $j\theta_i$
to the nearest integer, $0\le j\le7$, differ pairwise by more
than $10^{-11}$. Indeed a closer pair would violate the preceding
exclusion at $|j-j'|$ or $j+j'$, according to the signs of the errors.
Also $\epsilon_{i,j}<1/2-5\cdot10^{-12}$ by considering $2j$
for $j>0$. In the triangle $j+l\le7$ take the nearest integer product
for each pair. When the two distances differ by more than $2\cdot10^{-12}$,
take also the product obtained by changing to the second nearest
integer on the side with larger distance. Its index is positive so the
new integer is in range. The two absolute errors in each product sum
to less than $1-2\cdot10^{-12}$. For fixed $j$ at most one $l$
fails to give a second choice. Thus we have at least $2\cdot36-8=64$
products. For either choice of a root, two leading coefficients with
the same exponent pair have ratio a nonzero rational multiple of
$\xi_i^{\pm1}$ by \eqref{eq:edge0}. This is irrational since $\delta$
is negative for $k=0,1$ and strictly between $(k-1)^2$ and $k^2$ for
$k\ge3$. Consequently the largest exponent pair appearing with
nonzero integral coefficients survives on every complex branch.

Apply \eqref{eq:tri} to $64$ products with multiplier degree at most
five. There are $144$ rows and $64+4\cdot21=148$ columns. The minors
are bounded by $\exp(144(\ell+60h+\log144))\le\exp(9400H_*)$.
The absolute value of the combination is at most
\[
 64\exp\big(9400H_*+(1-2\cdot10^{-12})L+14h\big)<m.
\]
It vanishes by divisibility. Its four-root product is nonzero and has
logarithmic norm at most
$\log4+28\log(4c)+4(\log64+9400H_*+14h)$.

To bound its degree, scale $m,a_1,a_2$ along any positive ray by $R$
as $R\to\infty$. Both the sum and the product of the two roots on each
side have order $R^2$ with positive leading term. Thus the roots are
$O(R^2)$ and $O(1)$, distinguished by $\sigma_i=1,-1$ respectively.
On a chosen root the label $X_{j-s,s}$ is $O(R^{j+\sigma_i s})$.
Indeed the endpoint weights are $1,1+\sigma_i$, each insertion adds
weights, and the opposite weight is initially one and subsequently
the absolute difference of the endpoint weights. Powers preserve
the estimate. Each product therefore has integral exponent less than
\[
 7\max(1+\sigma_1\theta_1,1+\sigma_2\theta_2)+1 .
\]
Order $\theta_1\ge\theta_2$. For $\sigma_1=1$ both exponents are at
most $11$. For $\sigma_1=-1$ the two bounds sum to
$7(1+\theta_2)+7(1-\theta_2)+2=16$, so the exponents sum to at most
$15$. The four-root product has degree at most $37$, since a nonzero
higher leading form could not vanish on all positive rays.
Take a new primitive irreducible factor $P$ through the point.
The factor cost is at most $3\cdot37\log2+3\log38$, so
$H(P)<40000H_*<H_c$. Reapply the preceding projection and one-sided
arguments to this $P$. From now on $d\le37$, both $P_{a_i}$ are
nonzero at the point, $\mathcal F$ is formed anew, and
\eqref{eq:ielim} holds with $H_P=H_c$.

\subsection{Rational approximation}
Set
\[
 N=15\cdot10^{22},\qquad Q_0=2\cdot10^{17}.
\]
On each side distribute the $N+1$ fractional parts of $j\theta_i$,
$0\le j\le N$, among $N$ equal intervals. Taking differences and
reducing gives coprime $q_i,s_i$ with
\[
 1\le q_i\le N,\quad 0\le s_i\le q_i/2,\quad
 |q_i\log a_i-s_iL|\le L/N .
\]
The range of $s_i$ follows from $\theta_i\in[0,1/2]$ and $1/N<1/2$.
Write $x_i=X_{q_i-s_i,s_i}$.

Suppose $q_i<Q_0$ and put $q'=q_i$. Form the product of $Z-x_i$
over the two roots in $b_i$. It is monic quadratic in $Z$ with
logarithmic norm at most $20q'h$ by the single root-pair calculation
of Lemma~\ref{lem:elim}. Its total degree is at most $2q'$ by the
ray argument, since $q'\pm s_i\ge1$ also cover the weight of $Z$.
For the other side take its resultant with $P$ in $a_i$,
nonzero by monicity. For each side take a primitive irreducible factor
annihilating $x_i$ before substituting its integral value. The factors
have degree at most $2dq'$, degree in $Z$ at most $2d$ and logarithmic
norm at most $10q'H_0$. Indeed the resultant costs at most
$2q'H_c+20dq'h+(2q'+d)\log(2q'+d)$ before the factor bound
$6dq'\log2+3\log(2dq'+1)$. Since $x_i$ is nonconstant and has
logarithmic value at most $L/N+2q'h$, we obtain
\[
 D=74q',\qquad H=20q'H_0+74L/N .
\]
The coefficient of $L$ in \eqref{eq:interpbound} is at most
$120\cdot74^2 Q_0/N<0.877$ and the remaining terms are less than
$10^{50}H_*$. This is impossible.

\subsection{Interpolation with coordinates from opposite sides}
Relabel the sides so $N\ge q_1\ge q_2\ge Q_0$. If they are interchanged,
interchange the arguments of $P$, rebuild the germs using the new
$m,a_1$, and form $Q$ in this order (so $w$ changes sign).
Both partial derivatives of $P$ remain nonzero at the point.
Let $y_i,z_i$ be the labels at the two endpoints whose sum vector gives $x_i$. For a parent of length
$j$ and second component $s$, $|js_i-q_i s|=1$. Thus
$|j\log a_i-sL|\le(j/q_i)L/N+L/q_i$ and
\begin{equation}\label{eq:parentbound}
 \log v\le L/q_i+L/N+2Nh\quad(v=x_i,y_i,z_i),\qquad
 \log x_i\le L/N+2Nh.
\end{equation}
All three labels have degree at most $q_i$ and logarithmic norm
at most $2q_i h$.

From now on differentials act on the two independent variables of the
formal germs, $m$ and $a_1$, of Section~\ref{subsec:igerms}. They are computed by
formal partial differentiation and extended by the quotient rule.
In characteristic zero an algebraic generator has differential
determined by differentiating its minimal equation, since the derivative
in the generator is nonzero. Hence the differentials of any
transcendence basis span the space generated by $dm,da_1$.
In particular $dx_i,dy_i$ are independent. Put
\[
 \eta_i=\frac{dm\wedge da_i}{B_i},\qquad
 \rho=\frac{\eta_1}{\eta_2}=-\frac{B_2 P_{a_2}}{B_1 P_{a_1}} .
\]
The last equality follows from $dP=0$. Both forms are regular and
nonzero at the point. Also
\[
 \eta_i=\pm\frac{dx_i\wedge dy_i}{Z_i'},\qquad
 Z_i'=2z_i+k(x_i+y_i)-cx_i y_i .
\]
Indeed the three cyclic quotients of a wedge by the complementary
partial derivative agree by $dF=0$. Exchanging the complementary
entry negates its partial derivative and leaves the numerator fixed.
Permutations contribute just a sign. All these partial derivatives
are nonzero at the point because the two roots in each coordinate of
a positive solution are distinct by descent (at $(1,1,1)$ they are
$1,k+2$).

Use $Y=x_2$, and choose $X$ from $x_1,y_1$ with
$dX\wedge dY\ne0$ in the field. Such a choice exists since $dY\ne0$.
It gives algebraically independent $X,Y$, since differentiating a
relation of least positive degree would give dependence. Write $\upsilon_1$
for the unused member of $x_1,y_1$ and $\upsilon_2=y_2$.
For each $i=1,2$ take
\[
\begin{aligned}
 W_0&=2\cdot10^{12},\qquad
 t=\min(W_0,\lfloor7q_1/10^9\rfloor),\quad
 j=\min(W_0,\lfloor7q_i/10^9\rfloor),\\
 b&=\left\lceil\frac{9(q_1/j+q_i/t)}{1-9q_2/(tj)}\right\rceil+1,
 \qquad r=tq_1+bq_2+jq_i .
\end{aligned}
\]
Use the formal monomials
\[
 X^eY^f \upsilon_i^g,\qquad 0\le e\le t,\quad 0\le f\le b,\quad 0\le g\le j.
\]
Their degrees after substitution are at most $r$. To check the
denominator let $\kappa=6.99\cdot10^{-9}$. The uncapped floors are
at least $\kappa q_1,\kappa q_i$, so
\[
 \frac{q_2}{tj}\le
 \max\{1/(\kappa^2 Q_0),1/(\kappa W_0),N/W_0^2\}<0.103.
\]
The definition of $b$ gives $M'=(t+1)(b+1)(j+1)>tbj>9r$.

Denote the two choices of $b$ by $\widehat b_i$.
If $t<W_0$ then $q_1<3\cdot10^{20}$, $q_1/j<2.15\cdot10^{11}$
and $q_i/t<1.44\cdot10^8$. Thus $b<2.7\cdot10^{13}$.
When $t=W_0$ we have $q_2/(tj)\le0.0375$ and
$9/(1-9q_2/(tj))<14$. If also $q_1<10^{21}$, both $q_1/j$ and
$q_i/t$ are less than $7.16\cdot10^{11}$, giving $b<2.1\cdot10^{13}$.
Thus for $q_1<10^{21}$ we have $b/N\le0.18\cdot10^{-9}$ and
$r<4\cdot10^{34}$. For $q_1\ge10^{21}$ we have $t=W_0$ and
\[
 \frac bN\le14\left(\frac1{\kappa Q_0}+\frac1{W_0}\right)+\frac2N
  <10.03\cdot10^{-9},\qquad
 r\le2W_0N+28N^2/W_0+2N<9.2\cdot10^{35},
\]
using $q_2/j\le N/W_0$. For $i=1$ also $j=W_0$ in this last case,
so $\widehat b_1/N\le0.18\cdot10^{-9}$ throughout.
By \eqref{eq:parentbound}, the sum over $i$ of the largest logarithmic
monomial values is at most
\begin{equation}\label{eq:jointmon}
 \left(28\cdot10^{-9}+\frac{4W_0+\widehat b_1+\widehat b_2}{N}\right)L
  +2N(4W_0+\widehat b_1+\widehat b_2)h <38.3\cdot10^{-9} L,
\end{equation}
since $t/q_1+j/q_i\le14\cdot10^{-9}$ for each $i$. Indeed the
coefficient of $L$ is bounded by
$(28+0.18+10.03+0.053334)10^{-9}$, and the term in $h$ is at most
$2N(4W_0+10.21\cdot10^{-9}N)h<10^{-40}L$.

Use $A_0,B_0$ for indeterminates on the zero fibre, and write
\[
 Q(A_0,B_0)=C_2 A_0^2+C_1 A_0+C_0(B_0).
\]
The determinant $a_*$ of multiplication by $C_2$ on $\mathcal R$ is
a nonzero integer by the four evaluations. Its adjugate applied to
$1$ gives $B_*\in\mathcal R$ such that $B_*C_2=a_*$.
The entry bound for \eqref{eq:tri} gives
$\max(|a_*|,\|B_*\|_1)\le\exp(250H_*)$ by expansion of the minors.
For each of the $M'$ monomials substitute the original labels and
then restrict to $m=0$, $a_1=A_0$, $a_2=B_0$, $b_i=\xi_i a_i$.
The resulting polynomial $f$ has norm at most $c^{3r}$ by the
label bound and reduction of powers of $\xi_i$. Starting with $f$,
compute a representative of $a_*^r f$ modulo $Q$ by $r$ successive
steps. At each step multiply by $a_*$
and in each term containing $A_0^2$ use once
\[
 a_* A_0^2\equiv -B_*(C_1 A_0+C_0(B_0))\pmod Q.
\]
The total degree stays at most $r$, and the degree in $A_0$ drops
by at least one whenever it exceeds one. The norm grows at most
by $\exp(400H_*)$ per step, since $H(C_1 A_0+C_0)\le70H_*$
and a product in the rank four basis costs at most $c^2$.
Thus the remainders have coefficients of absolute value at most
$\exp(500rH_*)$.

Requiring an integral combination of the remainders to vanish gives
at most $4(2r+1)$ rows, fewer than $0.89M'$ since $M'>9r$ and
$r>400$. Put $T'=\lceil\exp(4600 rH_*)\rceil$.
On the box $\{0,\ldots,T'\}^{M'}$ each row takes at most
\[
 2M'T'\exp(500rH_*)+1<(T'+1)^{1.12}
\]
values, as $\log M'<200$ by the bounds on $t,b,j$.
Since $0.89\cdot1.12<1$, two inputs agree in every row.
Multiply their difference by $a_*^r$ and use the result as the
coefficients of the formal monomials. This gives a nonzero polynomial
$R_i(X,Y,\upsilon_i)$ with
\[
 H(R_i)\le\log M'+\log T'+250rH_*\le4900rH_*.
\]
Retaining $a_*^r$ makes the restriction of $R_i$ to the zero fibre
a multiple of $Q$ over $\mathcal R$, without any cancellation of
$a_*$ modulo $m$. Its integral value is divisible by $m$ and by
\eqref{eq:jointmon} has absolute value less than $m$, hence is zero.

Consider $R_i$ and any of its derivatives in $\upsilon_i$ followed by at most
one partial derivative. After substitution their degrees are at most
$r$ and logarithmic norms, for the nonzero polynomials, at most
\[
 4900rH_*+\log((t+b+j)!)+2rh<0.1rH_c
\]
because $t+b+j\le r/Q_0$ and $\log r<100$. Differentiation only
decreases the powers evaluated at positive integers. Hence by
\eqref{eq:jointmon} the product of any two such absolute values,
one from each interpolation, is at most $\exp(38.4\cdot10^{-9}L)$.
If any such expression vanishes at the point but is nonzero in the
field, \eqref{eq:ielim} gives bounds
\[
 D=296r\le2.8\cdot10^{38},\qquad
 H=(14.8+10)rH_c\le1.4\cdot10^{42}H_* .
\]
The right hand side of \eqref{eq:interpbound} is then less than
$4.8\cdot10^{82}H_*$.

Thus each $R_i$ vanishes in $\mathcal F$. Choose the least $e\ge1$
for which $\partial_{\upsilon_i}^{e} R_i$ is nonzero there. Such an
$e$ exists because $X,Y$ are algebraically independent and the leading
coefficient survives. Set $R_{i,*}=\partial_{\upsilon_i}^{e-1} R_i$.
By the preceding estimate $R_{i,*,\upsilon_i}$ is also nonzero at the point.
Differentiation gives
\[
 d\upsilon_i=\alpha_i\,dX+\beta_i\,dY,\qquad
 \alpha_i=-R_{i,*,X}/R_{i,*,\upsilon_i},\quad
 \beta_i=-R_{i,*,Y}/R_{i,*,\upsilon_i}.
\]
Taking wedges gives
$\eta_1=\pm\beta_1\,dX\wedge dY/Z_1'$ and
$\eta_2=\pm\alpha_2\,dX\wedge dY/Z_2'$.
All coefficients on the right are regular at the point. As the
left sides are nonzero there, $dX\wedge dY$, $\beta_1$ and $\alpha_2$
are also nonzero there. Write the value of $\rho$ as $v/w'$ in lowest
terms. In $\pm\beta_1 Z_2'/(\alpha_2 Z_1')$ each of the numerator
and denominator after clearing fractions uses just one derivative
from each interpolation and one gradient. By \eqref{eq:parentbound},
$\log|Z_i'|\le\log(4c)+6L/q_i$ at the point.
Since $q_i\ge Q_0$ this is below $10^{-15}L$, whence
\[
 \log\max(|v|,|w'|)\le39\cdot10^{-9}L .
\]

If $\rho\ne v/w'$ in $\mathcal F$, its square differs from
$(v/w')^2$ since its value is nonzero. Using $B_i^2=\Phi(a_i)$,
where $\Phi(a)=(T^2-4)a^2-2km(T+2)a+\delta m^2$, we find that
\[
 G=(w')^2\Phi(a_2)P_{a_2}^2-v^2\Phi(a_1)P_{a_1}^2
\]
vanishes at the point and is nonzero in $\mathcal F$.
It is coprime to $P$, with degree at most $2d+2$ and
$H(G)\le78\cdot10^{-9}L+3H_0$ by the product bound.
Taking the resultant with $P$ in either small coordinate gives
\[
 D=37\cdot76=2812,\qquad H=10^4H_0+74\cdot39\cdot10^{-9}L
\]
by Lemma~\ref{lem:elim}, since the determinant order is at most $113$.
The coefficient of $L$ on the right in \eqref{eq:interpbound} is
$120\cdot2812\cdot74\cdot39\cdot10^{-9}=0.97385184$
and the other terms are less than $10^{20}H_*$.

\subsection{A constant ratio}
It remains to treat $\rho=v/w'$ in $\mathcal F$. Choose coprime
$s>0$, $t\ne0$ with $s\rho+t=0$. Put $K=\Q(m)$ and work in
\[
 \mathcal T=\mathcal F[\lambda]/(\lambda^2-T\lambda+1),\qquad
 \lambda^*=T-\lambda=\lambda^{-1},
\]
where the involution fixes $\mathcal F$. Define
\[
 V_i=(a_i-b_i)+(b_i-(T-1)a_i+km)\lambda .
\]
With $z=km/(T-2)$, $X_i=a_i-z$, $Y_i=b_i-z$ one obtains
\[
 X_i^2+Y_i^2-TX_iY_i=-\mathcal N/(T-2),\quad
 V_i=(\lambda-1)(Y_i-\lambda X_i),\quad V_i V_i^*=\mathcal N .
\]
Indeed shifting cancels the two linear terms, and
$(\lambda-1)(\lambda^{-1}-1)=2-T$.
Let $\partial$ differentiate with respect to $a_1$ fixing $m,\lambda$.
Since $B_i=2Y_i-TX_i$ and
$B_i\partial Y_i=(TY_i-2X_i)\partial X_i$, we have
\[
 \frac{\partial V_i}{V_i}=(\lambda^{-1}-\lambda)
                 \frac{\partial a_i}{B_i}
\]
by subtracting $\lambda B_i$ from $TY_i-2X_i$.
The coefficients of $V_1^s V_2^t$ in $1,\lambda$ thus have derivative
zero, since $\eta_i=(\partial a_i/B_i)dm\wedge da_1$.
Both coefficients are algebraic over $K$. Otherwise for a transcendental
one $u$, $a_1$ would be algebraic over $K(u)$, and differentiating its
separable minimal polynomial would contradict $\partial a_1=1$.

Take either root $\lambda$ in a field extending $\mathcal F$,
adjoining it by the quadratic equation if necessary.
Then $\Omega=K(\lambda,V_1^sV_2^t)$ is a finite extension of $K$,
since the two coefficients just considered and $\lambda$ are algebraic
over $K$. From $V_i$ we
recover $V_i^*=\mathcal N/V_i$, hence $Y_i-\lambda X_i$ and
$Y_i-\lambda^{-1}X_i$, and so $a_i,b_i$. Therefore $V_i$ is
transcendental over $\Omega$ and
$[\Omega\mathcal F:\Omega(V_i)]\le4d$ by $P$ and the two quadratics
in $b_1,b_2$.
Take integers $u,v'$ with $sv'-tu=1$. For $W=V_1^u V_2^{v'}$,
$W^{-t}$ and $W^s$ are respectively $V_1$ and $V_2$ times constants
in $\Omega^\times$. For nonzero $r$,
$[\Omega(W):\Omega(W^r)]=|r|$ by grouping powers modulo $|r|$
after clearing denominators. It follows that
\[
 s,|t|\le4d\le148,\qquad b=s+|t|\le296.
\]

For each $\mu=\pm1$ set
\[
 U_1=V_1^*,\qquad
 U_2=\begin{cases}V_2^*&\mu=1,\\V_2&\mu=-1,\end{cases}\qquad
 W_\mu=U_1^{-s}U_2^{-\mu t}.
\]
This differs from $V_1^s V_2^t$ by an integral power of $\mathcal N$,
so for either root of $\lambda$ it is algebraic over $K$.
We now bound a polynomial annihilating both values.
Write $\mathcal N^b W_\mu=Z_0+Z_1\lambda$. Replace
$U_i^{-1}$ by $U_i^*/\mathcal N$ and any residual $\mathcal N$ by
$V_1V_1^*$. There are at most $3b$ factors $V_i,V_i^*$.
In the basis $1,\lambda$ multiplication by one factor increases the
degree in the five coordinates by at most seven and logarithmic norm
by at most $20h$, since each factor has degree at most three and
norm at most $(4c)^3$ in that basis and reduction of $\lambda^2$
costs at most $1+\|T\|_1$. Thus the two coefficient polynomials
have degrees at most $10^5$ and logarithmic norms at most $10^5H_0$.

Multiply $\mathcal N^b Z-Z_0-Z_1\lambda$ over the two roots of
$\lambda$. With $A=\mathcal N^b Z-Z_0$ the result
$A^2-TAZ_1+Z_1^2$ has degree at most $200001$ and logarithmic norm
at most $210000H_0$. Apply $\mathcal B$ to this result. By
Lemma~\ref{lem:elim} the degree is at most $2\cdot10^6$, the
logarithmic norm at most $2\cdot10^6 H_0$ and the leading term in
$Z$ is $\mathcal N^{8b}Z^8$. Thus elimination of $a_2$ with $P$
gives a nonzero resultant of degree at most $10^8$, degree in $Z$ at
most $8d\le296$ and logarithmic norm at most $10^9H_0$.
Indeed the leading coefficient above is independent of $a_2$, and
the logarithmic norm is bounded by
$2\cdot10^6H_c+2d\cdot10^6 H_0+\log((2\cdot10^6+d)!)$.

Take the product $F_\mu(m,Z)$ of the distinct primitive minimal
polynomials over $K$ of the two values of $W_\mu$.
Each divides this resultant over $K(a_1)$, since $a_1$ is
transcendental over $K$ and adjoining it preserves irreducibility
(clear denominators and compare degrees in $a_1$). By primitivity
the product is an integral factor. Thus
\[
 \deg F_\mu\le10^8,\qquad f=\deg_Z F_\mu\le296,\qquad
 H(F_\mu)\le10^{10}H_0,\qquad F_\mu(0,Z)\ne0,
\]
where the norm follows from Lemma~\ref{lem:elim}, and the last
assertion follows since no factor is $m$. The two roots of the
quadratic in $\lambda$ are distinct. Hence $F_\mu(m,W_\mu)=0$ in
the free quadratic algebra $\mathcal T$ itself.

\subsection{Specialization and common factors}
Write $F_\mu(m,Z)=\sum_{j=0}^f F_{\mu,j}(m)Z^j$. Multiplying
$F_\mu(m,W_\mu)$ by $U_1^{sf}U_2^{\max(\mu t,0)f}$ gives
\[
 \sum_{j=0}^f F_{\mu,j}(m)
 U_1^{s(f-j)} U_2^{\max(\mu t,0)f-\mu tj}=0 .
\]
The exponent of $U_2$ is $|t|(f-j)$ for $\mu t>0$ and $|t|j$
for $\mu t<0$. Thus all exponents are nonnegative. Reduce powers
of $\lambda$ by its monic quadratic and write the result as
$H'_0+H'_1\lambda$ with integral polynomials in the five original
coordinates. Since $1,\lambda$ form a basis over $\mathcal F$,
both coefficients vanish as germs and hence at the integral point.
Use superscript $0$ for the zero-fibre substitution with $X,Y$ in
place of $a_1,a_2$. Then $S_\mu=(H'_0)^0+\xi_1(H'_1)^0$ lies in
$\mathcal R[X,Y]$. Its evaluation at the integral point under
$\xi_i\mapsto b_i/a_i\bmod m$ is zero, since this is the reduction
of the two polynomial coefficients modulo $m$.

Consider the two quotients of $\mathcal R$ given by
$\xi_2=\xi_1$ for $\mu=1$ and $\xi_2=-k-\xi_1$ for $\mu=-1$.
Each is the quadratic domain $\Z[\xi_1]$. In the matching quotient
the specialized $U_i$ equals $\gamma_i a_i$ where
\[
 \gamma_i=(\xi_i^{-1}-1)(\xi_i-\xi_i^{-1})\ne0 .
\]
Indeed $V_i=(\lambda-1)(b_i-\lambda a_i)+km\lambda$ in the monic
quadratic algebra. In the matching quotient $U_i$ specializes by this
formula with $\lambda=\xi_i^{-1}$ and $m=0$.
The image of $S_\mu$ is therefore
\[
 \sum_{j=0}^f F_{\mu,j}(0)
 (\gamma_1X)^{s(f-j)}(\gamma_2Y)^{\max(\mu t,0)f-\mu tj}.
\]
It is nonzero since $F_\mu(0,Z)\ne0$ and the exponents of $X$ are
distinct. Its total degree is at most $(s+|t|)f=bf\le296^2$.
Each $\gamma_i$ has norm at most $c^5$ and multiplication in the
quadratic basis costs at most $c$, giving logarithmic norm at most
$H(F_\mu)+6bfh\le2\cdot10^{10} H_0$.

Over $\C$ every irreducible component away from the axes has equation
\[
 X^sY^{\mu t}=\alpha,\qquad \alpha\ne0 .
\]
Indeed factor the univariate polynomial over $\C$ and complete
$(s,\mu t)$ to a unimodular matrix. The two corresponding Laurent
monomials give an invertible change of variables. On either complex
embedding of the quotient, $Q$ has no axis factor. If a displayed
component divides $Q$, substitute $X=x_0 z^{-\mu t},Y=y_0 z^s$
through a nonzero point $(x_0,y_0)$ of that component.
The nonzero pure quadratic terms have opposite extreme exponents
when $-\mu t$ and $s$ have opposite signs. For the same sign, the
term of larger absolute exponent cannot cancel unless $|t|=s$.
Consequently $s=|t|=1$ and the component is $X=\beta Y$.

Dividing $Q$ by $s_1's_2'$ over $\C$ and comparing constants gives
\[
 w=2(k-2)^2q(u_2/s_1'-u_1/s_2').
\]
As $s_2'=\mu s_1'$ and $s_1'$ is irrational, we obtain $w=0$ and
$u_1=\mu u_2$. Thus at most one sign admits a common component.
The quadratic terms give $(1-\xi_1)\beta^2=1-\xi_2$.
For $k>0$ the linear terms give
$(k-1+\xi_1)\beta=k-1+\xi_2$, with
$k-1+\xi_i=-1-\xi_i^{-1}\ne0$. For $\mu=-1$ this implies
$\beta=\xi_1$ and then $\xi_1^3=-1$, forcing $k=2$ or $k=-1$.
For $\mu=1$ we get $\beta=1$, and $X-Y$ occurs only once since the
mixed coefficient is zero. When $k=0$, $Q$ is proportional to
$X^2-Y^2$ for $\mu=1$ and to $X^2-\xi_1 Y^2$ for $\mu=-1$,
using $\xi_1^2=-1$.

\subsection{Combining the two signs}
If no common component occurs put $D_*=1$. Otherwise use, in the
full ring $\mathcal R[X,Y]$,
\[
 D_*=
 \begin{cases}
 X-Y & k>0,\\
 X^2-Y^2 & k=0,\ \mu=1,\\
 X^2+\xi_2Y^2 & k=0,\ \mu=-1,
 \end{cases}
\]
with the unique sign just determined. In the quotient where the common
component occurs divide $Q$ by the image of $D_*$. The division is
integral since $D_*$ is monic in $X$. In every other quotient keep
$Q$ unchanged. Denote the resulting polynomial by $Q_\mu$.
It is coprime to $S_\mu$ in each complex embedding. Its degree is
at most two and logarithmic norm at most $H_0$, as follows from
the formula for $Q$ by replacing $\xi_2$ and, in the division case,
retaining the leading quadratic coefficient and at most the linear
coefficient after division by $X-Y$.

Take $R_\mu(X)$ to be the resultant in $Y$ of $Q_\mu,S_\mu$,
using $Q_\mu$ itself if it is constant. It is nonzero and in the
corresponding quotient
\[
 D_* R_\mu\in(Q,S_\mu).
\]
Indeed multiply the determinant identity by $D_*$ in both cases.
We have $\deg R_\mu\le2\cdot10^5$ and $H(R_\mu)\le10^{11} H_0$.
The latter follows from the bound
\[
 10^5 H_0+2\cdot2\cdot10^{10}H_0+
 \log((10^5+2)!)+(10^5+2)h
\]
allowing for reduction in the quadratic basis. Form
\[
 R=(R_+\overline{R_+})(R_-\overline{R_-})\in\Z[X]\setminus\{0\},
\]
taking each norm in its own quadratic quotient, with conjugation
$\xi_1\mapsto-k-\xi_1$. In each quotient $R$ is therefore a multiple
of $R_\mu$, so $D_*R\in(Q,S_\mu)$ there.
Then $\deg(\delta R)\le8\cdot10^5$ and $H(\delta R)\le10^{13}H_0$,
since conjugation costs at most $c$ in norm.

Put $E_+=\xi_2+k+\xi_1$, $E_-=\xi_2-\xi_1$. We have
$E_+E_-=0$ and $E_+-E_-=s_1'$. For the positive quotient the kernel
of reduction is generated by $E_-$ and for the negative one by $E_+$.
Thus multiplying the respective ideal identities for $D_* R$ by
$E_+$ and $E_-$ lifts them to $\mathcal R[X,Y]$. Subtract and multiply
by $s_1'$ to get $\delta D_*R\in(Q,S_+,S_-)$. In particular
\[
 m\mid \delta D_* R(a_1)
\]
where the four possible integral values of $D_*$ are
$1,a_1-a_2,a_1^2-a_2^2,a_1^2+a_2b_2$. All are nonzero since
$a_1\ne a_2$.

Let $g=\gcd(m,|\delta R(a_1)|)$. For $g\ge\exp(L/10^9)$
we have already derived a contradiction from \eqref{eq:ioneside}.
Otherwise $m/g\mid D_*$ and $m/g>\sqrt m\ge a_i$, leaving only
the last two cases, with $k=0$. Put
\[
 f_i=3a_i b_i-m=(a_i^2+b_i^2)/m\le2m/a_i^2,
\]
using $a_i b_i\le m$. For the difference of squares some
$a_i^2\ge m/g$. For the sum, $3D_*\equiv3a_1^2+f_2\bmod m$,
so the positive integer on the right is at least $m/g$.
Hence $a_1^2\ge m/(6g)$ or $f_2\ge m/(2g)$.
Whenever $a_i^2\ge m/(6g)$ we have $f_i\le12g$, while
$f_2\ge m/(2g)$ implies $a_2^2\le4g$.
In all cases a nonconstant coordinate $a_i$ or exchanged coordinate
$f_i$ has logarithmic value at most $2L/10^9$.
By \eqref{eq:ielim} with $r=2$, $U=\log4$ we can take
\[
 D=592,\qquad H=10^4 H_0+296 L/10^9 .
\]
Now \eqref{eq:interpbound} gives
$L<10^{20}H_*+0.022L$, the final contradiction.
This proves Proposition~\ref{prop:tangent}.\hfill$\square$

\section{A projection with one equation}\label{sec:projection}

Suppose $k\ne2$ and $L>Zh$ for two distinct representations. In this section put
\[
 D=10^{91},\quad G=10^{16}D^2,\quad t=L/D^2,\quad l=L/D,\quad
 \ell=100l,\qquad I=10^5\ell=10^{-84}L .
\]
We have $10^6(h+\log(2L+2)+\log D)<t$ since $h<L/Z$ and $\log(2L+2)<\sqrt L$. Descend independently on both sides until the least coordinate first has logarithm at most $t$. Write the resulting triple $u\le y\le z$. If descent took place, both retained entries in the last exchange have logarithm greater than $t$. Hence the new entry is $u$ and $\log y>t$. Otherwise $\log y\ge L-t-h>t$. Call a side large if $\log z>l$ and small otherwise.

Give all three entries weight one. Going back up, exchange $u$ first if the path is nonempty, then retain the latest maximum at each step. Each new weight is the sum of the retained weights. Let $w$ be the final maximum weight. After the first step every entry has logarithm at least its weight times $\log y$ by \eqref{eq:growth}. Hence, also for the empty path,
\[
 w\le L/\log y\le D^2,\qquad A=\lceil\log z/l\rceil\in[1,D].
\]
For $s=\log z/l>1$ we have $\log y\ge\log z-t-h>(s-2/D)l$, so on
a large side
\[
 A\ge2,\qquad w\le D/(s-2/D)\le1.01D,\qquad
 Aw\le D(s+1)/(s-2/D)\le2.01D .
\]
As in Lemma~\ref{lem:labels}, the polynomial giving the final maximum
has degree at most $w$ and norm at most $(2c)^{w-1}$.

For $r$ large sides put
\[
\begin{array}{c|rrr}
 r&0&1&2\\ \hline
 h_0&0&2&3\\
 j&2&4&5\\
 d&40000&32500&26300\\
 b&500000&925000&980000
\end{array}
\qquad
 j=2+h_0,\quad a_x=j+2,\quad \Delta=2^b,\quad Z>\Delta^{10^{11}} .
\]
Fix either ordering of the sides. Use four base coordinates $u_i,B_i$
for $i=1,2$ and $h_0$ auxiliary coordinates, one $P_i$ per large side
and a common $N$ if $r>0$. Denote the absolute values of the auxiliary
coordinates by $Y_1,\ldots,Y_{h_0}$ in order of increasing side index,
with $N$ last. Arrange the $a_x$ coordinates $x_i$ with $u_1,B_1$ first,
followed by the auxiliary coordinates and then $u_2,B_2$. The first $j$
coordinates are designated.

\begin{proposition}\label{prop:proj}
One can fix a positive integer $X_*$ and real centers $m_i$ with
$t<\log X_*<2l$ and $2t\le m_i\le2l$. For any $|\theta_i|\le t/100$
there are nonzero integral coordinates as above with
\begin{equation}\label{eq:projtune}
 |\log Y_i-m_i-\theta_i|<e^{-t/10}\qquad(1\le i\le h_0).
\end{equation}
If the first side is small then $X_*=B_1$ and
$|\log X_*-\log z_1|\le7\log D$. If it is large then
\begin{equation}\label{eq:anchorproj}
\begin{aligned}
 \log X_*&>l/3,\qquad
 |A_1\log X_*-\log z_1+2\log u_1|\le51A_1(h+\log D),\\
 \big|\log|B_1|+A_1\log X_*-2A_1\log|P_1|\big|&<e^{-t/2}.
\end{aligned}
\end{equation}
An integral polynomial $\mathcal F$ vanishes at $x$ and satisfies
\[
 \deg\mathcal F\le G,\qquad\log\|\mathcal F\|_1\le Gh,\qquad
 \log|x_i|\le\ell .
\]
With $\mathcal C_0=2$, $\mathcal C_1=10^5$, $\mathcal C_2=4\cdot10^7$, there are positive
integers $c_i$ and real bounds $g_i\ge1$ such that
\begin{equation}\label{eq:degreecost}
 \deg_{x_i}\mathcal F\le g_i,\qquad c_i\log|x_i|\le50l,\qquad
 c_i\le50D,\qquad
 \prod_{i\le j}(3+g_i/c_i)\prod_{i>j}g_i\le \mathcal C_rD^{6-r}.
\end{equation}
The differential restricted to the four base coordinates is nonzero.
The integral vectors of relative length $\max_i|dx_i/x_i|<e^I$
in its restricted kernel span a space of dimension at most one.
The full kernel contains $h_0$ integral columns projecting onto the
auxiliary coordinates as the same nonzero integer times the identity.
Their remaining entries vanish except for at most two in the row of
each large side's $B_i$, and all entries have modulus at most $e^\ell$.
\end{proposition}

\subsection{Conic coordinates and a common norm}
Use $M=cu-k$, $\lambda+\lambda^{-1}=M$, $\lambda>1$. Here $M\ge3$, $\lambda>2.6$ and $u\le\lambda\le cu$. Conjugation again interchanges $\lambda,\lambda^{-1}$. Put
\[
 V=(y-z)+(z-(M-1)y+ku)\lambda=V_0+V_1\lambda,\qquad
 y=\frac{ku-V_0-V_1}{M-2},\quad z=y-V_0 .
\]
Expanding $V_0^2+MV_0V_1+V_1^2$ gives
$VV^*=u^2(k^2+M-2)-(M-2)F(u,y,z)$.
With $w_0=My-ku-z$ we have $0<w_0\le y$, $z\ge2y$, and $V^*=y-z+(y-w_0)/\lambda$, so $z/4\le|V^*|\le z$. As $u\le k^2+M-2\le c^2u$,
\begin{equation}\label{eq:projV}
 0\le\log|V|-3\log u+\log z\le4h.
\end{equation}

On a small side use $B=z+\beta y$, $1\le\beta\le D^6$ integral. Thus $|\log B-\log z|\le7\log D$.
On each large side set
\[
 s_0=\lceil 2t/\log\lambda\rceil,\qquad
 r_0=\left\lfloor\frac{\log|V|}{2A\log\lambda}\right\rfloor-4s_0,
 \qquad S=s_0\log\lambda,\quad R=r_0\log\lambda .
\]
The inequalities $-\log z\le\log|V|\le3t+4h$, $\log z\le Al$ and
$\log\lambda<2t$ give
\begin{equation}\label{eq:projRS}
 2t\le S\le4t,\qquad 7t\le-R\le l/2+18t,\qquad
 8AS\le\log|V|-2AR<8AS+4At .
\end{equation}
Use positive integral coefficients $a_{00},a_{10}$, and also
$a_{01},a_{11}$ when $r=2$, with logarithms $v_{ij}$ satisfying
$|v_{ij}-3t/8|\le t/20$. For $r=1$ take
\[
 \gamma=\lambda^{r_0}(a_{00}+a_{10}\lambda^{s_0})=p+q\lambda,
 \qquad N=\gamma\gamma^* .
\]
For $r=2$ write $s_i,r_i$ for $s_0,r_0$ on side $i$. In the algebra
\[
 \Z[L_1,L_2]/(L_1^2-M_1L_1+1,L_2^2-M_2L_2+1)
\]
let $\sigma_i$ send $L_i$ to $M_i-L_i=L_i^{-1}$ and fix the other
generator. Put
\begin{align*}
 W&=a_{00}+a_{10}L_1^{s_1}+a_{01}L_2^{s_2}
                  +a_{11}L_1^{s_1}L_2^{s_2},\\
 \gamma_i&=L_i^{r_i}W\sigma_{3-i}(W),\qquad
 N=W\sigma_1(W)\sigma_2(W)\sigma_1\sigma_2(W).
\end{align*}
Successive monic divisions give the free basis $1,L_1,L_2,L_1L_2$.
Comparing coefficients of $L_i$ shows that an element fixed by
$\sigma_i$ is independent of $L_i$, since twice its linear coefficient
vanishes. Thus $\gamma_i=p_i+q_iL_i$ has integral coefficients,
$\gamma_i\sigma_i(\gamma_i)=N\in\Z$, even when the two quadratic fields
coincide. Evaluate at $L_i=\lambda_i$. All four evaluations of $W$
are positive, so $N>0$.

For $r=1$ the logarithms of $\gamma^*,\gamma,N$ differ from
$-R+v_{00},R+S+v_{10},S+v_{00}+v_{10}$ respectively by at most $e^{-t}$.
For $r=2$ the logarithms of $W$ at $(\lambda_1^{\pm1},\lambda_2^{\pm1})$,
in the order $--,+-,-+,++$, equal
\[
 v_{00},\quad S_1+v_{10},\quad S_2+v_{01},\quad S_1+S_2+v_{11}
\]
up to $e^{-3t/2}$ each. Indeed the sum of the other terms divided by
the dominant term is at most $3e^{-2t+t/10}$ in both constructions.
Consequently, up to $e^{-t}$ in each equality for $r=2$,
\begin{align*}
 \log\gamma_1^*&=-R_1+S_2+v_{00}+v_{01},&
 \log\gamma_1&=R_1+2S_1+S_2+v_{10}+v_{11},\\
 \log\gamma_2^*&=-R_2+S_1+v_{00}+v_{10},&
 \log\gamma_2&=R_2+2S_2+S_1+v_{01}+v_{11},\\
 \log N&=2S_1+2S_2+\sum_{i,j=0}^1 v_{ij}.
\end{align*}

On each large side put $U=V(\gamma^*)^{2A}=U_0+U_1\lambda$.
The coefficients $p,q,U_0,U_1$ are integral since $\lambda^{-1}=M-\lambda$.
We have $\log N\le7t$ for $r=1$ and $\log N\le18t$ for $r=2$.
In both cases
\begin{equation}\label{eq:projsep}
\begin{gathered}
 |\log\gamma|,\ |\log\gamma^*|<3l,\qquad
 \log(\gamma^*/\gamma)>7t,\\
 16At\le\log|U|\le47At,\qquad
 \log|U/U^*|>12At,\qquad
 \log|U^*|\ge-47At .
\end{gathered}
\end{equation}
Indeed $\log(\gamma^*/\gamma)\ge-2R-2S-0.2t-2e^{-t}$
and $-R\ge4S-(3t+4h)/(2A)$. Also
$0<\log\gamma^*+R\le4.86t$.
Apply \eqref{eq:projRS} to $\log|V|+2A\log\gamma^*$ for the two
bounds on $\log|U|$. Since $\log(VV^*)\le6t$,
\[
 \log|U/U^*|
 =2\log|V|+2A\log(\gamma^*/\gamma)-\log(VV^*)
 \ge12AS-0.4At-6t-1 .
\]
The lower bound for the conjugate follows from $UU^*=VV^*N^{2A}\ge1$.

\subsection{Projection and selection of roots}
For $X=X_0+X_1\lambda$ invert by
\[
 X_0=(\lambda X^*-\lambda^{-1}X)/(\lambda-\lambda^{-1}),
 \qquad X_1=(X-X^*)/(\lambda-\lambda^{-1}).
\]
Thus $p,q$ are nonzero of modulus at most $e^{4l}$, and $U_0,U_1$
are nonzero of modulus at most $e^{48At}$ by \eqref{eq:projsep} and
$\lambda^2\le e^{4t}$. Project by
\[
 P=p+\alpha q,\qquad B=U_0+\beta U_1,\qquad
 d_P=\frac{|\lambda-\alpha|}{\lambda-\lambda^{-1}},\qquad
 d_B=\frac{\beta-\lambda^{-1}}{\lambda-\lambda^{-1}} .
\]
Take integers $1\le\alpha,\beta\le D^6$ with $d_P\ge3/10$.
The excluded interval can meet $[1,D^6]$ only for $\lambda\le10D^6/7$,
and then deletes at most $6D^6/7+1$ integers. For the remaining choices
\begin{equation}\label{eq:projB}
\begin{aligned}
 \big|\log|P|-\log d_P-\log\gamma^*\big|&<e^{-t},\\
 \big|\log|B|-\log d_B-\log|V|-2A\log\gamma^*\big|&<e^{-t}.
\end{aligned}
\end{equation}
Indeed in $X_0+b_0X_1=((b_0-\lambda^{-1})X+(\lambda-b_0)X^*)/(\lambda-\lambda^{-1})$
the ratios of discarded to retained terms in modulus are at most
$(D^6+1)e^{-7t}/(0.3(\lambda-\lambda^{-1}))$ for $P$ and
$(\lambda+D^6)e^{-12At}/(1-\lambda^{-1})$ for $B$.
Each is less than $e^{-t}/2$ and $|\log(1+x)|\le2|x|$ for
$|x|\le1/2$. Also $|\log d_P|\le8\log D$ and
$|\log d_B+\log u|\le h+8\log D$ since $u\le\lambda\le cu$.
In particular
\[
 14At<\log|B|<48At,\qquad 0<\log|P|\le l/2+30t .
\]

Fix provisionally any admissible integers $a_{ij}$.
On a large side recover $q,U_1$ using the following equation for $X_1$ with $P_X=X_0+b_0X_1$,
\begin{equation}\label{eq:quadbig}
 (b_0^2-Mb_0+1)X_1^2+(M-2b_0)P_X X_1+P_X^2-XX^*=0 .
\end{equation}
Use $(b_0,P_X,XX^*)=(\alpha,P,N)$ and $(\beta,B,u^2(k^2+M-2)N^{2A})$ respectively. Since $(M-1)^2<M^2-4<M^2$ the leading coefficients are nonzero. Interchanging the two summands of the projection formula preserves
both the projection and the norm. Thus the alternative solution replaces $X$ by $(\lambda-b_0)X^*/(b_0-\lambda^{-1})$. As $V=U\gamma^{2A}/N^{2A}$, changing either root makes $V$ nonconstant in an independent parameter with $VV^*$ fixed.

On a small side use $z=B-\beta y$ and
\begin{equation}\label{eq:quadsmall}
 (1+M\beta+\beta^2)y^2+\big(ku(1-\beta)-(M+2\beta)B\big)y+u^2+kuB+B^2=0 .
\end{equation}
The other root differs from $y$ by
$-((2y-Mz+ku)-\beta(2z-My+ku))/(1+M\beta+\beta^2)$.
Here $2z-My+ku=z-w_0>0$, so the other point varies nontrivially. Both coordinates have a common quadratic denominator and numerators of degree at most two. Since $V,V^*$ determine them and $VV^*$ is fixed, $V$ varies as well.

For fixed $u$ the Laurent expressions for $y,z$ in $V$ have coefficients of $V$ equal to
\[
 -\frac1{(\lambda-1)(\lambda-\lambda^{-1})},\qquad
 -\frac1{\lambda(\lambda-1)(\lambda-\lambda^{-1})}
\]
respectively, by inversion. The first ascent discards $u$ and all subsequent ones retain the newest entry, so positive leading exponents add, strictly exceeding the discarded exponent. Thus the maximum is nonconstant in $V$, with exponents between $-w$ and $w$. On every branch using a changed root the difference of reconstructed maxima is nonzero as a rational function, since parameters on the two sides are independent. This also covers the empty return path, whose maximum is $z$. The numerator of the difference after clearing denominators has degree in each large-side parameter at most $4Aw\le9D$ by the fractional linear replacement and in each small-side parameter at most $2w\le2D^2$. Multiply the at most fifteen such numerators and the at most four conditions excluding double roots (each linear after multiplying the root difference by the leading coefficient). The nonzero product has degree below $300D^2<D^6/8$ in each parameter. Each allowed set has more than $D^6/8$ elements. A nonzero polynomial of degree less than the set size in each variable cannot vanish on the whole product of the sets. Otherwise univariate interpolation in the last variable makes each coefficient vanish on the remaining product, giving a contradiction by induction. This selects all projection parameters for the provisional coefficients.

Keep the projection parameters fixed. The same conditions impose a
nonzero polynomial restriction on the $a_{ij}$, since they hold at the
initial choice. Indeed each branch replaces $V$ on a large side by
a product of a fixed scalar, one of $V,V^*$, and $(\gamma/\gamma^*)^e$ with
$e\in\{0,2A,-2A\}$, by the two replacement formulas. Multiplication by
$(\gamma\gamma^*)^{2Aw}$ clears the Laurent expression and gives
degree at most $8Aw$ in the $a_{ij}$, since each conjugate of $\gamma$
has degree at most two. Each root derivative has degree at most $4A$.
The whole product thus has degree less than $D^6$ in each coefficient.

If the first side is small take $X_*=B_1$. Otherwise put
\[
 X_*=\left\lfloor\exp\left(
 \frac{-\log|V^{[1]}|-\log d_{B,1}+2A_1\log d_{P,1}}{A_1}
 \right)\right\rfloor .
\]
Here $V^{[1]}$ denotes $V$ on the first side. The exponent differs from $(\log z_1-2\log u_1)/A_1$ by at most
$50(h+\log D)$ by \eqref{eq:projV} and the bounds on $d_P,d_B$.
As $(A_1-1)l<\log z_1\le A_1 l$ and $A_1\ge2$, it lies in
$(0.4l,1.1l)$. Taking the integer part of the exponential changes its logarithm by at most
$2e^{-0.4l}$, giving \eqref{eq:anchorproj} by \eqref{eq:projB}.
This integer is independent of the final choice of the $a_{ij}$.

Choose the centers $m_i$ by putting $v_{ij}=3t/8$ in the approximations
to $\log\gamma_i^*+\log d_{P,i}$ and $\log N$ above. For $r=1$ they are
$-R+3t/8+\log d_P,S+3t/4$. For $r=2$ they are
$-R_i+S_{3-i}+3t/4+\log d_{P,i}$ for $i=1,2$, and
$2S_1+2S_2+3t/2$. These lie in $[2t,2l]$ by \eqref{eq:projRS}.
To achieve the desired shifts, change the target values of the
$v_{ij}$ in order $00,10,01,11$ by
\[
 (\theta_1,\theta_2-\theta_1)\quad(r=1),\qquad
 (0,\theta_2,\theta_1,\theta_3-\theta_1-\theta_2)\quad(r=2).
\]
All shifts are at most $3t/100$ in modulus. Allowing $e^{-t/8}$
on either side of each new logarithm gives more than $D^6$ integers
in each interval, since its length after exponentiation is at least
$2e^{(3/8-3/100-1/8)t}$. The same univariate root count avoids all
excluded choices. The resulting errors are at most $4e^{-t/8}+2e^{-t}$,
which gives \eqref{eq:projtune}.

\subsection{Degrees and coefficient norms}
When $r=2$ use separate variables $N_1,N_2$ until the last elimination,
then substitute $N$ for both. First bound the total degree and norm.
Assign weight two to $q$ or $y$ when eliminated, weight $2A+3$ to $U_1,B$ on a large side, and one to every other retained variable. Count weights separately on each side. To recover $V$ multiply the components of $U$ by $\gamma$ successively $2A$ times and divide by $N^{2A}$. Using $\lambda^2=M\lambda-1$, each multiplication increases weight by at most three and multiplies the sum of the norms by at most $(D^6+2)(2c+2)$. Initially $U_0=B-\beta U_1$, of weight $2A+3$, and the sum of norms is at most $D^6+2$. Thus with denominator $(M-2)N^{2A}$ the three numerators for $u,y,z$ and this denominator have weights at most $30A$ and log norms at most $100A(h+\log D)$. Homogenizing the ascent to degree $w$ gives side weight at most $30Aw\le120D$. On a small side $z=B-\beta y$ gives weight at most $2w$ and log norm at most $w\log(D^6+1)+(w-1)\log(2c)$. Consequently the difference $J$ of the maxima with denominators cleared has total weight at most $200D^2$ and log norm at most $1000D^2(h+\log D)$.

For this norm calculation use $\log\max(1,\|H\|_1)$ even before establishing nonvanishing. For each quadratic take the product over its roots $\rho,\tau$ times the leading coefficient $a$ raised to the current degree $e$ in that variable. Write $\rho+\tau=b'/a$, $\rho\tau=c_0/a$ and let $m_0$ denote the eliminated weight. The weights of $a,b',c_0$ are at most $1,m_0+1,2m_0$ by \eqref{eq:quadbig} and \eqref{eq:quadsmall}. For current coefficients $H_i$, paired indices $i>j'$ contribute
\[
 H_iH_{j'}a^{e-i}c_0^{j'} S_{i-j'},\qquad
 S_s=a^s(\rho^s+\tau^s),\quad S_0=2,\quad S_1=b',\quad
 S_s=b'S_{s-1}-ac_0 S_{s-2}\quad(s\ge2).
\]
The diagonal gives $H_i^2 a^{e-i}c_0^i$. Thus all coefficients remain integral. The weight of $S_s$ is at most $(m_0+1)s$. If the previous side weight is $R$, the new one is at most $2R+e\le3R$, while the other side's weight at most doubles. Total weight at most triples. For $T=\exp(20(h+\log D))$, each quadratic coefficient has norm at most $T$ since $N^{2A}$ is a monomial. Thus $\|S_s\|_1\le2(2T)^s$. For old total weight $R'$ and log norm $U'$ the new log norm is at most $2U'+50R'(h+\log D)$. After at most four eliminations the successive bounds in units of $D^2$ and $D^2(h+\log D)$ are
\[
 (200,1000),\ (600,12000),\ (1800,54000),\
 (5400,198000),\ (16200,666000).
\]
The substitution $N_1=N_2=N$ increases neither quantity, giving the
asserted $G,Gh$ bounds since $666000(h+\log D)<10^{16}h$.

For the individual degrees the recurrence gives
$\deg S_s\le s\max\{\deg b',(\deg a+\deg c_0)/2\}$ for any
nonnegative grading. In estimating one side, divide all its degree
bounds, including $e$, by $2^{b_{\rm opp}}$ after $b_{\rm opp}$ eliminations on the other
side. Indeed the opposite quadratic coefficients have degree zero on
the given side, so an opposite elimination at most doubles the bounds.
The estimates for an elimination on the given side are homogeneous
in its previous degree bounds and $e$. Keep $N_1,N_2$ separate
throughout this calculation. On a small side the coefficient of $y^i$ has
degree at most $w-i$ in either $u$ or $B$. The quadratic coefficients
$a,b',c_0$ have $u$-degrees at most $1,1,2$ and $B$-degrees at most
$0,1,2$. Thus the paired term has $u$-degree at most
$2w+e-(i+j')/2\le3w$ and $B$-degree at most $2w$.

On a large side write $\deg_{q,P}$ and $\deg_{U_1,B}$ for degrees in
the indicated pairs. Before elimination, every monomial satisfies
\[
 \deg_u\le(2A+2)w,\quad
 \deg_{q,P}\le2Aw,\quad\deg_{U_1,B}\le w,\quad
 \deg_N+\tfrac12\deg_{q,P}+A\deg_{U_1,B}\le2Aw .
\]
Indeed each multiplication by $\gamma$ costs at most one power of $u$
and one degree in $q,P$. For the last grading the numerator
$U\gamma^{2A}$ and denominator $N^{2A}$ both have weight $2A$.
Eliminate $q$ first and $U_1$ second. In each of the last three
gradings, for a root variable of weight $\mu$ the coefficient weights
are bounded by $0,\mu,2\mu$. Thus the paired formula at most doubles
each bound, since its factors other than $H_iH_{j'}$ cost at most
$(i+j')\mu$. For $u$ the degrees of $a,b',c_0$ are at most $1,1,0$
at the first elimination and $1,1,3$ at the second. The extra degrees
beyond doubling are at most $e\le2Aw$ and $3e\le6w$, respectively.
Consequently the normalized bounds are
\[
 \deg_u\le(12A+14)w\le19Aw\le38.19D,\qquad
 \deg_P,\deg_N\le8Aw,\qquad\deg_B\le4w .
\]
Restore the factors $2^{b_{\rm opp}}$. In the table the letters
$\mathrm{s},\mathrm{l}$ denote small and large. The first letter
indicates the side being estimated and the second its opposite. This gives
\[
\begin{array}{c|cccc}
 &g_u&g_B&g_P&g_N\\ \hline
 \mathrm{ss}&6w&4w&-&-\\
 \mathrm{sl}&12w&8w&-&-\\
 \mathrm{ls}&77D&\min(17D/A,9D)&33D&33D\\
 \mathrm{ll}&154D&\min(33D/A,17D)&65D&130D
\end{array}
\]
Here the common $N$ receives the sum of the two bounds $65D$.
Take $c_u=50D$, $c_P=98$, $c_N=7D$ for $r=1$ and $c_N=2D$ for
$r=2$. Use $c_B=\max(1,\lfloor23w/D\rfloor)$ on small sides and
$c_B=\lfloor D/A\rfloor$ on large ones.
The height bounds follow from those on $B,P,N$ above and, on a small
side, $\log B<2l$ and $w\log B\le L+w(t+h+7\log D)\le2.01L$.
Using $\max(1,\lfloor x\rfloor)\ge x/2$ for $x\ge0$ gives the following
bounds for the designated factors and the product of the last two degrees.
\[
\begin{array}{c|l|l}
 & (3+g_i/c_i)_{i\le j}&g_{j+1}g_{j+2}\\ \hline
 \mathrm{ss}&0.13D,\ 0.35D&24D^4\\
 \mathrm{ls}&5,\ 37,\ 0.37D,\ 8&96D^4\\
 \mathrm{sl}&0.25D,\ 0.7D,\ 0.37D,\ 8&77\cdot17D^2\\
 \mathrm{ll}&7,\ 69,\ 0.67D,\ 0.67D,\ 68&154\cdot17D^2
\end{array}
\]
Multiplying across each row gives \eqref{eq:degreecost}.

Denote the polynomial obtained by eliminating all quadratic roots by $\mathcal F$. All roots have formal expansions around the chosen point, obtained recursively by dividing by their nonzero root derivatives. Exactly one factor in the product vanishes, so $d\mathcal F_x$ is a nonzero scalar multiple of the differential of the actual difference of maxima.

\subsection{Lifting tangent vectors}
On a large side the two norm equations describe the original surface
with two freely varying scalars $p,q$. The forward formulas for
$\gamma,N,U$ give these equations and the formulas for $V,y,z$
invert them since $N\ne0$ and the norm identity for $V$ is equivalent
to $F(u,y,z)=0$. At fixed $u,y,z$ the matrix of $(dP,dN)$ in $dp,dq$
is
\[
 \mathcal L=\begin{pmatrix}1&\alpha\\2p+Mq&Mp+2q\end{pmatrix},
 \qquad
 \det\mathcal L=(M-2\alpha)P+2(\alpha^2-M\alpha+1)q\ne0
\]
by the simplicity of the root $q$. Thus every motion of $u,y,z$ on
the surface lifts uniquely with $P,N$ held fixed. The simple root
$U_1$ then gives the inverse differential from $u,B$. This argument
applies with both norms fixed at the same value. On a small side
\eqref{eq:quadsmall} gives the inverse differential directly.

The two terminal maxima can vary independently, since ascent is a
composition of polynomial automorphisms of the surface and at each
terminal point the partial derivative in the middle entry is nonzero
by Section~\ref{sec:descent}. Therefore $d\mathcal F_x$ is nonzero
on the four base coordinates. Its kernel there maps injectively into
the space of simultaneous tangent vectors of Proposition~\ref{prop:tangent}.

Let $e_0=\max |dx_i/x_i|<e^I$ for a nonzero integral tangent vector in the four base coordinates. All clearing factors depend only on the point, so the same factors apply to every vector. Multiply by the product of the nonzero integral root derivatives in \eqref{eq:quadbig}, \eqref{eq:quadsmall}. Each of these at most four factors is below $e^{4\ell}$ in modulus and the other terms in each differential have absolute sum below $e_0e^{7\ell}$. Indeed the actual roots and retained coordinates have moduli at most $e^\ell$, $M,k,1+D^6\le e^{2t}$ and $(2A+1)\log N\le(2D+1)18t<54l$. The leading and middle coefficients have moduli below $e^{6t}$ and $e^{\ell+6t}$. The factor $u^2(k^2+M-2)N^{2A}$ has modulus at most $e^{6t+54l}$, and termwise differentiation of the expanded coefficients costs a factor at most $(2D+5)e_0$. These estimates account for both the terms in $X_1$ and those in $P_X$ of \eqref{eq:quadbig}, and \eqref{eq:quadsmall} has the same bounds. Implicit differentiation divides by the corresponding root derivative, so after clearing, the differentials of the roots are integral and bounded in modulus by $e_0 e^{19\ell}$ from the three other factors. After recovering $p,U_0$ or $z$ by subtraction all relative lengths are at most $\mathcal E=e_0e^{25\ell}$, since the denominators of these relative lengths are nonzero integers.

On large sides one further integral multiplier suffices,
\[
 \prod_{\rm large}(M-2)^2N^{2A+1}\le e^{120l}.
\]
Indeed differentiation of $U\gamma^{2A}/N^{2A}$ costs one more $N$, and that of $y$ one more $M-2$. The two-component computations use $\lambda^2=M\lambda-1$ throughout. Before this last multiplication,
$|d\lambda/\lambda|=|dM|/\sqrt{M^2-4}\le4\mathcal E$.
Both conjugate values of $\gamma,U$ have modulus at least $e^{-47l}$ and their differentials have modulus at most $10\mathcal E e^{48l+2t}$. Thus their relative differentials are at most $\mathcal E e^{100l}$, and those of $V=U/(\gamma^*)^{2A}$ and $V^*$ at most $\mathcal E e^{110l}$. Inverting the two components, using $|V|,|V^*|\le10M^2z$ and $\lambda-\lambda^{-1}\ge1$, gives
\[
 |dV_0|,|dV_1|\le10^4M^3z\mathcal E e^{110l}.
\]
Substitution in $y,z$ with $z/y\le cu$ and $M\le e^{2t}$ bounds the
relative lengths by $\mathcal E e^{140l}$, including on small sides.
Multiply by the last clearing factor and transport up the two paths.
Lemma~\ref{lem:rootbasis} gives relative lengths below
$\mathcal E e^{400l}$ since $10^6(L+1)^{20}<e^{140l}$.
The same multipliers apply to all vectors, so two independent short
vectors yield two independent integral images, contradicting
Proposition~\ref{prop:tangent} since
\[
 L\le10^{83}\big(2(I+25\ell)+800l+h+\log(2L+2)\big)
 <10^{83}\big(2(10^7+2500)+801\big)l<L .
\]

\begin{proof}[Completion of the proof of Proposition~\ref{prop:proj}]
Hold both triples fixed. For $r>0$ set
$D_*=\prod_{\rm large}\det\mathcal L_i$.
For each auxiliary coordinate vary it by $D_*$ and keep the others
fixed, using the same $dN$ on both sides when $r=2$.
On each large side take $(dp,dq)^t=\mathcal L^{-1}(dP,dN)^t$.
These are integral by the adjugate formula. The induced $dU$ and
$dB$ are integral by polynomial differentiation at fixed $M$.
Each resulting column lies in the kernel because the two reconstructed
maxima are fixed. Only the columns for $P_i$ and $N$ can affect the
row of $B_i$.

The entries of $\mathcal L$ have modulus at most $e^{5l}$ and its
determinant has modulus below $e^{6l}$ by $|p|,|q|\le e^{4l}$ and
$M,\alpha\le e^{2t}$. Hence $|D_*|<e^{12l}$, and after canceling
the determinant on the given side, $|dp|,|dq|\le2e^{11l}$.
Both embeddings of $d\gamma$ have modulus at most $e^{14l}$.
In either embedding $|U|\le e^{47l}$ and $|\gamma^*|\ge e^{-3l}$,
so $dU=2AU\,d\gamma^*/\gamma^*$ has modulus at most $2De^{64l}$.
The projection formula gives $|dB|\le e^{70l}$. This proves the
claimed column bounds and completes the proof.
\end{proof}

\section{Witt arithmetic and elimination}\label{sec:witt}

We give the elimination argument for up to six designated rows. Its
degree estimate uses two gradings. The first measures orders of
translation, and the second controls the cost of eliminating the higher
components.

\subsection{Operations on rows}
In this section $p$ is a prime, $d\ge1$ and $n=d+1$.
For rows $X_i=(X_{i0},\ldots,X_{id})$ give the monomial $X^\beta$
weight and level
\[
 w(\beta)=\sum_{i,a}p^a\beta_{ia},\qquad
 l(\beta)=\sum_{i,a}a p^a\beta_{ia}.
\]
For a polynomial use the respective maxima on its support, with
maximum $-\infty$ for the zero polynomial. We also take weights and
levels in specified subsets of the variables.

For a single row $X$ use ghost polynomials
\[
 g_a(X)=\sum_{b=0}^a p^b X_b^{p^{a-b}}\qquad(0\le a\le d).
\]
Witt addition $+_W$, negation and multiplication are defined by
performing the corresponding operations on the ghosts. To check
integrality in the polynomial ring over $\Z$, let $\phi$ replace
all indeterminates by their $p$th powers. For every integral polynomial
$A$ one has $A^p\equiv\phi(A)\pmod p$, and taking $p$th powers
strengthens a congruence modulo $p^b$ to one modulo $p^{b+1}$ for
$b\ge1$, by the binomial theorem. Hence
$g_a(X)\equiv\phi(g_{a-1}(X))\pmod{p^a}$ for $a\ge1$.
This congruence is preserved by the indicated operations.
Conversely, to recover a row $Z$ from polynomials $G_a$ satisfying
these congruences, start with $Z_0=G_0$. At step $a$ we have
\[
 \sum_{b<a}p^b Z_b^{p^{a-b}}\equiv
 \phi(g_{a-1}(Z))=\phi(G_{a-1})\equiv G_a\pmod{p^a},
\]
so solving $g_a(Z)=G_a$ gives an integral polynomial $Z_a$.
Over $\Q$ the ghosts determine the row. Thus the ring identities hold
as integral polynomial identities and specialize to any commutative
base ring, with unit $(1,0,\ldots,0)$. We often suppress Witt operation
signs on rows.

By the recursion, component $a$ of a sum or negative is homogeneous
of weight $p^a$, and for a product it has this weight separately in
each factor. Component $a$ of $X+_W Y$ is $X_a+Y_a$ plus mixed terms
in lower components, since setting either row to zero gives the other.
Addition and negation do not increase total level under substitution,
as all indices entering component $a$ are at most $a$.

Over a ring of characteristic $p$ write $[x]=(x,0,\ldots,0)$, let
$V$ shift components one place to the right, inserting zero and
truncating, and write $Y^{(p)}=(Y_a^p)_a$. Then
\[
 X=\sum_{a=0}^d V^a[X_a],\qquad
 [x]Y=(x^{p^a}Y_a)_a,\qquad V(X)Y=V(XY^{(p)}).
\]
The first two identities follow directly on ghosts over $\Z$.
For the last, the ghost difference at $a\ge1$ over $\Z$ is
$p^{a+1}g_{a-1}(X)Y_a$ and the zeroth difference is zero.
Inductively, congruence of the earlier components modulo $p$
makes their contributions to this difference divisible by $p^{a+1}$,
so the $a$th components also agree modulo $p$. Consequently
\[
 V^a[x]V^b[y]=V^{a+b}[x^{p^b}y^{p^a}],
\]
with zero for $a+b>d$. The monomial on the right has level
$a p^a p^b+b p^b p^a=(a+b)p^{a+b}$ when retained, with
$x=X_a$ and $y=Y_b$. In forming component $c$ of the sum of such
rows, the indices $k$ used have $k\le c$ and multiplicities satisfying
$\sum_k m_k p^k=p^c$. The level is at most
$\sum_k m_k k p^k\le c p^c$. Thus multiplication also does not
increase total level.
Integer coefficients are interpreted under the unital map to the
Witt ring. They may first be treated as independent rows and then
specialized.

We will use the polynomial divisibility
\begin{equation}\label{eq:wittdiv}
 U_0^{(r-a)p^a}\mid (U^rY)_a\qquad(r\ge a).
\end{equation}
In the expansion into products of shifted single components, a
summand supported at $b\le a$ has total shift $b$, so at least $r-b$
of the $U$ factors use component zero. Each contributes $U_0^{p^b}$
by the product formula. Summing these rows to form component $a$
gives \eqref{eq:wittdiv} by homogeneity of weight $p^a$.

Let $v$ denote the logarithm of a non-Archimedean multiplicative
seminorm trivial on nonzero constants, with $v(0)=-\infty$. Put
\[
 \lambda(X)=v(X_0),\qquad
 \|X\|=\max_{0\le a\le d}p^{-a}v(X_a).
\]
The size of a sum is at most the maximum of the sizes, negation
preserves size, and $\|XY\|\le\|X\|+\|Y\|$, by the weight formulas.
If $X_0$ is a unit, then $X=[X_0](1+T)$ with $T_0=0$ and
$\|T\|\le\|X\|-\lambda(X)$. Indeed one can take the higher components
of $T$ from $[X_0^{-1}]X$ by the sum formula for shifted components.
Now $T^n=0$ by the shift formula for products, so $X$ is invertible.
The finite geometric sum and $\|X\|-\lambda(X)\ge0$ give
\begin{equation}\label{eq:wittinv}
 \|X^{-1}\|\le(n-1)\|X\|-n\lambda(X).
\end{equation}

\subsection{The elimination bound}
Let $\Bbbk$ be a perfect field of characteristic $p$. For a component
polynomial over $\Bbbk$ in $j$ rows define
\[
 D^\beta f(X)=[Y^\beta]f(X+_W Y)
\]
by rowwise addition. Thus $w(D^\beta f)\le w(f)-w(\beta)$ for
nonzero coefficients, and $l(D^\beta f)\le l(f)$.

\begin{lemma}\label{lem:wittout}
Let $2\le j\le6$, $t=jd$, and suppose $0\ne f\in\Bbbk[X]$ has weight
at most $\gamma$ and level at most $E$. Assume
\[
 \begin{gathered}
 0<\xi<\theta\le\gamma,\quad \theta'=\theta-\xi,\quad
 E\ge d\theta',\quad p>2t(t\gamma/\xi)^t,\\
 C_j=2(t+1)\frac{\gamma}{\theta'}
       \frac{(E/\theta')^t}{(d!)^j},\qquad D_1\ge2C_j.
 \end{gathered}
\]
Let $x$ consist of $j$ rows in a $\Bbbk$-algebra with $v$ as above,
trivial on $\Bbbk^\times$. Suppose for some $\sigma>0$ that
\[
 \|x_i\|\le\sigma,\quad b_i=v(x_{i0})>0,\qquad
 w(\beta)<\theta\ \Longrightarrow\
 v(D^\beta f(x))\le-\theta D_1\sigma .
\]
Then some $0\ne z\in\Z^j$ satisfies
\[
 \max_i |z_i|\le640 C_j,\qquad \sum_i z_i b_i=0 .
\]
\end{lemma}

We prove the lemma in steps. We may work over valued extension fields
of $\Bbbk$, since the seminorm kernel is prime by multiplicativity
and $v$ extends from the quotient to its fraction field by subtraction.

\subsection{Translation estimates and derivations}
Consider data $(x,v,\sigma,\rho)$ over any such field with
$\sigma,\rho\ge0$ and $\|x_i\|\le\sigma$. Say $g$ has type $(y,\eta)$
on a collection of these data if $w(g)\le y$ and throughout the
collection
\begin{equation}\label{eq:witttype}
 v(D^\alpha g(x))-\rho w(\alpha)\le y\sigma-\eta\rho
 \qquad\text{for all }\alpha .
\end{equation}
A weight bound $y$ alone gives type $(y,0)$ by homogeneity.
Types add under products by convolution, and a common type is
preserved by sums. We may increase $y$ or decrease $\eta$.
Associativity gives
\[
 D^\alpha D^\beta g=[U^\alpha Y^\beta]g(X+_W(U+_W Y)).
\]
This is a $\Bbbk$-linear combination of $D^\mu g$ with
$w(\mu)=w(\alpha)+w(\beta)$. Hence $D^\beta g$ has type
$(y,\eta-w(\beta))$ if $g$ has type $(y,\eta)$.
For $a>0$ let $\mathcal D(a)$ consist of all the data for which $f$
has type $(\gamma,a)$.

Call a set of component indices initial if its intersection with each
row is an initial segment starting at zero. We use initial sets containing
$S=\{(i,0):1\le i\le j\}$. On the polynomial ring in such a set,
$L_{ib}=D^{e_{ib}}$ for a unit multi-index is a derivation by the
product rule. By triangularity it is $\partial/\partial X_{ib}$ plus
a polynomial combination of higher partials in the same row. For
successive components in the set,
\begin{equation}\label{eq:wittder}
 L_{ib}^p=L_{i,b+1}
\end{equation}
under iteration. Indeed, add $p$ rows of increments supported at
$(i,b)$ with independent entries $T_1,\ldots,T_p$. Extracting the
coefficient of $T_1\cdots T_p$ gives the left side. It also gives
the coefficient of $T^p$ after setting all entries equal to $T$,
since the remaining exponent vectors of degree $p$ occur in cyclic
orbits of size $p$ with equal coefficients. By the ghosts over $\Z$,
the sum of the equal increments has components $pT$ and
$(1-p^{p-1})T^p$ at $b,b+1$, zero below $b$ and multiples of
$T^{p^a}$ at $b+a$ for $a\ge2$ by homogeneity. Reducing modulo $p$
proves \eqref{eq:wittder}.

\subsection{An elimination determinant}
Let $A\supseteq S$ be initial, omitting a set $I$ of $s\ge1$ indices.
For $q=(i,b)\in I$ write $w_q=p^b$, and choose $a_q>0$ nondecreasing
in $b$ within each row. Write
\[
 \Lambda(\alpha)=\sum_{q\in I}a_q w_q\alpha_q
\]
and use its maximum on polynomial supports.
Suppose a finite family $\mathcal G$ has common type $(\gamma,\tau)$
on a fixed collection, with $\tau>0$, and
$\Lambda(g)\le R$ for $g\in\mathcal G$, where $R\ge\tau\max_q a_q$.
Suppose further that
\[
 0\ne B_0=\sum_{g\in\mathcal G} b_g g\in\Bbbk[X_A],
 \qquad b_g\in\Bbbk[X].
\]
We claim there is a nonzero $H\in\Bbbk[X_A]$ of type $(c_s\eta,\eta)$
on the same collection for some $\eta>0$, where
\begin{equation}\label{eq:wittcost}
 c_s=2(s+1)\frac{\gamma}{\tau}
       \left(\frac R\tau\right)^s\frac1{\prod_{q\in I}a_q}.
\end{equation}

Set $Y_A=0$ in the translation $X+_W Y$, so $X_A$ is fixed. At
$q\in I$ the translated component has leading term $Y_q$ in the
$\Lambda$-weight of $Y$. Indeed every mixed term spends positive
weight on $X$ and only uses lower components, whose $a$'s on $I$
are at most $a_q$. Put
\[
 C_0=R+\max_{b_g\ne0}\Lambda(b_g),\qquad
 A_0=\sum_{q\in I}a_q w_q.
\]
For a large real $Q>C_0$ use columns indexed by the nonnegative
multi-indices $\mathcal B=\{\beta\text{ on }I:\Lambda(\beta)\le Q\}$.
Take the $Y$-coefficient rows of
\[
 U(X+_W Y)Y^\alpha,\qquad rR+\Lambda(\alpha)\le Q,
\]
where $U$ ranges over products of $r\ge0$ members of $\mathcal G$
with repetitions, and $\alpha$ is supported on $I$.
All coefficients are covered by the columns. In order of decreasing
$r$ and then increasing $\Lambda(\alpha)$, with ties broken arbitrarily,
keep each row independent of its predecessors over $\Bbbk(X)$.
The empty product supplies all unit rows, so the retained matrix
is square with nonzero determinant $H$.

Each retained row satisfies
\begin{equation}\label{eq:wittretain}
 rR+\Lambda(\alpha)\ge Q-C_0 .
\end{equation}
Otherwise multiply the row by $B_0(X)=B_0(X+_W Y)$ and expand the
translated $b_g$ in $Y$. The resulting rows use one more factor
and shifts of $\Lambda$-weight at most $\Lambda(\alpha)+\Lambda(b_g)$.
They are admissible and earlier, contradicting independence after
division by $B_0(X)$.

In the retained rows replace $Y^\alpha$ by $(X+_W Y)^\alpha$.
The difference uses earlier shifts of the same product and hence
lies in the span of earlier retained rows. This unit triangular row
operation leaves $H$ unchanged. The new matrix is obtained from the
coefficient rows of $U(X)X^\alpha$ in the omitted variables over
$\Bbbk[X_A]$ by translating their monomial basis to $Y$. This latter
change is again unit triangular by the leading term property.
Thus $H\in\Bbbk[X_A]$.

In the original matrix each nonzero entry in column $\beta$ is
$D^{\beta-\alpha}U$, extending indices by zero on $A$. It has weight
bound $Q\gamma/R$ and by \eqref{eq:wittretain} its second type
parameter can be taken to be at least
\[
 \begin{aligned}
 r\tau-w(\beta)+w(\alpha)
 &\ge Z'-w(\beta)+w(\alpha)-\Lambda(\alpha)\tau/R\\
 &\ge Z'-w(\beta),\qquad Z'=(Q-C_0)\tau/R .
 \end{aligned}
\]
We may also take zero. Each determinant product uses every column
once, so $H$ has type
\[
 \left(\#\mathcal B\,Q\gamma/R,\ \eta\right),\qquad
 \eta=\sum_{\beta\in\mathcal B}\max(Z'-w(\beta),0)>0 .
\]
The unit half-open cubes with lower vertices in $\mathcal B$ lie
in $\Lambda\le Q+A_0$. They cover the nonnegative simplex $w\le Z'$
since $\Lambda\le wR/\tau$. Integrating $\max(Z'-w,0)$ over this
simplex and using the value at each lower vertex as upper bound
on its cube gives
\[
 \#\mathcal B\le\frac{(Q+A_0)^s}{s!\prod_{q\in I}a_q w_q},
 \qquad
 \eta\ge\frac{(Z')^{s+1}}{(s+1)!\prod_{q\in I} w_q}.
\]
Indeed the volume for $\sum c_q u_q\le T$ in the nonnegative orthant
is $T^s/(s!\prod c_q)$ by successive integration, and one more
integration gives the second formula. Dividing the type parameters
gives an upper bound
\[
 \frac{c_s}{2}\frac{(1+A_0/Q)^s}{(1-C_0/Q)^{s+1}} .
\]
Taking $Q$ sufficiently large proves \eqref{eq:wittcost}. There is
no upper restriction from the characteristic on $Q$ or $\eta$.

\subsection{Obtaining the ideal intersection}
Write $J(a)=(D^\beta f:w(\beta)<a)$ in $\Bbbk[X]$. Suppose $A$
and $B=A\cup\{q\}$ are initial, $S\subseteq A$ and $q\notin A$.
If some $0\ne H\in\Bbbk[X_B]$ has type $(c'\eta,\eta)$ on
$\mathcal D(a)$ with $\eta>0$ and $c'<p$, we claim
\begin{equation}\label{eq:wittideal}
 J(a)\cap\Bbbk[X_A]\ne(0).
\end{equation}
Otherwise inverting all nonzero polynomials in $X_A$ leaves $J(a)$
proper. Enlarge the set of inverted variables to a largest subset
containing $X_A$ for which inverting every nonzero polynomial in the
subset still leaves a proper ideal. Over the resulting rational function
field each remaining variable satisfies a nonzero polynomial relation,
by maximality. Hence the quotient is a nonzero finite-dimensional
algebra, spanned by products of powers below the respective degrees.
Quotient again by a proper ideal of largest vector-space dimension.
The quotient is a field since every nonzero element generates its unit ideal.
In the resulting field the images $x_A$ are algebraically independent
over $\Bbbk$, and $D^\beta f(x)=0$ for $w(\beta)<a$.
With the trivial absolute value, $\sigma=0$ and $\rho=1$, these data
belong to $\mathcal D(a)$, since all remaining coefficients have
logarithmic value at most zero. Hence $H(x+_W Y)$ has no terms of
weight less than $\eta$, and in particular $H(x)=0$.

Put $F=\Bbbk(X_A)$. Algebraic independence of $x_A$ allows evaluation
at $x$ on $F[X_q]$. Its kernel contains $H$, so choose in the kernel
a monic polynomial $h$ of least degree in $X_q$. This degree is
positive since evaluation is injective on $F$. Division by $h$ leaves
zero remainder for every element of the kernel by minimality, so the
kernel is $(h)$.

Each $L_{ib}$ on $\Bbbk[X_B]$ extends to $F[X_q]$ by the quotient
rule $L_{ib}(1/g)=-L_{ib}(g)/g^2$ for $0\ne g\in\Bbbk[X_A]$.
Identity \eqref{eq:wittder} still holds, since the $p$th iterate of
a derivation is a derivation by the iterated product rule modulo $p$,
and both sides agree on $\Bbbk[X_B]$. If $(L_{i0}h)(x)=0$ for every
$i$, then all $L_{i0}$ preserve $(h)$ by the product rule. Hence so
do all $L_{ib}$ by \eqref{eq:wittder}, and descending through each
row in the triangular formulas shows that every ordinary partial
derivative preserves $(h)$. As $h$ is monic, each partial derivative
of $h$ has smaller degree in $X_q$ and must vanish.

It follows that only powers of $X_q$ with exponent divisible by $p$
occur in $h$, and all partial derivatives of its coefficients in $F$
vanish. To see that each such coefficient is a $p$th power, write it as
\[
 \sum_{\nu\in\{0,\ldots,p-1\}^{A}} c_\nu^p X_A^\nu,\qquad c_\nu\in F.
\]
Indeed, writing a fraction $u/g$ as $ug^{p-1}/g^p$ and grouping
the numerator exponents modulo $p$ gives this expansion by perfection
of $\Bbbk$. It is unique since clearing denominators by a common
$p$th power leaves distinct groups in disjoint exponent classes.
Applying $X_r\partial/\partial X_r$ for each $r\in A$ multiplies the
terms by $\nu_r$, so only $\nu=0$ can occur. Thus $h=h_1^p$ for
some $h_1\in F[X_q]$. But $h_1(x)=0$ and $\deg_{X_q}h_1<\deg_{X_q}h$,
contrary to minimality.

Choose $i$ with $(L_{i0}h)(x)\ne0$. In $F[X_q]$ write $H=h^m H_0$
with $m\ge1$ maximal, so $H_0(x)\ne0$. Choose $0\ne g\in\Bbbk[X_A]$
clearing the denominators of both $h$ and $H_0$. Then $g(x)\ne0$ and
$(L_{i0}(gh))(x)=g(x)(L_{i0}h)(x)\ne0$. Thus $(gh)(x+_W Y)$ has
least weight one. Translating the polynomial identity
\[
 g^{m+1}H=(gh)^m(gH_0)
\]
shows that $H(x+_W Y)$ has least weight $m$, since $g$ and $gH_0$
have nonzero constant terms after translation and the lowest
homogeneous parts multiply without vanishing. Hence $m\ge\eta$.
As $q\notin S$, the weight of $X_q$ is at least $p$, giving
\[
 p\eta\le pm\le p\deg_{X_q} H\le w(H)\le c'\eta,
\]
a contradiction.

Now delete one highest remaining positive component of a row at a
time to get initial sets $A_0\supset A_1\supset\cdots\supset A_t=S$
from the full set. Put $\delta=\xi/t$. For $0\le s<t$ we obtain a
nonzero polynomial in $\Bbbk[X_{A_s}]$ of type $(c'\eta,\eta)$ on
$\mathcal D((s+1)\delta)$ with
\[
 \eta>0,\qquad c'\le2(s+1)(\gamma/\delta)^{s+1}<p.
\]
The strict bound follows from $\gamma/\delta\ge1$ and the prime
hypothesis. For $s=0$ take $H=f$, $\eta=\delta$, $c'=\gamma/\delta$. At step $s\ge1$ apply
\eqref{eq:wittideal} to the preceding polynomial to get
$J(s\delta)\cap\Bbbk[X_{A_s}]\ne(0)$. The generators
$D^\beta f$ of $J(s\delta)$ with $w(\beta)<s\delta$ have type $(\gamma,\delta)$ on
$\mathcal D((s+1)\delta)$. Apply \eqref{eq:wittcost} to these
generators with $a_q=1$, $R=\gamma$, $\tau=\delta$.
This proves the induction. One last application of
\eqref{eq:wittideal} gives $J(\xi)\cap\Bbbk[X_S]\ne(0)$.

On $\mathcal D(\theta)$ the generators of $J(\xi)$ now have type
$(\gamma,\theta')$ and level at most $E$. Apply \eqref{eq:wittcost}
with $A=S$, $a_{ib}=b$ on the omitted indices, $R=E$ and
$\tau=\theta'$. The required inequality is $E\ge d\theta'$ and
the product of the $a_{ib}$ is $(d!)^j$. Thus we have
\begin{equation}\label{eq:wittfinalH}
 0\ne H\in\Bbbk[X_S]\qquad\text{of type }(C_j\eta,\eta)
 \text{ on }\mathcal D(\theta)\quad\text{for some }\eta>0 .
\end{equation}
The earlier degree estimates were used only to ensure the ideal
intersections.

\begin{proof}[Completion of the proof of Lemma~\ref{lem:wittout}]
Take $\rho=D_1\sigma$ in the given data. For $w(\beta)<\theta$
the hypothesis gives \eqref{eq:witttype} for $f$ with type
$(\gamma,\theta)$, and for $w(\beta)\ge\theta$ the weight bound
suffices. Hence these data belong to $\mathcal D(\theta)$.
Writing $x^0=(x_{i0})_i$, ordinary addition in component zero and
\eqref{eq:wittfinalH} give, for $|\alpha|=\sum_i\alpha_i<\eta/2$,
\[
 v([U^\alpha]H(x^0+U))
 \le (C_j\eta-D_1(\eta-|\alpha|))\sigma<0 .
\]
Choose $M_0$ to be the value of a single nonzero term of $H$ at $x^0$
having greatest logarithmic value, before summation. All $x_{i0}$
are nonzero. In the ring $v\le0$ reduce coefficients modulo $v<0$ to
form the residue polynomial
\[
 F_1(U)=\overline{H((x_{i0}(1+U_i))_i)/M_0}.
\]
In variables $1+U_i$ exactly the maximal terms survive, so $F_1\ne0$.
Whenever $[U^\alpha]H(x^0+U)\ne0$, some exponent of $H$ dominates
$\alpha$ componentwise. Since $b_i>0$ and the coefficients are
constants, $\sum_i\alpha_i b_i\le v(M_0)$. Multiplying by
$(x^0)^\alpha/M_0$ therefore preserves the strict negativity above.
Thus $F_1$ vanishes at zero to order at least $\eta/2$.

At least two exponents survive, since a single term would be a unit
at zero. Their differences belong to the saturated lattice
\[
 \mathcal L=\{z\in\Z^j:\textstyle\sum_i z_i b_i=0\}
\]
of rank $1\le r\le j-1\le5$. Saturation means that if a nonzero
integer multiple belongs to the lattice then so does the vector.
Write $s$ for its shortest nonzero Euclidean length. There is a
basis $v_1,\ldots,v_r$ with Gram--Schmidt decomposition
\[
 v_i=v_i^*+\sum_{a<i}\mu_{ia}v_a^*,\qquad
 |\mu_{ia}|\le\tfrac12,\qquad
 |v_i^*|\ge(\sqrt3/2)^{i-1}s>s/2 .
\]
Indeed a subgroup of $\Z^j$ has a basis by induction on $j$, lifting
a generator of any nonzero coordinate image and adjoining a basis
of its kernel. A shortest vector is primitive, so the Euclidean
algorithm on its basis coefficients extends it to a basis.
Orthogonal projection perpendicular to it thus gives a lattice with
basis the projections of the other basis vectors. Every nonzero
projection has a lift with parallel component of length at most $s/2$,
so its length is at least $\sqrt3\,s/2$. Repeat on the projected
lattice and lift the bases. Subtracting integral multiples of earlier
vectors in decreasing index order reduces all $|\mu_{ia}|$ to at
most $1/2$ without changing the orthogonal components.

Fix a surviving exponent. Each difference from it is
$\sum_i m_i v_i$ of length at most $2C_j\eta$ by the degree bound
on $H$. Comparing orthogonal components in descending order gives
\[
 |m_a|\le4C_j\eta/s+\tfrac12\sum_{i>a}|m_i|
 \le4(3/2)^{r-a} C_j\eta/s\le32C_j\eta/s .
\]
In formal series at zero put $W_a=\prod_i(1+U_i)^{(v_a)_i}$.
Factoring off the fixed exponent and shifting the $m_a$ by their
respective minima expresses $F_1$ as a unit times $G(W_1,\ldots,W_r)$
for a nonzero polynomial $G$ of degree at most
$64rC_j\eta/s\le320C_j\eta/s$. The exponents remain distinct by
uniqueness of basis coordinates.

The linear parts of $W_a-1$ are independent in the residue field.
Indeed a dependence of these integer rows modulo $p$ would give one
over $\F_p$ by elimination. Lifting its coefficients to integers
would give a combination of the $v_a$ divisible by $p$ in $\Z^j$
with some coefficient indivisible by $p$. By saturation the quotient
would lie in $\mathcal L$, contrary to uniqueness in the basis.
Thus substituting $W_a-1$ into $G(1+T)$ preserves the lowest nonzero
degree, since independent linear forms preserve its nonzero
homogeneous part. It follows that
\[
 \eta/2\le\ord_0 F_1\le\deg G\le320C_j\eta/s .
\]
A shortest vector therefore gives the assertion.
\end{proof}

\section{Simultaneous approximation by the vanishing chain}\label{sec:chain}
\begin{proposition}\label{prop:approx}
Suppose $k\ne2$, $r_k(m)\ge2$ and $L>Zh$. With $D,\Delta$ as in
Section~\ref{sec:projection} put
\[
 B'=2000D^6\Delta,\qquad \mathcal E=2^{-8000}L\Delta^{-2}.
\]
There are reduced fractions $r_i/s_i\in[0,1/2]$ with
$1\le s_i\le B'$ and $|s_i\log a_i-r_iL|\le\mathcal E$ for $i=1,2$.
\end{proposition}

\subsection{The single denominator input}\label{subsec:input}
The following specialization to $\Q$ of three declarations in
\cite{Lean} applies both here and in Section~\ref{sec:height}.
Source paths in this subsection are relative to
\texttt{src/New/WittVanishing/} unless indicated otherwise.

Let $n,s,K,e,a'$ be positive integers. Set
\[
 w'=(s+2)(a'+1)n,\qquad E_0=K^{4s+11},
\]
and assume
\[
 2^{12}w'\le K,\qquad 2^{113}w'n\le E_0,\qquad E_0^{20w'}\le e .
\]
Choose an integer $z_0\ge2^{21}n$ and a real number $J\ge z_0^{2^{21}n}$
with $z_0^{32n}\ge K^3e$. The degree of $\Q$ is one, so the hypothesis
on $J$ in \texttt{DigitHeight.\allowbreak exists\_heightScales}
(\texttt{DigitHeight/Scales.lean}, lines 62--64) reduces to the stated
lower bound. The resulting height scales have unit $J$ and an integer
$L_0\ge z_0$ satisfying
\[
 L_0^{2^{21}n}\le J\le\exp(L_0^2),\qquad
 W=L_0^{32n},\qquad W^{65536}\le J,\qquad W\ge K^3e .
\]
For the whole ring $\Z$ use
\texttt{WittVanishing.\allowbreak smallInterpolantsAbove\_rat}
(\texttt{Interpolant/Subrings.lean}, line 82) with threshold eight.
Since the degree and discriminant are one, the two conditions in
lines 44--45 are $WJ\ge8$ and $J\ge16(n^2+1)$, both immediate from
the lower bound for $J$. The multiplier is one and each integer is
its own constant interpolant.

Choose a positive integer $t'$ with $J\le W^4\log t'\le 2J$, and put
\[
 T=(t')^{eW^4},\qquad eJ\le\log T\le2eJ .
\]
The system and its solution have the following data, as in
\texttt{PolynomialSystem} and \texttt{IsSolution} in
\texttt{OneDenominator/Defs.lean} (lines 120--146 and 171--217). There are $a'$ integral positions
$\mathsf T_l$, $1\le l\le a'$, with positive integer weights $\omega_l$.
Their input values satisfy
\[
 \mathsf T_l\in\Z,\qquad |\mathsf T_l|\le\exp(1)T^{\omega_l}
 \quad(1\le l\le a'),\qquad
 y=\mathsf T_u=T,\qquad \omega_u=1
\]
for one designated index $u$. For an integer $m'\ge0$ adjoin rational
coordinates $\xi_\nu$ and inverse entries $\xi_\nu^\vee$ with
\[
 \xi_\nu\in\Z\setminus\{0\},\qquad \xi_\nu^\vee\in\Q,\qquad
 \xi_\nu\xi_\nu^\vee=1\qquad(1\le\nu\le m')
\]
at the input.
The polynomials to be inverted are the individual coordinate
functions. Thus each subproduct has degree at most $m'$ and coefficient
norm one, and the parameter \texttt{denDegree} can be taken to be $m'$.

Among the integral positions choose $1+m'$ projection positions
$\mathsf T_{\iota(\nu)}$, $0\le\nu\le m'$, all of weight $\omega_\Gamma$.
Require
\[
 \omega_l+(1+m')\omega_\Gamma\le K\quad(1\le l\le a'),\qquad
 \mathsf T_{\iota(0)}=1,\qquad
 \mathsf T_{\iota(\nu)}=\xi_\nu\quad(1\le\nu\le m')
\]
at the input. With homogenizing coordinate one the common denominator
in \texttt{homogenizedDen} is $\mathcal M=\prod_{\nu=1}^{m'}\xi_\nu$.
It must satisfy
\[
 \mathcal M\ne0,\qquad \gcd(\mathcal M,t')=1,\qquad
 \log|\mathcal M|\le K\log T-1 .
\]
For each $1\le l\le a'$ specify one polynomial relation
$\mathcal R_l(\mathsf T,\xi,\xi^\vee)=0$ over $\Z$ satisfied at the
input. Unused relations are zero. Each polynomial must be a sum of
at most $2^K$ signed products of at most $K$ factors each. The factors
may be any of the entries $\mathsf T_l,\xi_\nu,\xi_\nu^\vee$ or
integers of modulus at most $\exp(J/E_0)$, by the definition of
\texttt{smallPolysOver} in \texttt{src/Lib/Elimination/Ball.lean}.
It suffices to represent the latter integers by extra indeterminates
and bound the total degree by $K$ and the sum of absolute coefficients
by $2^K$. Indeed, a coefficient $c\ne0$ contributes $|c|$ copies
of its monomial with the sign of $c$. Specializing the extra
indeterminates to constants uses no further positions.

The scale conditions occur in \texttt{JetScales}
(\texttt{FiltrationLiouville/Points.lean}, lines 43--70) and
\texttt{ScaledSolution}
(\texttt{OneDenominator/SolutionAtPrime.lean}, lines 172--215).
In the latter file \texttt{Coordinate} consists of $s+1$ copies of
$a'+1$ coordinates and one further group of $a'+1$ coordinates.
Each has $n$ components, giving $w'>0$ indices. Take error ratio $E_0$, base $t'$, exponent
$eW^4$ in the field \texttt{e}, and maximum exponent $K^3eW^4$,
since \texttt{formDegree} is $K^3$. The two bounds for the maximum
exponent follow from
\[
 E_0^{20w'}W^4\le eW^4\le K^3eW^4\le W^5 .
\]
This specifies the solution, including $t'$ and $\mathcal M$, before
applying
\texttt{WittVanishing.\allowbreak PolynomialSystem.\allowbreak ScaledSolution.\allowbreak hasVanishingChain}
(\texttt{OneDenominator/Rounds.lean}, lines 336--337).
In particular $\mathcal M$ may depend on $t'$.

For every prescribed nonnegative integer bound there is a prime $p$
above it, a commutative $\overline{\F}_p$-algebra $\mathcal A$, a unital
algebra map $\pi:\mathcal A\to\overline{\F}_p$ and Witt rows over
$\mathcal A$ for every entry $\mathsf T_l,\xi_\nu,\xi_\nu^\vee$.
Use the same symbols for their truncations to length $n$. Integer
coefficients map to the Witt ring by its unital map from $\Z$.
The inverse identities $\xi_\nu\xi_\nu^\vee=1$ hold exactly on the
rows. The projection equalities are conditions only at the input.
To compare an integral position with a rational coordinate on the
rows, the applications below specify a polynomial relation.

For each integer $i\ge0$ there is a set $\mathcal T_i$ of pairs
$(v,h_*)$, where $v$ is the logarithm of a multiplicative
non-Archimedean seminorm on $\mathcal A$ and $h_*\ge0$.
The seminorm is trivial on $\overline{\F}_p^\times$ since each
constant lies in a finite-dimensional extension of $\F_p$, hence
in a finite field whose nonzero elements have finite multiplicative
order. Also $\overline{\F}_p$ is perfect since $x^p-a$ has a root
for every $a$. No inclusion
between successive sets is required. At every pair in every
$\mathcal T_i$, each entry row has size at most $h_*$ in the notation
of Section~\ref{sec:witt}, and
\[
 v\big((\mathcal R_l(\mathsf T,\xi,\xi^\vee))_q\big)
 \le-Kh_*p^q\qquad(1\le l\le a',\ 0\le q<n).
\]
Put $P=p^{n-1}$ and $\lambda(X)=v(X_0)$. Fix any integer $i\ge0$.
Let $\mathcal P\in\mathcal A$ be the value of a polynomial over
$\overline{\F}_p$ of weight at most $KP$ in the components of all
entry rows, component $q$ having weight $p^q$. Suppose that at every
pair in $\mathcal T_i$ and for all real $\alpha,\epsilon\ge0$,
\begin{equation}\label{eq:chaincriterion}
 \big[\ \|\mathsf T_l\|\le(\omega_l+n)\alpha+\epsilon
       \text{ for }1\le l\le a'\ \big]
 \quad\Longrightarrow\quad
 K\lambda(y)+v(\mathcal P)/P\le(K-1)\alpha+K\epsilon .
\end{equation}
Then $v(\mathcal P)\le-Kh_*P$ at every pair in $\mathcal T_{i+1}$,
and $\pi(\mathcal P)=0$ if $i<s$.
Indeed the single chart of \texttt{OneDenominator/Defs.lean}
(lines 171--180) has coordinates $\mathsf T_l$ of weights $\omega_l+n$,
multiplier $y^K$ and comparison bound $K-1$. Its multiplier has
last ghost $y_0^{KP}$ in characteristic $p$. Taking logarithms in
\texttt{ClearsPoles} and dividing by $P$ therefore gives
\eqref{eq:chaincriterion}. The implication for the next set and the
vanishing at $\pi$ are the two conclusions of \texttt{VanishingChain.cleared}
in \texttt{Atlas/Basic.lean} (lines 142--147 and 209--234).
The degree and decay bounds follow from
\texttt{Atlas/BoundedValuation.lean} (lines 45--53 and 137--154),
where the component degrees are $p^q/P$.

\subsection{Choosing the logarithms}
Fix an ordering of the sides. Retain the coordinate tuple $x$,
its first $j$ designated coordinates and the parameters $r,h_0,j,a_x,d,b,\Delta$
of Section~\ref{sec:projection}. Use the following upper bounds $a$
for $a'$ and the corresponding parameters
\[
\begin{array}{c|rr}
 r&a&\kappa\\ \hline
 0&120&66596\\
 1&160&119721\\
 2&180&126596
\end{array}
\qquad
\begin{gathered}
 n=d+2,\quad s=14,\quad R=10^5d,\quad \Delta=2^b,\\
 \kappa=\lceil b/8\rceil+4096,\quad K=2^\kappa,\\
 F_0=2^{1024},\quad A=2^{\kappa-2048},\quad C=D^2 .
\end{gathered}
\]
Here $A$ is distinct from the integers $A_i$ of the projection.
In particular $A^8\ge2^{8192}\Delta$, $A^{40}\le\Delta^6$ and
$L>Zh>\Delta^{10^{11}}h$.

Take the anchor $X_*$ of Section~\ref{sec:projection}. When $h_0>0$ put
\[
 M'=8(2+h_0),\quad R_{\rm aux}=\left\lfloor\exp\left(t/(16A^{M'})\right)\right\rfloor,\quad
 Y_0=R_{\rm aux}^{A^{M'}},\qquad H_a=R_{\rm aux}^{A^{M'}+A^{M'-a}}\quad(0\le a\le M').
\]
Thus $H_0=Y_0^2$ and $H_a^A=Y_0^{A-1}H_{a-1}$.
Rounding loses at most $A^{M'}\log2<t/272$ in $\log Y_0$, whence
$t/17<\log Y_0\le t/16$. Let $Y_i$ be the absolute values of the
auxiliary coordinates with central logarithms $m_i$. For $1\le i\le h_0$
take $\delta_i=A^{-8(2+i)}$ and choose $b_i'$ nearest to
$(Cm_i-\delta_i\log Y_0)/\log X_*$. Since $2t\le m_i\le2l$
and $t<\log X_*<2l$, we have $1\le b_i'\le6D^3$.
The target $(b_i'\log X_*+\delta_i\log Y_0)/C$ lies within
$l/C=t/D$ of $m_i$. By \eqref{eq:projtune} choose the coordinates
so that
\begin{equation}\label{eq:offset}
 |C\log Y_i-b_i'\log X_*-\delta_i\log Y_0|<Ce^{-t/10}.
\end{equation}
When $h_0=0$ omit these positions and all their relations. The two
orderings can use different projected points.

\subsection{The congruence lattice}
We choose a positive integer $U$, starting at $1$, and put
$q=U^{R}$, $Q=\log q$. Let $A_x$ be the restriction of $d\mathcal F_x$ to the
four coordinates $u_1,B_1,u_2,B_2$. Sums and diagonal matrices in
the next display use only those coordinates. Consider
\[
 \mathcal L=\{\xi\in\Z^{4}:q\mid A_x\xi\},\qquad
 S=\operatorname{diag}(|x_i|^{-1}),\qquad B_c=\sum_i\log|x_i|.
\]
Call a vector short if $|S\xi|_\infty<\exp I$. Let $W'$ be the real
span of the short vectors of $\mathcal L$, of dimension $v_0$.
If $v_0\ge 2$, Proposition~\ref{prop:proj} gives a short vector
with $A_x\xi\ne0$. For any such vector
\[
 |A_x\xi|\le G\|\mathcal F\|_1\exp(G\ell+I)<\exp(10GI).
\]
Multiply $U$ by a prime $\wp\nmid A_x\xi$ with
$v_*/2<\log\wp\le v_*$, where $v_*=I/(10^7R)$.
To see existence, take $m'=\lfloor\exp(v_*)/2\rfloor$.
The central binomial coefficient is at least $4^{m'}/(2m'+1)\ge 2^{m'}$.
For every prime the exponent in this coefficient is at most
$\log(2m')/\log\wp$ (with $\wp$ denoting that prime), since the
difference of the factorial floor counts at each power is zero or one.
Thus the interval contains at least
$m'\log2/\log(2m')-\exp(v_*/2)>\exp(v_*)/(10v_*)$ primes.
This exceeds $10GI/\log2$ since $v_*>10\sqrt I$, $\log G<500$ and
$\log I\le\sqrt I$. The new prime is coprime to $q$.

To bound the total increase of $Q$, put $R'=\sqrt{4}\exp I$ and
\[
 \Psi=v_0\log R'-\log\operatorname{covol}\big(S(\mathcal L\cap W')\big),
\]
with Euclidean volume in the span and volume one in dimension zero.
A basis adapted to any flag of spans of independent lattice vectors
exists. At each successive dimension an integral linear form vanishing
on the preceding span and nonzero on the new one exists by rational
elimination. Its image on the lattice in the new span is a subgroup
of $\Z$. A lift of its positive generator extends the previous basis.
A full rank sublattice has covolume multiplied by its index, by translating
a fundamental domain by coset representatives. Hence $\Psi\ge0$ by
the volume bound from $v_0$ independent short vectors.
Initially $\Psi=4\log R'+B_c$. At unchanged rank the span is unchanged
and $A_x$ maps $\mathcal L\cap W'$ onto $\Z/\wp^{R}\Z$, since
$A_x\xi$ is a unit there. The new lattice in the span is the kernel.
Thus $\Psi$ decreases by $R\log\wp>I/(2\cdot10^7)$.
If the rank drops by $m''$, adjoin $m''$ old short vectors to a basis of the
new lattice in its span to span the old space over $\R$. They generate
a full-rank sublattice of the old lattice. By orthogonal projection its
scaled covolume is at most the new one times $(R')^{m''}$, an upper
bound also for the old covolume. Again $\Psi$
does not increase. There are at most four such drops, each increasing
$Q$ by at most $10^{-7}I$. Thus the procedure stops at $v_0<2$.

Choose four independent columns successively in $\mathcal L$ by
minimizing the scaled maximum norm outside the preceding span.
Write $\tau_i$ for their log lengths, in increasing order, and put
\[
 H_*=(2-v_0)I+\sum_{i\le v_0}\tau_i,\qquad
 \rho=\sum_{i=1}^4(\tau_i-I)_+,\qquad x_+=\max(x,0).
\]
The first $v_0$ columns span $W'$. Their Euclidean lengths after
scaling are at most $2e^{\tau_i}$, so $\Psi_{\rm end}\ge2I-H_*$.
Summing over steps, including drops, gives
$Q\le2I+B_c+H_*+4\cdot10^{-7}I+4\log2$.
For the reverse comparison take a lattice basis adapted to the column
flag. In the ball $|S\xi|_\infty\le R''$, record each basis coefficient
modulo the least nonnegative integral power of two strictly above $2R''\exp(-\tau_\mu)$.
For two different vectors with the same record, divide the difference
by the modulus at the last differing coefficient. All earlier moduli
are multiples of this one, so the result belongs to the lattice and
lies outside the preceding span with length less than $\exp\tau_\mu$,
a contradiction. The homomorphism $A_x$ is onto modulo $q$,
since at each added prime some tested value is a unit. Thus there
are $q^3$ residue classes. Counting the points in the scaled ball by
classes and then by the dyadic records gives
\[
 (2R'')^4\exp(B_c-Q)+O((R'')^3)
 \le(4R'')^4\exp(-\textstyle\sum_i\tau_i)
 \qquad(R''\to\infty).
\]
Indeed each allowed class contributes the product of the four interval
lengths divided by $q$ in each coordinate, with an error of at most one
in each individual count. As $\sum\tau_i=2I+H_*+\rho$, we obtain
\[
 0\le\rho\le Q-B_c-2I-H_*+4\log2
 \le4\cdot10^{-7}I+8\log2.
\]
In particular $2.99994I<Q<5I$, since $I-\ell\le H_*\le2I$ and
$0\le B_c\le4\ell$.

Append to the four columns a fifth with $A_x\xi\equiv1\bmod q$.
Subtract multiples of the four columns by rounding its real coordinates
in their basis to the nearest integers. Its scaled norm is now at most
$2e^{I+\rho}$. Extend the five columns by zeros on the auxiliary rows,
and give them a top row $(0,0,0,0,1)$. Append the $h_0$ tangent columns
of Section~\ref{sec:projection} with top entries zero. The resulting
square integral matrix of size $m_*=a_x+1$ satisfies
\[
 J_*=\binom{J_y}{J_x},\qquad \det J_*\ne0,\qquad
 J_y-d\mathcal F_xJ_x=U^R E_* .
\]
Here $E_*$ is integral, zero on the appended columns. Nonsingularity
follows by expansion on the top row and the nonzero diagonal of the
auxiliary block.

Put $b_0=\min(32500,\lfloor10000Q/I\rfloor)$, so $29999\le b_0\le32500$.
Let $q_+=(b_0+1)/10000$. If $b_0<32500$, put
\[
 H=\lfloor R(3.99985-q_+)/q_+\rfloor .
\]
Then $d<H$, $2H\le R+d$ and $H\log U\le(3.99985-q_+)I$.
Here $v_0=1$, since $v_0=0$ implies $Q\ge4I-4\log2$.
Moreover $\tau_1\le Q-3I+4\log2<I-H\log U$.
Call this first column and the appended columns short, the other four long.
For $b_0=32500$ set $H=0$ and count every column as long.
The logarithmic bounds for the entries of $J_*$ are the sums of a row
bound and a column bound
\begin{equation}\label{eq:chainmatrix}
 (-I,\log|x_1|,\ldots,\log|x_{a_x}|),\qquad
 \begin{cases}I-H\log U&\text{on short columns},\\
 I+\rho_\mu&\text{on long columns}.\end{cases}
\end{equation}
Here $\rho_\mu$ is $(\tau_\mu-I)_+$ on the original four columns,
$\rho+\log2$ on the fifth and zero on the appended ones. Thus
$\sum\rho_\mu<10^{-6}I$. For the appended entries even the common
bound $\ell$ suffices, as $\ell=10^{-5}I<I-H\log U$.

\subsection{The auxiliary polynomial}
Let $p$ be a prime, $P_0=p^d$, and use the weights and levels of
Section~\ref{sec:witt} on the first $d+1$ Witt components.
Put
\[
 M=10^6,\quad W_0=4000000,\quad \overline W=100DW_0,\quad
 \Theta=687250,\quad E=311000jdP_0 .
\]
Over $\overline{\F}_p$ we claim there is a nonzero component polynomial
$\mathcal Q(V,X)$ in one equation row $V$ and $a_x$ rows $X_i$ with
the following support. Each monomial has level at most $E$ in the
first $j$ rows of $X$ together, and row weights in the intervals
\[
\begin{array}{c|c}
 V & [(W_0-10)P_0,W_0P_0]\\
 X_i,\ i\le j &[W_0 c_iP_0,2W_0 c_iP_0]\\
 X_i,\ i>j &[(M-100)P_0,MP_0].
\end{array}
\]
Here $c_i$ are the integers from Proposition~\ref{prop:proj}.
Moreover every monomial of
\begin{equation}\label{eq:chaintranslate}
 \mathcal S(V,X)=\mathcal Q(V+_W\mathcal F(X),X)
\end{equation}
has $V$-weight at least $\Theta P_0$. Arithmetic inside Witt rows,
including polynomial evaluation, uses Witt operations throughout.
For each monomial arising from a given input monomial, let $H'$ be
the drop in $V$-weight. Then $H'\ge0$ and the increase in
$X_i$-weight is at most $g_iH'$, where $g_i$ bounds the individual
degree in Proposition~\ref{prop:proj}. The total increase is at most
$GH'$. This follows from homogeneity of Witt addition and separate
homogeneity of multiplication in the factors. Total level cannot
increase. In particular the total weights of $\mathcal Q,\mathcal S$
are at most $9\overline W P_0,20G\overline W P_0$, respectively.

Use the allowed monomials as columns of a linear system imposing zero
on all coefficients of $V$-weight below $\Theta P_0$ in $\mathcal S$.
Count both columns and equations with mass $\exp(-a/B_m)$ at total
level $a$, where $B_m=310500P_0$. It suffices that column mass be larger.
Indeed, writing each mass as the telescoping sum of consecutive
differences from $a$ onwards shows that for some level cutoff there
are more cumulative columns than cumulative equations. On those
columns all equations above the cutoff vanish automatically.

Multiply both counts by
$\big(\prod_{q'=1}^d(1-\exp(-q'p^{q'}/B_m))\big)^{m_*}$.
For a single row of prescribed integer weight $H'$ the normalized
mass is
\[
 \Pr\left(\sum_{q'=1}^d p^{q'}
 \left\lfloor B_m X'_{q'}/p^{q'}\right\rfloor\le H'\right),
\]
where the $X'_{q'}$ are independent with tails $\exp(-q'x)$ for $x\ge0$.
Indeed the floors have exactly the normalized geometric masses, and
the zeroth exponent fills the remaining weight uniquely.
The distribution function of their unfloored sum $\sum X'_{q'}$ is
$(1-\exp(-x))^d$ at $x\ge0$. Inductively, integrate
$(1-\exp(t-x))^{d-1}d\exp(-dt)$ in $t$ from $0$ to $x$ and substitute
$z=\exp(-t)$ to obtain $d\int_{\exp(-x)}^1 (z-\exp(-x))^{d-1}\,dz$.
The rounding loss is less than $\sum_{q'=1}^d p^{q'}<2P_0$.
Thus the normalized mass lies between
\[
 (1-\exp(-H'/B_m))^d,\qquad (1-\exp(-(H'+2P_0)/B_m))^d .
\]

At fixed weights on all rows the level restriction retains at least
$1/1001$ of this product mass. Indeed, use independent copies for the
different rows. The expected level contribution of the $q'$th component
is at most $q'B_m\mathbb E X'_{q'}=B_m$. Conditioning on the weight
inequalities only lowers it. Given the one variable, the conditional
probability of these inequalities is decreasing in it, whereas its
level contribution is increasing. Their covariance is nonpositive by
taking half the expected product of the differences on two independent
copies. Thus the conditional expected level on the designated rows
is at most $jd B_m$. The fraction exceeding $E$ is at most
$310500/311000<1000/1001$ by summing their contributions to the expectation.

Let $m(x)=1-\exp(-x/310500)$ within this calculation. At fixed weights
the column mass before the level cutoff is at least
$\big(m(W_0-10)^{j+1}m(M-100)^2\big)^d$ after normalization.
The equation mass is at most $m(\Theta+2)^d$.
For the $V$ row there are $\Theta P_0$ possible weights on the
equation side and $10P_0+1$ on the column side. The ratio is below
$70000$. For a designated row the corresponding ratio is at most
\[
 \frac{(2W_0c_i+W_0g_i)P_0+1}{W_0c_iP_0+1}\le3+g_i/c_i.
\]
For each remaining row it is at most
$((M+W_0g_i)P_0+1)/(100P_0+1)\le50000g_i$.
Thus by \eqref{eq:degreecost} it suffices that
\[
 \left(\frac{m(W_0-10)^{j+1}m(M-100)^2}{m(\Theta+2)}\right)^d
 >1001\cdot70000\cdot50000^2\mathcal C_rD^{6-r},
 \qquad (\mathcal C_0,\mathcal C_1,\mathcal C_2)=(2,10^5,4\cdot10^7).
\]
The fractions inside parentheses exceed respectively
$1.0348422025,1.0348369406,1.0348343097$. Appendix~\ref{sec:cert}
proves these bounds and the comparisons after exponentiation.

\subsection{The integral positions}
We now construct the system independently of $p$. Set
\[
 \begin{gathered}
 N_{\rm in}=20\cdot67\cdot16(a+1)n,\qquad e=K^{N_{\rm in}},\qquad
 J=I/(F_0e),\qquad \Lambda=Gh,\\
 H_{\rm in}=65537(N_{\rm in}+3)\kappa+2^{21}n+10^5 .
 \end{gathered}
\]
The three values of $H_{\rm in}/10^{18}$ are below $453,881,847$
respectively by Appendix~\ref{sec:cert}. Since $I=10^{-84}L$ and
$L>Zh$, we have
\[
 \log_2(J/h)>H_{\rm in}-1304-N_{\rm in}\kappa>
 65536(N_{\rm in}+3)\kappa+2^{21}n .
\]
Consequently $J\ge K^3 e\Lambda$ and
$z_0=2^{\lceil(N_{\rm in}+3)\kappa/(32n)\rceil}\ge2^{21}n$ satisfies
$J\ge z_0^{2^{21}n}$ and $z_0^{32n}\ge K^3e$.
For $a'\le a$, $w'\le16\cdot181\cdot40002$,
$2^{12}w'<K$, $2^{113}w'n<K^{67}$ and $(K^{67})^{20w'}\le e$.
Apply the scale construction of Section~\ref{subsec:input}.

First put $\mathcal M_0=U\det J_*$. Each matrix entry has modulus
at most $\exp(2I)$ by \eqref{eq:chainmatrix}. Since $m_*\le8$ and
$\log U=Q/R<5I/R$,
\[
 \log|\mathcal M_0|\le\log U+\log(8!)+16I<200I<KeJ-1<J^2 .
\]
For $v_*=2J/W^4\ge2\sqrt{J}>1000$, the preceding binomial estimate
gives more than
\[
 \exp(v_*)/(10v_*)\ge v_*^6/(10\cdot7!)>v_*^4/\log2>J^2/\log2
\]
primes with logarithm in $(v_*/2,v_*]$. At most $J^2/\log2$ divide
$\mathcal M_0$. Choose another of these primes as $t'$. Then
$J<W^4\log t'\le2J$, so $T=(t')^{eW^4}$ satisfies
$F_0/2\le I/\log T\le F_0$. For $X\ne0$ write
$l_T(X)=\log|X|/\log T$. In particular
\begin{equation}\label{eq:basicprecision}
 t/\log T\ge F_0/(2\cdot10^7 D)>17\cdot2^{675}.
\end{equation}

Take $m'=3$ with rational coordinates $U',D',Z'$ and their
designated inverses. Use $y=T$ of weight one and a second position
of weight $K/2$ with value $T^{K/2}$. Impose the relation identifying
the latter position with $y^{K/2}$. Give the four projection
positions weight $\omega_\Gamma=K/16$ each and input values
\[
 1,\qquad U,\qquad \det J_*,\qquad 1+T^{K/16},
\]
respectively. For the first three the log moduli are below
$200I\le200F_0\log T<(K/16)\log T$. For the last use
$1+T^{K/16}\le2T^{K/16}<\exp(1)T^{K/16}$.
These four assignments are part of the input. The three relations
involving the rational coordinates are
\[
 U'=U,\qquad D'=\det J_*,\qquad Z'=1+y^{K/16},
\]
where $U$ and the nonconstant entries of $J_*$ use the integral
positions specified below. The common denominator
$\mathcal M=\mathcal M_0(1+T^{K/16})$ is nonzero and coprime to
$t'$ since $t'\mid T$ and $t'\nmid\mathcal M_0$. Moreover
\[
 \log|\mathcal M|\le(200F_0+K/16)\log T+1<K\log T-1 .
\]

Replace each weight below by its ceiling or one, whichever is larger.
For positions of nonzero value whose weights are unspecified take
$l_T$ of the value before rounding. Absolute values in relations
mean multiplication by a sign fixed at the input. Remainder
inequalities describe the input values only. Include $U$, the $a_x$
coordinates $x_i$ and all twenty entries, including any zeros, in
the four original rows of the first five columns of $J_*$. In the auxiliary columns use one
position for the common diagonal and one per possible nonzero entry
in the $B_i$ rows. The remaining zeros and the top row are constants.
Use \eqref{eq:chainmatrix} divided by $\log T$ for the first twenty
matrix positions and $\ell/\log T$ for the additional ones. Use five positions of weight $20GF_0$ for the first
five entries of $E_*$. Include the relations
\[
 \mathcal F(x)=0,\qquad J_y-d\mathcal F_xJ_x=U^R E_*,
\]
including the columns with zero quotient. If $H>0$, for each unordered
pair of long columns, allowing repetition, take two positions satisfying
\[
 [z_\mu z_\nu]\mathcal F(x+J_xz)=B_{\mu\nu}+U^H C_{\mu\nu},
 \qquad 0\le B_{\mu\nu}<U^H .
\]
Here $z$ is a tuple of ordinary indeterminates. Set
$B(z)=\sum_{\mu\le\nu} B_{\mu\nu}z_\mu z_\nu$ on these pairs and take
$B(z)=0$ if $H=0$. The weights of $B_{\mu\nu},C_{\mu\nu}$ are
$I/\log T$ and $20GF_0$. Indeed $H\log U\le I$. The linear and
quadratic coefficients before division have log modulus at most
$Gh+G\ell+4I+2\log(G+1)+\log 2<10GI$, by choosing at most two
factors of each monomial for the matrix entries.

Use quotient and remainder positions for
\begin{equation}\label{eq:chaindiv}
 y^{4F_0}=U b_U+r_U,\qquad 0\le r_U<U,
\end{equation}
of weights $4F_0-l_T(U),l_T(U)$, since $l_T(U)<5F_0/R$.
If the first side is large, add $X_*$ as a position, otherwise
$X_*=B_1$. Write $B_*=l_T(X_*)$, so
$2^{675}<B_*<2F_0/10^7$. Put $c_*=\lfloor AB_*\rfloor-2^{600}$
and impose
\[
 X_*^A=y^{c_*}Z_*+R_*,\qquad 0\le R_*<T^{c_*}.
\]
The remainder has weight $c_*$. The quotient
has $2^{600}-1\le l_T(Z_*)<2^{600}+1$, since taking the integer
part of a positive real number greater than two costs at most a
factor two. From $Z_0=u_1$, for $1\le i\le24$ take
\[
 b_i''=\lfloor A l_T(Z_{i-1})/B_*\rfloor-1,\qquad
 Z_i=\lfloor Z_{i-1}^A X_*^{-b_i''}\rfloor .
\]
For $b_i''\ge0$ use $Z_{i-1}^A=X_*^{b_i''}Z_i+R_i$ with
$0\le R_i<X_*^{b_i''}$ of weight $b_i'' B_*$ before rounding.
For $b_i''=-1$ use $Z_i=Z_{i-1}^A X_*$.
The unrounded quotient lies in $[X_*,X_*^2)$, so the same holds
after rounding. Thus $B_*\le l_T(Z_i)<2B_*$ and $b_i''<2A$,
also at the first step since $\log u_1\le t$.

If $h_0>0$, include $Y_0,H_1,\ldots,H_{M'}$ with the power relations
above, substituting $Y_0^2$ for $H_0$. Use the product
$S_*=Z_*Z_{24}Y_0$, omitting $Y_0$ when $h_0=0$. Impose
\[
 y^{4F_0}=S_*Q_*+R',\quad 0\le R'<S_*,
\]
with weights $4F_0-l_T(S_*),l_T(S_*)$, since $l_T(S_*)<F_0$.
Finally add one signed remainder for each of the following differences,
the second only when the first side is large,
\[
 Y_i^C Y_0-X_*^{b_i'}H_{8(2+i)}\quad(1\le i\le h_0),
 \qquad |B_1| X_*^{A_1}-|P_1|^{2A_1}.
\]
For each use the weight of the subtracted product, measured by $l_T$,
minus $t/(20\log T)$. Indeed the absolute logarithmic ratios are below
$Ce^{-t/10},e^{-t/2}$ respectively by \eqref{eq:offset} and
\eqref{eq:anchorproj}. For $|\xi|<1/2$ we have
$|\exp(\xi)-1|\le2|\xi|$, and $2Ce^{-t/10}<e^{-t/20}$.

The first five columns cost twenty matrix positions. The extra
columns cost $e_r=0,3,5$ respectively. There are five linear quotients,
six base and projection positions, $4+h_0$ coordinate positions, one
for $U$, three quotient and remainder pairs for the divisions by
$U,y^{c_*},S_*$, and at most twenty quadratic positions. The
twenty-four successive quotients $Z_i$ and their remainders take at
most forty-eight positions. When $r>0$ the powers $Y_0,H_1,\ldots,H_{M'}$
and the $h_0$ signed remainders take $M'+1+h_0$ more. A large first
side adds the anchor and one further signed remainder. Thus
\[
 a'\le62+e_r+h_0+48+
 {\bf1}_{r>0}(M'+1+h_0+2)\le a ,
\]
with the last summand read as zero for $r=0$. The bounds in order
are $110,152,164$. The power $y^{K/2}$, the rational coordinates,
$\mathcal F$, the linear and quadratic coefficients and the three
divisions give at most $1+3+1+8+10+3=26$ relations in all. They fit
among the first six positions and the twenty matrix positions.
Each further relation has a new quotient, power or signed remainder
to index it. Use zero relations at all unused indices.
All weights are at most $K/2$ since $100D^3 A F_0<K/2$.
Thus for every position
$\omega_l+(1+m')\omega_\Gamma\le K/2+4K/16=3K/4$. The degrees are at most
$\max\{K/2,100D^3AF_0,G+1,R+1\}=K/2$. For the coefficients of
$\mathcal F$ use formal constants of log modulus at most
$\Lambda\le J/(K^3 e)\le J/E_0$. Each of its at most $(G+1)^7$
monomials contributes at most $2(G+1)^2$ signed terms to any one
linear or quadratic coefficient. The determinant costs at most $8!$
terms. Thus every coefficient sum is below $2^K$. This verifies all
conditions in Section~\ref{subsec:input}.

\subsection{Ten increases of order}
Choose the prime in the chain with
\[
 p>\max\{K,2g^3,2jd(100j^2dDW_0)^{jd}\},\qquad g=K^2/(64(n+1)).
\]
Construct $\mathcal Q$ over $\overline{\F}_p$.
We use components $0,\ldots,d$ of the rows for substitutions.
Truncation commutes with the ring operations by their recursive
definition. Tests in \eqref{eq:chaincriterion} use all $n=d+2$
components, with $P=pP_0$.

Put
\[
 \mathfrak a=0.99999\,b_0/10000,\qquad
 \mathfrak c=(1-H/R)(b_0+1)/10000,\qquad t_0=W_0-10 .
\]
For $1\le i\le10$ define
\[
 j_i=\left\lfloor\frac{\mathfrak a\Theta+t_0-330-1.000001t_{i-1}}
                              {1.000001+\mathfrak c}\right\rfloor,
 \qquad t_i=t_{i-1}+j_i .
\]
For all three values of $d$ and $29999\le b_0\le32500$ we have
\begin{equation}\label{eq:chainmargin}
 \begin{gathered}
 0<j_i<\Theta,\qquad
 \mathfrak a\Theta-\mathfrak c j_i+t_0-320-1.000001t_i\ge10,\\
 t_{10}-W_0-2M\ge25558 .
 \end{gathered}
\end{equation}
The middle inequality follows from the floor. Appendix~\ref{sec:cert}
checks all $75060$ steps with denominator $10^9R$ for the constants
in the numerator and denominator of the floor.

Let $X$ be the tuple of rows for $x$. For a tuple $\zeta$ of
independent row increments, take coefficients in the ordinary
polynomial ring in their components. We prove for $0\le i\le10$
and every $(v,h_*)\in\mathcal T_i$ that
\begin{equation}\label{eq:chainind}
 w(\beta)<t_iP_0\quad\Longrightarrow\quad
 v(G_\beta)\le -Kh_*P_0/2,\qquad
 G_\beta=[\zeta^\beta]\mathcal Q((0,X)+_W\zeta).
\end{equation}
The first row has center zero, so the lower bound on its weight
proves the case $i=0$. Assume the assertion for $i-1$.

For new row increments $z$ put
\[
 \Phi(z)=(J_yz+B(z),J_xz),\qquad
 D_\beta=[z^\beta]\mathcal Q((0,X)+_W\Phi(z)).
\]
All operations inside the rows are Witt operations. Fix $\beta$ with
$w(\beta)<t_iP_0$ and write $w_c(\beta)$ for its weight on the short
columns. For $H=0$ put $B=0$, $w_c(\beta)=0$. Define
\[
 f=(R-d)(\Theta-j_i)+
 \max\{0,H-d\}\big(j_i-\min\{j_i,\lceil w_c(\beta)/P_0\rceil\}\big),
 \qquad
 \mathcal P=\big(((U')^{-1})_0\big)^{fP_0}D_\beta .
\]
Thus $0\le f\le R\Theta$. Counting each matrix entry and each quadratic
coefficient in its output row, the combined weight in these entries
and the centers is at most the original row weight. Indeed the
product giving a linear or quadratic term has just one coefficient
factor, and addition distributes weight among the terms.
Hence $\mathcal P$ has weight at most $(9\overline W+f)P_0<KP_0$.
We apply \eqref{eq:chaincriterion} to $\mathcal P^p$, for which
$v(\mathcal P^p)/P=v(\mathcal P)/P_0$.

Fix $(v,h_*)\in\mathcal T_{i-1}$ and $\alpha,\epsilon$ satisfying
the antecedent of \eqref{eq:chaincriterion}.
We first prove
\begin{equation}\label{eq:chaincrude}
 v(\mathcal P)/P_0\le R_0(\alpha+\epsilon),\qquad R_0=2^{2800}.
\end{equation}
If $h_*=0$ all inputs have nonpositive size, so both this estimate
and the criterion hold. Otherwise pass to the fraction field modulo
the seminorm kernel. Each of $U',D'$ has an exact inverse of size at
most $h_*$. The errors in their connecting relations have size at
most $-Kh_*<-h_*$. Taking first components gives
\[
 \lambda(U)=\lambda(U')\ge-h_*,
 \qquad \lambda(\det J_*)=\lambda(D')\ge-h_* .
\]
In the truncated Witt ring over this field, \eqref{eq:wittinv}
gives $\|U^{-1}\|\le(2n-1)h_*$. Put
\[
 V_c=-\mathcal F(X)U^{-R},\qquad
 E'=(J_y-d\mathcal F_XJ_x)U^{-R}.
\]
For the ten pairs of long columns when $H>0$, put
\[
 C'_{\mu\nu}=\big([z_\mu z_\nu]\mathcal F(X+J_xz)-B_{\mu\nu}\big)U^{-H}
 \qquad(\mu\le\nu),
\]
where the coefficient inside the parentheses is computed in the
ordinary polynomial ring over the Witt ring, before taking components.
The relations give size at most $(-K+2nR)h_*<0$ for $V_c$ and the
entries of $E'-E_*$, and at most $(-K+2nH)h_*<0$ for
$C'_{\mu\nu}-C_{\mu\nu}$. Consequently every entry of
$X,J_*,U,V_c,E',C'$ has size at most $30GF_0(\alpha+\epsilon)$,
since the corresponding position weights are at most $20GF_0+1$.

Expand first in independent row variables $\eta,\xi$. By
\eqref{eq:chaintranslate} we have
\begin{equation}\label{eq:chainidentity}
 \mathcal S(-\mathcal F(X)+\eta,X+\xi)
 =\mathcal Q\big(\eta+\mathcal F(X+\xi)-\mathcal F(X),X+\xi\big).
\end{equation}
Separate terms of total $(\eta,\xi)$-weight below $t_{i-1}P_0$
from the rest. In each part substitute
\begin{equation}\label{eq:chainsubst}
 \xi=J_xz,\qquad
 \eta=J_yz+B(z)-\mathcal F(X+J_xz)+\mathcal F(X).
\end{equation}
The two resulting coefficients of $z^\beta$ add to $D_\beta$.
For use in both parts, if every monomial over the Witt ring has
at least $k$ increment factors then component $a$ has increment
weight at least $kp^a$. This follows by separate homogeneity in
the factors and weight homogeneity of addition.

In the lower part use the right side of \eqref{eq:chainidentity}.
Each increment component $a$ in the expansion about $(0,X)$ has
weight at least $p^a$ in $\eta,\xi$. Thus only $G_{\beta'}$ with
$w(\beta')<t_{i-1}P_0$ occur. The increment weight before the first
substitution is at most $9\overline W P_0$. Each unit costs at most
$G$ in extra $X$-weight because $\deg\mathcal F\le G$.
The weight in $\eta,\xi$ is at most $20G\overline W P_0$
by the left side of \eqref{eq:chainidentity}. Per unit of this
weight, \eqref{eq:chainsubst} costs at most $2G$ in $X,J_*,B_{\mu\nu}$
by expanding the matrix product and the polynomial.
All these rows have size at most $h_*$. Including the designated inverse,
\eqref{eq:chainind} bounds the contribution to $v(\mathcal P)$ by
\[
 (-K/2+20\overline W G+40\overline W G^2+f)h_*P_0<0 .
\]

In the upper part use the left side of \eqref{eq:chainidentity}.
Its first center is $U^RV_c$. The linear term of $\eta$ is $U^RE'z$.
For $H>0$ its terms of degree two on long columns alone are
$-U^H C'_{\mu\nu}z_\mu z_\nu$ summed over the ten pairs. The other
quadratic terms each involve a short column. When $H=0$ leave all
quadratic terms together. The terms of degree at least three come
from $-\mathcal F(X+J_xz)$.

For each contributing monomial split the weight in the first row of
$\mathcal S$ among the center, linear terms, corrected quadratic terms,
other quadratic terms and higher terms, writing the five weights
as $H_c,H_l,H_b,H_u,H_3$, respectively. Here $H_b=0$ if $H=0$.
This splitting is obtained by treating the five summands as independent
rows in Witt addition. With $H_\xi$ the weight in $\xi$, we have
\[
 \begin{aligned}
 H_c+H_l+H_b+H_u+H_3 &\ge\Theta P_0,\\
 H_\xi+H_l+H_b+H_u+H_3 &\ge t_{i-1}P_0,\\
 H_\xi+H_l+2H_b+2H_u+3H_3 &\le w(\beta)<t_iP_0 .
 \end{aligned}
\]
The first bound uses \eqref{eq:chaintranslate}, the second uses the
weight cutoff before \eqref{eq:chainsubst}, and the third counts the
increment factors. Thus $H_b+H_u+2H_3<j_iP_0$, and
$H_u\le w_c(\beta)$ if $H>0$.

Apply \eqref{eq:wittdiv} in the polynomial ring with
$U,V_c,E',C',X,J_x$ independent. For $H>0$ the exponent of $U_0$
that can be removed is at least
\[
 \begin{aligned}
 (R-d)(H_c+H_l)+(H-d)H_b
 &\ge (R-d)\Theta P_0-(R-H)(H_b+H_u+2H_3)-(H-d)H_u\\
 &\ge fP_0 .
 \end{aligned}
\]
Here $2(R-H)\ge R-d$ and $H_u\le\min\{j_iP_0,w_c(\beta)\}$.
For $H=0$ we have $H_c+H_l\ge(\Theta-j_i)P_0$ directly.
After specialization this factor cancels the inverse in logarithmic
value since $\lambda(U)=\lambda(U')$.

The remaining input weight is at most
\[
 \big(20G\overline W+\overline W(R+2G+3)\big)P_0 .
\]
Indeed the $X,\xi$ terms contribute at most $20G\overline W P_0$
after $\xi=J_xz$. The first row has weight at most $W_0P_0$.
Its center and linear terms cost at most $R+1$ per unit, the
corrected terms at most $H+1$, and the rest at most $2G$.
Since $30G(22G+R+3)\overline W<2^{1660}$ and $F_0=2^{1024}$,
the size bound on the independent rows proves \eqref{eq:chaincrude}.

If $\lambda(y)>0$, the relation for the position of weight $K/2$
representing $y^{K/2}$ has error of strictly smaller first-component
value than the power. In all cases this gives
\begin{equation}\label{eq:chainy}
 K\lambda(y)\le\min\{2h_*,(K+2n)\alpha+2\epsilon\}.
\end{equation}
If $\epsilon\ge\alpha$, the desired criterion follows from
\eqref{eq:chaincrude} and $2R_0+2n+3<K$. For $\epsilon<\alpha$ and
$\lambda(y)\le(1-4R_0/K)\alpha$, its left side is at most
$(K-2R_0)\alpha$. We may therefore suppose
$\epsilon<\alpha$ and $\lambda(y)>(1-4R_0/K)\alpha$.
Then $4F_0\lambda(y)>(4F_0-1)\alpha$ since $16F_0R_0<K$.
In \eqref{eq:chaindiv} this exceeds both the error bound and the
remainder bound $(\log U/\log T+n+2)\alpha$, since
$\log U/\log T\le F_0$. The first-component value of the product
of $U$ and the quotient is therefore $4F_0\lambda(y)$.
Subtracting the quotient bound yields
\[
 \lambda(U)/\alpha\ge\log U/\log T-n-3 .
\]

Estimate $D_\beta$ directly using \eqref{eq:chainmatrix}.
In each $X_i$ row the center and coefficient factors together cost,
before division by $\log T$, at most $100W_0lP_0$. For the designated
rows this follows from $c_i\log|x_i|\le50l$ and for the other rows
from $M\ell\le100W_0l$. With at most eight rows the sum is at most
$320IP_0$. The first row has zero center, so its row bound $-I$
applies to its full weight of at least $t_0P_0$. The quadratic
coefficients have bound $I=-I+2I$, assigning one $I$ to each of
the two long columns, counted with multiplicity. By separate
homogeneity the weights thus assigned to the columns equal the
increment weights in $z^\beta$. The total column contribution is
at most $1.000001t_iIP_0-H\log U\,w_c(\beta)$.

For $H>0$, rounding $w_c(\beta)/P_0$ upwards adds at most one.
Using $H\log U\le I$ and $b_0/10000\le Q/I<(b_0+1)/10000$ we obtain
\[
 \begin{aligned}
 f\log U+H\log U\,w_c(\beta)/P_0
 &\ge\big((R-d)\Theta-(R-H)j_i\big)\log U-I\\
 &\ge(\mathfrak a\Theta-\mathfrak c j_i)I-I .
 \end{aligned}
\]
For $H=0$ the same conclusion follows from
$f\log U\ge0.99999\cdot3.25(\Theta-j_i)I$
and $\mathfrak c\ge\mathfrak a$.
Each unit of input weight costs at most $n+2$ extra after rounding
and division by $\alpha$. Including the inverse estimate and
\eqref{eq:chainmargin} gives
\[
 \begin{aligned}
 \frac{v(\mathcal P)}{\alpha P_0}
 &\le\frac{(320-t_0+1.000001t_i)I-f\log U-H\log U\,w_c(\beta)/P_0}
                {\log T}+(9\overline W+f)(n+3)\\
 &\le -9I/\log T+(9\overline W+f)(n+3)<-F_0 .
 \end{aligned}
\]
Here $I/\log T\ge F_0/2$ and
$100(9\overline W+R\Theta)(n+3)<F_0$.
Together with \eqref{eq:chainy} and $F_0>2n+3$ this proves
\eqref{eq:chaincriterion} for $\mathcal P^p$.

At every pair in $\mathcal T_i$ we now have
$v(\mathcal P)\le-Kh_*P_0$. For $h_*>0$ the same first-component
argument gives units $U,\det J_*$ in the truncated Witt ring over
the fraction field. Multiplication by $(U'_0)^{fP_0}$ gives
$v(D_\beta)\le(-K+f)h_*P_0$. The determinant and cofactors have
sizes at most $9h_*$ and $8h_*$ respectively. By \eqref{eq:wittinv}
and the adjugate formula the inverse matrix entries have sizes at
most $(8+9(n-1)+n)h_*<80nh_*$.

To recover the original increments solve $\Phi(z)=\zeta$ by
\[
 z=J_*^{-1}\zeta-J_*^{-1}e_y B(z),
\]
where $e_y$ is the first coordinate column. This equation determines
the homogeneous terms successively in the ordinary power series ring
over the Witt ring, since $B$ is quadratic. In degree $k\ge1$ each
summand has $k$ increment factors, $2k-1$ inverse entries and
$k-1$ coefficients of $B$. Indeed combining terms of degrees
$a,b$ adds one inverse entry and one quadratic coefficient.
In component $a$ of such a summand the increment weight is $kp^a$,
and the increase in logarithmic value from its factors other than
increments is at most $161nh_*kp^a$. Witt addition preserves this
bound per unit of increment weight and gives weight at least $p^a$
in component $a$. Thus each prescribed weight requires only a
finite truncation, and terms of higher weight cannot contribute.
For $w(\beta)<t_iP_0$ the substitution into the expansion with
coefficients $D_{\beta'}$ gives
\[
 v(G_\beta)\le(-K+R\Theta+161nt_i)h_*P_0\le-Kh_*P_0/2
\]
by Appendix~\ref{sec:cert}. For $h_*=0$ all coefficients already
have nonpositive value. This completes the induction.

\subsection{Three further applications of the criterion}
For $w(\beta)<t_{10}P_0$ and $0\le i\le3$ we claim
\begin{equation}\label{eq:chainstrength}
 v(G_\beta)\le-Kg^ih_*P_0/2
 \qquad ((v,h_*)\in\mathcal T_{10+i}).
\end{equation}
The case $i=0$ is \eqref{eq:chainind}. Given $0\le i<3$, put
\[
 M_i=\lceil p/g^{i+1}\rceil,\qquad
 b'=\lceil16(2n+1)P/K\rceil,\qquad
 \mathcal P_i=G_\beta^{M_i}\big(((Z')^{-1})_0\big)^{b'} .
\]
As $p>2g^3$ and $p>K$, we have
$M_i\le3p/(2g^{i+1})$ and
$b'/P\le16(2n+1)/K+1/P\le K/(2g)$.
The weight of $G_\beta$ is at most $9\overline W P_0$, so that
of $\mathcal P_i$ divided by $P$ is at most
$27\overline W/(2g)+K/(2g)<K$.

At a pair of $\mathcal T_{10+i}$ satisfying the antecedent of
\eqref{eq:chaincriterion}, write $\mu=\lambda(Z')$. The exact
inverse gives $|\mu|\le h_*$. If $\lambda(y)\le0$,
\eqref{eq:chainstrength} and $M_i\ge p/g^{i+1}$ give
\[
 K\lambda(y)+v(\mathcal P_i)/P
 \le(-K/(2g)+b'/P)h_*\le0 .
\]
For $\lambda(y)>0$ the relation for $Z'$ gives
$\mu=K\lambda(y)/16$ by strict domination over the constant and
the error. Using $v(G_\beta)\le0$ and \eqref{eq:chainy} we obtain
\[
 K\lambda(y)+v(\mathcal P_i)/P
 \le(K-2n-1)\lambda(y)
 \le\frac{K-2n-1}{K}\big((K+2n)\alpha+2\epsilon\big)
 \le(K-1)\alpha+K\epsilon .
\]
The criterion now yields $v(\mathcal P_i)\le-Kh_*P$ on
$\mathcal T_{11+i}$. There $M_i v(G_\beta)\le-(K-b'/P)h_*P$.
Since $1-1/(2g)>3/4$ and $M_i\le3p/(2g^{i+1})$, this proves
\eqref{eq:chainstrength} at $i+1$.
\subsection{Recovering a relation at the original point}
Since $\pi(1)=1$ and $13<s$, the criterion \eqref{eq:chaincriterion}
fails for the constant $1$ at some pair $(v,h_*)\in\mathcal T_{13}$.
For parameters witnessing failure, \eqref{eq:chainy} yields
\[
 (K-1)\alpha+K\epsilon<K\lambda(y)
 \le\min\{2h_*,(K+2n)\alpha+2\epsilon\}.
\]
Thus $\lambda(y)>0$ and $(K-2)\epsilon<(2n+1)\alpha$, giving
$0\le\epsilon<\alpha<3h_*/K$. Pass to the fraction field modulo the
seminorm kernel. Write $\psi(X)=\lambda(X)/\lambda(y)$, using
$\psi$ on Witt rows and $l_T$ on the original integers.
The first component of every relation error has strictly negative
normalized value. For an integral position of weight $\omega$,
\[
 \psi(X)\le(\omega+n+1)K/(K-1)\le\omega+2n+4,
\]
since $\alpha/\lambda(y)<K/(K-1)$ and $\omega\le K/2$.
Write $E_1=2n+5$. After rounding, a weight specified by $l_T(X)$
therefore gives $\psi(X)\le l_T(X)+E_1$.

In the division by $S_*$, $\psi(R')\le F_0+E_1<4F_0$, hence
$\psi(S_*)+\psi(Q_*)=4F_0$. In particular all factors have finite
values. Each factor $X$ of $S_*$ satisfies
$|\psi(X)-l_T(X)|\le 3E_1$ by subtracting the upper bounds for the
other factors and for $Q_*$ from $4F_0$. Put $\chi=3E_1$.
Then $\psi(Z_*)>2^{599}$, so
$\psi(R_*)\le c_*+E_1<c_*+\psi(Z_*)$ in the division of $X_*^A$.
It follows that $A\psi(X_*)=c_*+\psi(Z_*)$. As
$0\le AB_*-c_*-l_T(Z_*)<1$ by rounding, we get
\[
 |\psi(X_*)-B_*|\le(\chi+1)/A,\qquad
 \mu=\psi(X_*)/B_*\in(1/2,2).
\]

Put $e_i=|\psi(Z_i)-\mu l_T(Z_i)|$ whenever the value is finite.
We have $e_{24}\le\chi+2(\chi+1)/A\le2\chi$ since
$l_T(Z_{24})<2B_*$. Suppose $e_i\le2\chi$ for $i\ge1$.
If $b_i''\ge0$, then
\[
 \psi(R_i)\le b_i''B_*+E_1<b_i''\psi(X_*)+\psi(Z_i),
\]
because $b_i''<2A$ and $\psi(Z_i)\ge B_*/2-2\chi$.
Consequently $A\psi(Z_{i-1})=b_i''\psi(X_*)+\psi(Z_i)$.
For $b_i''=-1$ this follows from $Z_i=Z_{i-1}^A X_*$ and
$\psi(Z_i)>0$. This also proves finiteness at $i-1$ in both cases.
The floor in the original quotient loses at most $\log2/\log T$
in $l_T$. Using $\psi(X_*)=\mu B_*$ now gives
$e_{i-1}\le e_i/A+2/(A\log T)\le2\chi$. Iteration gives
\begin{equation}\label{eq:readu}
 |\psi(u_1)-\mu l_T(u_1)|\le2\chi/A^{24}+4/(A\log T).
\end{equation}

If $h_0>0$, then $\psi(Y_0)\ge l_T(Y_0)-\chi>0$ by
\eqref{eq:basicprecision}. Starting from $H_0=Y_0^2$, the power
relations have positive right-hand values and give
$\psi(H_a)=(1+A^{-a})\psi(Y_0)$ by induction. The product
$X_*^{b_i'}H_{8(2+i)}$ therefore has normalized value within
$6D^3(\chi+1)/A+2\chi<3\chi$ of its logarithm to base $T$.
The signed remainder has normalized value at most
$l_T(X_*^{b_i'}H_{8(2+i)})-t/(20\log T)+E_1$,
a saving of $t/(20\log T)-E_1>2^{670}$.
The product dominates the remainder and the relation error. Hence
\begin{equation}\label{eq:auxvalues}
 C\psi(Y_i)=b_i'\psi(X_*)+\delta_i\psi(Y_0),\qquad
 |\psi(Y_i)-l_T(Y_i)|<4\chi ,
\end{equation}
the latter by \eqref{eq:offset}. These values are positive.
On a large first side $Y_1=|P_1|$. The corresponding error of
$|P_1|^{2A_1}$ is at most $8D\chi<2^{350}$. The same comparison gives
\[
 \psi(B_1)=2A_1\psi(P_1)-A_1\psi(X_*).
\]
Thus $|\psi(B_1)-l_T(B_1)|<10D\chi$ by \eqref{eq:anchorproj}.
This gives $\psi(B_1)>0$ since $\log|B_1|>14A_1t$ and
\eqref{eq:basicprecision} holds. On a small first side positivity
follows from $B_1=X_*$.

Suppose first that $\psi(u_1)>0$. Group the monomials of $\mathcal Q$
by their powers in the equation row and the two undesignated rows.
Among the groups with nonzero coefficient choose one of greatest
combined weight in these three rows. Let $f$ be its coefficient,
a polynomial in the designated rows. The coefficient of the same
increment monomial on the three rows after translation is precisely
$f(X_{1:j}+_W\zeta_{1:j})$, where the subscript denotes restriction
to the first $j$ rows. Indeed any positive weight from a center
reduces the increment weight in these rows, while setting their
centers to zero gives the original monomial. The extracted weight
is at most $(W_0+2M)P_0$. By \eqref{eq:chainmargin} and
\eqref{eq:chainstrength} at $i=3$, all translated coefficients of
$f$ of increment weight below $25000P_0$ therefore have logarithmic
value at most $-Kg^3h_*P_0/2$.

Apply Lemma~\ref{lem:wittout} on components $0,\ldots,d$ with
\[
 \gamma=j\overline W P_0,\quad E=311000jdP_0,\quad
 \theta=25000P_0,\quad \xi=P_0,\quad D_1=\Delta,\quad
 \sigma=6F_0h_*/K .
\]
The weight bound follows from $c_i\le50D$, and the level bound is
the restriction on $\mathcal Q$. Each designated position has
weight at most $F_0$ since $\log|x_i|\le\ell=10^{-5}I$, so its
row size is at most $(F_0+n+1)\alpha<\sigma$.
Here $E\ge d(\theta-\xi)$ and $0<\xi<\theta<\gamma$. The prime bound
was imposed before constructing $\mathcal Q$.
The inequalities $640C_j<\Delta$ and $Kg^3h_*P_0/2\ge\theta\Delta\sigma$
follow respectively from
\[
 1280(jd+1)j\overline W(311000jd)^{jd}
 <2^b\,24999^{jd+1}(d!)^j,\qquad K^2g^3>12\cdot25000 F_0\Delta ,
\]
verified in Appendix~\ref{sec:cert}. Dividing the resulting relation
by $\lambda(y)$ gives
\[
 v_u\psi(u_1)+v_B\psi(B_1)+\sum_{i=1}^{h_0} v_i\psi(Y_i)=0
\]
with integral coefficients of modulus at most $\Delta$, not all zero.
The fixed signs leave the first-component values unchanged.

For a small first side take $\phi=v_B$ and $w_i=v_i$. For a large
first side take $\phi=-A_1v_B$, $w_1=v_1+2A_1v_B$ and $w_i=v_i$
for $i>1$. In either case put
\[
 a_*=Cv_u,\qquad b_*=C\phi+\sum_i w_i b_i' .
\]
Multiplying by $C$ and using \eqref{eq:auxvalues} yields
\[
 a_*\psi(u_1)+b_*\psi(X_*)+\psi(Y_0)\sum_i w_i\delta_i=0 ,
\]
where the last term is omitted if $h_0=0$. Since $|w_i|\le3D\Delta$
and $b_i'\le6D^3$, we have $|a_*|\le D^2\Delta$ and
$|b_*|\le D^3\Delta+54D^4\Delta\le80D^4\Delta$.
If $a_*=b_*=0$ and $h_0=0$, then $v_u=v_B=0$, a contradiction.
If $a_*=b_*=0$ and $h_0>0$, some $w_i$ is nonzero, since otherwise
$\phi=0$ and all the original coefficients vanish. For the first
such index $i$ the remaining sum has modulus at most
$3D\Delta\delta_i/(A^8-1)<\delta_i$. This contradicts
$\psi(Y_0)>0$ and $|w_i|\ge1$.

When $h_0>0$, the identities $\delta_1=A^{-24}$ and
$\delta_{i+1}=A^{-8}\delta_i$ give
$|\sum_i w_i\delta_i|\le12D\Delta/A^{24}$, and
$\psi(Y_0)\log T\le t/16+\chi\log T<L$. When $h_0=0$ the
auxiliary term is absent.
Multiplying by $(\log T)/\mu$ and using \eqref{eq:readu} gives
\begin{align}
 |a_*\log u_1+b_*\log X_*|
 &\le 2D^2\Delta(2\chi L/A^{24}+4/A)+24D\Delta L/A^{24}
 \nonumber\\
 &<2^{-12000}L\Delta^{-2}.\label{eq:readpair}
\end{align}
Indeed $A^{24}\ge2^{24576}\Delta^3$, $4D^2\chi+24D<2^{640}$
and $8D^2\Delta^3/L<2^{-13000}$ by $L>\Delta^{10^{11}}$.
If $\psi(u_1)\le0$, take $(a_*,b_*)=(1,0)$ instead. Since
$\mu l_T(u_1)\ge0$, \eqref{eq:readu} gives
$\log u_1\le2(2\chi L/A^{24}+4/A)$, proving \eqref{eq:readpair}
also in this case.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:approx}]
On a small first side replace $\log X_*$ by $\log z_1$, losing at
most $7|b_*|\log D$. On a large first side multiply by $A_1$ and
use \eqref{eq:anchorproj}. The coefficients of $\log u_1,\log z_1$
then become $(A_1a_*-2b_*,b_*)$, at an additional cost of at most
$51A_1|b_*|(h+\log D)$. In either case the new pair is nonzero
and the sum of its absolute entries is below $250D^4\Delta$.

During ascent write each logarithm as an integral row applied to
$(\log u_1,\log z_1)^t$ plus an error. The initial rows for $u_1,y_1,z_1$
are $(1,0),(-1,1),(0,1)$ with errors at most $h$ by \eqref{eq:growth}.
At each step add the retained rows. Each pair remains unimodular
since replacing a row by the sum of the other two gives determinants
equal up to sign to that of the retained pair. By \eqref{eq:growth}
the error at weight $w'$ is at most $(2w'-1)h$, by adding the two
previous error bounds and $h$. Each entry has modulus at most $w'$.
The final weights are at most $D^2$. Invert the pair for $\log a_1,L$.
The inverse has entries of modulus at most $D^2$, so the resulting
coefficients have modulus below $800D^6\Delta$ and are not both zero.
Each of the two final row errors is at most $2D^2h$. The total
error is therefore at most
\[
 D2^{-12000}L\Delta^{-2}
 +5000D^5\Delta(h+\log D)+6400D^8\Delta h
 <2^{-8000}L\Delta^{-2} .
\]
Here $D<2^{303}$, $h>1$, $\Delta\ge2^{500000}$ and
$L/h>\Delta^{10^{11}}$. The coefficient of $\log a_1$ is nonzero
since the error is below $L/2$. Change signs as needed and divide
by the common divisor to obtain $s_1\log a_1-r_1L$ with $1\le s_1\le B'$.
Since $0\le\log a_1\le L/2$, an integer $r_1$ outside $[0,s_1/2]$
would give error at least $L/2$. Repeating the argument in the other
ordering gives the second fraction with the same bounds.
\end{proof}
\section{A two-component trace estimate}\label{sec:height}

\begin{proposition}\label{prop:rel}
If $k\ne2$ and $m$ has two distinct representations, then $L\le Zh$.
\end{proposition}

Assume $L>Zh$. For the fractions and bounds of
Proposition~\ref{prop:approx}, put
\[
 u_i=X_{s_i-r_i,r_i}(a_i,b_i,m),\quad q_i=s_i,\quad
 \mathcal D=4B'.
\]
Here $D=10^{91}$ and $\Delta=2^b$ as in Section~\ref{sec:projection}.
By \eqref{eq:tiny}, $\log u_i\le\mathcal E+2B'h$.
Since $L>B'h$, we can apply Lemma~\ref{lem:conic} on both sides.
Retain its notation $k',c',\nu$ and give the remaining symbols a side
index $i$, writing $d_i,e_i,U'_i,V'_i$ for $C,S,U,V$ and $h_i$ for $h_0$.
Let
\[
 L'=\log(c'm^\nu-k'),\quad a_i^*=\log(d_i+k'),\qquad
 \mathcal H=a_1^*+a_2^*,\qquad C_*=10^{17}\mathcal D^2,\quad
 K=10^{38}\mathcal D^3 .
\]
In this section $K$ denotes the degree parameter of the vanishing chain.
We have
\begin{equation}\label{eq:trlarge}
 L'\ge L>\max\{10^{25}\mathcal D^2\mathcal H,\ 
                    2C_* K^{102400+1601\cdot 2^{22}}\}.
\end{equation}
Indeed $c'=c^\nu$ gives $\mathcal H\le4(\mathcal E+(2B'+1)h)$.
Since $Z>\Delta^{10^{11}}$ and $8000D^6<2^{1840}$,
\[
 \frac{10^{25}\mathcal D^2\mathcal H}{L}
 <4\cdot10^{25}\cdot2^{3680}
 \big(2^{-8000}+2^{1840}\Delta^{3-10^{11}}\big)<1.
\]
Also $\log_2\mathcal D<b+1840$, $\log_2 K<3b+5648$ and
$102400+1601\cdot2^{22}<6.72\cdot10^9$.
For $b\ge500000$ the binary logarithm of the second term is less than
$2.1\cdot10^{10} b<\log_2 Z$.

\subsection{Separation of the two leading terms}
On either side suppress the index on $q_i,z_i,\lambda_i,P_i,b_i^0,a_i^*$.
For the final vector $(q-p_i,p_i)$ in the reversed path, put
\[
 \beta^+=z^q\lambda^{-p_i},\qquad
 \beta^-=P^q/\beta^+,\qquad R=\exp(L')-\beta^+,\qquad
 \omega=\exp(-L'/(2q)).
\]
The terms $\beta^\pm$ are conjugate by \eqref{eq:conic}. The bound on the
coefficient norm in \eqref{eq:path} gives $\log z\ge L'/q-9a^*$.
By \eqref{eq:edges},
\begin{equation}\label{eq:trres}
 R=h_i\frac{\beta^+}{z}(q-p_i+p_i\lambda+\vartheta),\qquad
 |\vartheta|<\omega,\qquad 0<R/\beta^+<\omega .
\end{equation}
In fact the remaining terms have modulus at most
$(b^0)^{9q-1}z^{q-2}$, even for $q=1$. Dividing by $h_i\beta^+/z$
costs at most $(b^0)^{p_i+1}/z^{q-1}$ since $h_i\ge1/b^0$.
The resulting bound $\exp(11qa^*)/z$ is less than $\omega$ by
\eqref{eq:trlarge}, as is $2q(b^0)^2/z$ for the last inequality.
Taking logarithms, using $1/2<(q-p_i+p_i\lambda+\vartheta)/q<2b^0$, gives
\begin{equation}\label{eq:trlogs}
 \begin{gathered}
 |\log\beta^+-L'|\le\omega,\qquad
 |\log z-L'/q|\le a^*+1,\qquad
 |\log(R/q)-(1-1/q)L'|\le3a^*+3 .
 \end{gathered}
\end{equation}
In particular $\beta^+>1>\beta^-$ by $P\le(b^0)^5$.

We claim that $\beta_1^\sigma\ne\beta_2^\tau$ for all signs.
Equality for either matching pair would identify the two quadratic
fields, since each term differs from its conjugate and so generates
its field. Conjugation would then give equality for both pairs.
In particular $R_1=R_2$. If $q_1>q_2$, \eqref{eq:trlogs} gives
\[
 L'(1/q_2-1/q_1)+\log(q_1/q_2)\le3\mathcal H+6,
\]
contrary to \eqref{eq:trlarge} since $q_i\le\mathcal D/4$.
Interchanging sides gives $q_1=q_2=q$. The norms give $P_1=P_2$,
hence $d_1=d_2$ by strict decrease in Lemma~\ref{lem:conic}.
Write $\lambda$ for the common unit,
$\xi=z_1/z_2=\lambda^{(p_1-p_2)/q}$ and $c_j=q-j+j\lambda$.
Then $\xi^*=\xi^{-1}$ and \eqref{eq:trres} gives
\[
 |c_{p_1}-\xi c_{p_2}|\le(1+\lambda)\omega .
\]
Its conjugate has modulus at most $2q\lambda$. The product is a
rational integer. Indeed $\Z[\lambda,\xi,\xi^{-1}]$ is spanned over
$\Z$ by $\lambda^a\xi^b$ for $a=0,1$ and $0\le b<q$, by the monic
quadratic and the formula for $\xi^q$. Multiplication by any element
on these generators gives an integral matrix whose monic characteristic
polynomial annihilates the element, by the adjugate identity applied to
the vector of generators. A rational root of such a polynomial is integral
by clearing denominators. The product has modulus less than one by
\eqref{eq:trlarge}, so $c_{p_1}=\xi c_{p_2}$.

If $p_1\ne p_2$, the norm $q^2+(d_1-2)j(q-j)$ of $c_j$ forces
$p_1+p_2=q$. The identity for $c_{p_1}$ gives equality of $c_j\lambda^{-j/q}$ at the two indices. For $s=\min(p_1,p_2)/q$, $u=1-2s$ and
$v=(\lambda-1)/(\lambda+1)$, we have $0<u,v<1$. Yet
\[
 \frac{c_{qs}\lambda^{-s}}{c_{q(1-s)}\lambda^{s-1}}
 =\lambda^u\frac{1-uv}{1+uv}>1 ,
\]
since $f(x)=\log((1+x)/(1-x))$ has $f(0)=0$ and strictly increasing
derivative $2/(1-x^2)$ on $(0,1)$, giving $f(uv)<u f(v)$.
Thus $p_1=p_2$ and $z_1=z_2$. Now \eqref{eq:conic} recovers the
same ordered parents, and $d_i$ recovers the same label $u_i$.
The final vector determines the exchanges by Section~\ref{sec:conic},
so the representations coincide. This proves the claim.

\subsection{Integral traces and the vanishing chain}
Set $\Delta_i=d_i^2-4=e_i^2$, $A_i=(d_i-2)\Delta_i$ and
$\tau_i=A_i z_i$. Form the integers
\begin{align*}
 V_i&=\tau_i+\tau_i^*=A_i(U'_i-h_i),\\
 U_i&=e_i(\tau_i-\tau_i^*)=A_i\big(d_i(U'_i-h_i)-2(V'_i-h_i)\big),\\
 H_i&=\tau_i\tau_i^*=A_i(d_i+k')^2(d_i+(k')^2-2).
\end{align*}
They are positive by \eqref{eq:conic}, and
$\Delta_i V_i^2-U_i^2=4\Delta_i H_i$.
Put
\[
 C_0=(4A_1A_2)^{\mathcal D},\qquad
 S_i=C_0(\beta_i^++\beta_i^-),\qquad R_*=S_1-S_2,\qquad
 \mathcal J=\prod_{\sigma,\tau=\pm1}(C_0\beta_1^\sigma-C_0\beta_2^\tau).
\]
In the ring with the two formal roots $e_i^2=\Delta_i$,
\begin{equation}\label{eq:trpoly}
 C_0\beta_i^\sigma=
 2^{2\mathcal D-p_i-q_i} A_{3-i}^{\mathcal D}
 (d_i-2)^{\mathcal D-q_i}e_i^{2\mathcal D-3q_i}
 (e_iV_i+\sigma U_i)^{q_i}(d_i-\sigma e_i)^{p_i}.
\end{equation}
This follows by using $(V_i+\sigma U_i/e_i)/(2A_i)$ for the two
values of $z_i$ and $(d_i-\sigma e_i)/2$ for the corresponding inverse
unit. Each change of root sign permutes the two expressions on that
side. Thus $S_i,\mathcal J$ are integral polynomials in the $d_i,U_i,V_i$,
by collecting even powers of both roots. Put
\[
 F_* = A_1H_1 A_2H_2 U_1V_1 U_2V_2 C_0 S_1S_2,\qquad X=F_*\mathcal J\ne0.
\]
In $F_*$ the factors $H_i,C_0,S_i$ are independent positions.
The polynomials defining $C_0,S_i,R_*,X$ have degrees below $10^7\mathcal D$
and coefficient norms below $2^{10^8\mathcal D}$. Indeed each expression
in \eqref{eq:trpoly} has degree at most $8\mathcal D$ and norm at most
$2^{12\mathcal D}$ before reducing the roots, since $\|A_i\|_1\le15$.
The product of four differences has degree at most $32\mathcal D$
and norm at most $(2\cdot2^{12\mathcal D})^4$.
Each pair of root factors costs at most five in norm on reduction
and preserves the degree bound, while $F_*$ has degree $15$ and
norm at most $15^2$.

At the given integer point,
\begin{align}
 &\log A_i\le3a_i^*,\qquad \log H_i\le11a_i^*,\qquad
 |\log(S_i/C_0)-L'|\le2,\nonumber\\
 &|\log U_i-L'/q_i|,\ |\log V_i-L'/q_i|\le7a_i^*+3,\nonumber\\
 &|R_*|\le C_0\exp\big((1-1/\mathcal D)L'+5\mathcal H+\log(10\mathcal D)+4\big).
 \label{eq:trsizes}
\end{align}
For the first two lines use \eqref{eq:trlogs}, $H_i=A_i^2P_i$,
$1<e_i<d_i+k'$ and $0<P_i/z_i^2<1/2$.
For the last line cancel $\exp(L')$ in the two leading terms and
bound $R_i$ by \eqref{eq:trlogs} and $\beta_i^-$ by one.
In particular $\log |X|<10^9\mathcal D L'$ since
$\log C_0\le\mathcal D(\log4+3\mathcal H)$ and each factor of
$\mathcal J$ has modulus at most $S_1+S_2$.

Apply the construction of Section~\ref{subsec:input} with
\[
 n=2,\quad s=1,\quad a'=20,\quad \mathfrak e=K^{102400},\qquad
 J=L'/(2C_*\mathfrak e),\quad z_0=K^{1601}.
\]
Here $\mathfrak e$ denotes the scale factor $e$ in that construction. By \eqref{eq:trlarge},
$J>z_0^{2^{22}}$, $z_0>2^{22}$, and $W\ge K^{1601\cdot64}>K^3\mathfrak e$.
The index count is $126=3\cdot21\cdot2$, so
$2^{12}\cdot126\le K$, $2^{113}\cdot126\cdot2\le K^{15}$ and
$(K^{15})^{20\cdot126}\le\mathfrak e$.
The single rational coordinate is $X$, with its inverse, and the
common denominator is $X$. We have $\log|X|<K\mathfrak e J-1<J^2$.
For $v_*=2J/W^4\ge2\sqrt J$ the binomial estimate in
Section~\ref{sec:chain} gives more than
$\exp(v_*)/(10v_*)\ge v_*^6/(10\cdot7!)>J^2/\log2$
primes with logarithms in $(v_*/2,v_*]$. Since fewer can divide $X$,
choose such a prime $t'$ coprime to $X$. The distinguished position
$t=(t')^{\mathfrak e W^4}$ satisfies $\mathfrak e J\le\log t\le2\mathfrak e J$.
Write
\[
 T=L'/\log t\in[C_*,2C_*],\qquad T_i=T/q_i,\qquad
 \ell=\log C_0/\log t,\qquad S=2(T_1+T_2)+2T+3\ell .
\]
Then $\log t>5\cdot10^7\mathcal H$ and $\ell<10^{-6}\mathcal D$.
The estimates \eqref{eq:trsizes} give
$|\log F_*/\log t-S|\le (28\mathcal H+16)/\log t<1$.
Let $b_*=\lceil2S\rceil$ and write $t^{b_*}=QF_*+W_*$ with
$0\le W_*<F_*$. The integral positions and weights are
\[
\begin{array}{ll}
 t,\ t^{K/2}&1,\ K/2\\
 d_i,\ H_i,\ U_i,\ V_i\quad(i=1,2)&1,\ 1,\ \lceil T_i\rceil+1,\ \lceil T_i\rceil+1\\
 C_0,\ S_1,\ S_2 &\lceil\ell\rceil+1,\ \lceil T+\ell\rceil+1,\ \lceil T+\ell\rceil+1\\
 R_*&\lceil T+\ell-T/\mathcal D\rceil+1\\
 Q,\ W_*&\lceil S\rceil+2,\ \lceil S\rceil+1\\
 \Gamma=1,\ \Gamma X&\lceil10^9\mathcal D T\rceil+1\quad\text{for both}.
\end{array}
\]
These bounds follow from \eqref{eq:trsizes} and $Q\le t^{2S+1}/F_*$.
In particular $\log(10\mathcal D)+4<\log t/2$ by \eqref{eq:trlarge}.
Pad the eighteen positions with two zeros of weight one.
The largest weight is $K/2$, and $K/2+2(\lceil10^9\mathcal D T\rceil+1)\le K$.
The relations are the power identity, the two displayed equations
$\Delta_i V_i^2-U_i^2=4\Delta_i H_i$, the definitions of $C_0,S_i,R_*$,
the division identity and $X-F_*\mathcal J=0$, with zero relations
elsewhere. Here $X$ in the last relation denotes the rational coordinate.
All degrees are at most $K$ and coefficient norms at most $2^K$
by \eqref{eq:trpoly} and $b_*\le15T$. Thus only signed products of variables are needed.

Take the resulting prime $p>10^6\mathcal D^2$. For a Witt row $Y$
write $Y_{[0]},Y_{[1]}$ for its two components. The weight scale
$p^{n-1}$ in Section~\ref{subsec:input} is now $p$.
Apply \eqref{eq:chaincriterion} at stage zero to the $p$th power of
the first component of each relation. Its weight is at most $Kp$,
and its logarithmic value divided by $p$ is at most $-Kh_*$,
whereas $Kv(t_{[0]})\le Kh_*$. Hence every first-component identity
holds at $\pi$. Since the designated inverse is exact,
$\pi((F_*)_{[0]})$ and $\pi(\mathcal J_{[0]})$ are nonzero.

\subsection{Polynomial tests in the two components}
Work first with independent components of $d_i,U_i,V_i$ of weights
$1,p$. All constants in row operations are images of integers.
Adjoin formal roots $e_{i,[0]}^2=\Delta_{i,[0]}$ of weight one.
Put
\[
 \widehat H_i=\Delta_i V_i^2-U_i^2,\qquad
 \widehat B=A_1\widehat H_1 A_2\widehat H_2,
\]
and localize at $\widehat B_{[0]}$. Monic reduction leaves a free
basis $1,e_{1,[0]},e_{2,[0]},e_{1,[0]}e_{2,[0]}$ over the component
polynomial ring before localization. Thus localization is injective,
and reduction does not increase weight.

On side $i$ write $e,U,V,\widehat H$ for $e_i,U_i,V_i,\widehat H_i$. The formulas for length two give
\[
 (xy)_{[1]}=x_{[0]}^p y_{[1]}+y_{[0]}^p x_{[1]},\qquad
 e_{[1]}=\frac{\Delta_{i,[1]} e_{[0]}^p}{2\Delta_{i,[0]}^p},
 \qquad e^2=\Delta_i .
\]
With signs $\sigma=\pm1$ form the rows
\[
 M^\sigma=eV+\sigma U,\qquad
 \tau^\sigma=M^\sigma/(2e),\qquad \lambda_\sigma=(d_i+\sigma e)/2,\qquad
 \beta_i^\sigma=(\tau^\sigma/A_i)^{q_i}\lambda_{-\sigma}^{p_i}.
\]
They are units since $M^+M^-=\widehat H$, $\lambda_+\lambda_-=1$
and $\Delta_i$ divides $A_i$.
Define, with both sides restored,
\[
 Z^{\sigma\tau}=\beta_1^\sigma/\beta_2^\tau,\qquad
 Y(x)=x_{[1]}/x_{[0]}^p,\qquad Y(xy)=Y(x)+Y(y).
\]
In particular, $Y(\tau^\sigma)=Y(M^\sigma)-Y(e)-Y(2)$ and
$Y(\lambda_\sigma)=Y(d_i+\sigma e)-Y(2)$, where $Y(2)$ is a field
constant.

Set $N=\lfloor p/2\rfloor$, $b_0=\lfloor p/(100\mathcal D)\rfloor$,
$E=500\mathcal D$ and $m_0=4\mathcal D b_0+2pE$.
Let $\mathcal V$ consist of the polynomials $P(X_1,X_2)$ over
$\overline{\F}_p$ of separate degrees at most $b_0,E$ satisfying
\begin{equation}\label{eq:trjet}
 P(\exp \zeta,-\zeta)=0\bmod \zeta^N,\qquad
 \exp \zeta=\sum_{j=0}^{N-1}\zeta^j/j!\bmod \zeta^N
\end{equation}
in a formal variable $\zeta$. For each such polynomial form
\begin{equation}\label{eq:trtest}
 G_P=\widehat B_{[0]}^{4m_0}
 \prod_{\sigma,\tau=\pm1}P\big(Z^{\sigma\tau}_{[0]},Y(Z^{\sigma\tau})\big).
\end{equation}
We check that this is a polynomial in the original components of
weight less than $2\cdot10^5\mathcal D p$.

The weight of $\widehat B_{[0]}$ is $14$. For a single side
$\widehat B_{[0]}^2(\tau^\sigma/A_i)_{[0]}$ has weight at most
$28-3-2+1+2=26$, using $1/e_{[0]}=e_{[0]}/\Delta_{i,[0]}$ and
one factor of $\widehat B_{[0]}$ for each denominator $A_{i,[0]}$,
$\Delta_{i,[0]}$. The expression
$\widehat B_{[0]}(A_i/\tau^\sigma)_{[0]}$ has weight at most
$14-4+3+1+2=16$ by $M^+M^-=\widehat H$.
Since $2q_1+q_2\le4\mathcal D$, clearing the first argument in
\eqref{eq:trtest} with $\widehat B_{[0]}^{4\mathcal D}$ therefore
gives a polynomial of weight at most
$56\mathcal D+2q_2+p_1+p_2\le57\mathcal D$.

For the second argument, $\Delta_{i,[0]}^p M^\sigma_{[1]}$ and
$\Delta_{i,[0]}^p(d_i+\sigma e)_{[1]}$ have weights at most
$4p,3p$. Indeed the formula for $e_{[1]}$ gives these bounds for
the terms linear in second components, and the other terms have
ordinary degree $p$ in the first components of the summands.
Using the opposite signs to invert $M^\sigma_{[0]}$ and
$(d_i+\sigma e)_{[0]}$ gives
\[
\begin{array}{c|c}
 \text{polynomial}&\text{weight at most}\\ \hline
 \widehat B_{[0]}^pY(M^\sigma)&(14-2-4+4+2)p=14p\\
 \widehat B_{[0]}^pY(d_i+\sigma e)&(14-2+3+1)p=16p .
\end{array}
\]
The denominators here divide $\widehat B_{[0]}^p$ since
$\Delta_i\widehat H$ divides $\widehat B$ and
$(d_i+e)(d_i-e)=4$. Also $2Y(e)=Y(\Delta_i)$, and after multiplying by
$\widehat B_{[0]}^p$ both $Y(\Delta_i),Y(A_i)$ have weight at most $14p$.
By additivity of $Y$ on products, $\widehat B_{[0]}^{2p}Y(Z^{\sigma\tau})$
has weight at most $30p$. A monomial of bidegree $(a,j)$ thus uses
at most $4\mathcal D a+2pj\le m_0$ copies of $\widehat B_{[0]}$.
Multiplying out gives the bound
\[
 4(14m_0+60\mathcal D b_0+30pE)<2\cdot10^5\mathcal D p<Kp .
\]
Changing a root sign interchanges the corresponding factors, including
their second components because $p$ is odd. In the free basis the
three nonconstant root coefficients therefore vanish. This proves the
polynomial assertion, including at points where the denominator vanishes.

\subsection{Estimates at the valuations}
Fix $(v,h_*)\in\mathcal T_0$ and $\alpha,\epsilon\ge0$ as in the
antecedent of \eqref{eq:chaincriterion}. Denote the two-component size
by $\|\,\cdot\,\|$ as in Section~\ref{sec:witt}. Put
$\lambda_0=v(t_{[0]})$ for the base position. If $h_*=0$ all components
have nonpositive value, so the criterion holds. It also holds for
$\lambda_0=-\infty$. Otherwise let $\delta=\max(0,\alpha-\lambda_0)$.
If $\lambda_0>0$, the power relation gives
$(K/2)\lambda_0\le(K/2+2)\alpha+\epsilon$, since the error has
negative value. Combining this with the definition of $\delta$ gives
\begin{equation}\label{eq:trpower}
 K\lambda_0\le (K+4)\alpha+2\epsilon-K\delta .
\end{equation}
If $\max(\delta,\epsilon)\ge\alpha/100$, the weight bound alone gives
\[
 v(G_P)/p\le2\cdot10^5\mathcal D\big((T+4)\alpha+\epsilon\big)
 \le (K-2)\epsilon+K\delta-5\alpha .
\]
Indeed $\alpha\le100(\delta+\epsilon)$, $T\le2\cdot10^{17}\mathcal D^2$
and $K=10^{38}\mathcal D^3$. This proves the criterion in this case.

Suppose now $\delta,\epsilon<\alpha/100$. Write
\[
 r=T\alpha,\qquad r_i=T_i\alpha,\qquad l=\ell\alpha,\quad
 \epsilon_0=\alpha+T\delta,\quad \eta=10000\alpha+1000T\delta .
\]
Here $\lambda_0>.99\alpha$, so $\alpha<2h_*$ and $\epsilon_0<Th_*$.
For $2T\le S\le7T$ the division relation yields
\[
 b_*\lambda_0\ge2S\alpha-15T\delta>(S+5)\alpha\ge\|W_*\|,\qquad
 v((F_*)_{[0]})=b_*\lambda_0-v(Q_{[0]})\ge S\alpha-30\epsilon_0 .
\]
The equality uses the strict inequality and the negative error value.
In the product $F_*$ assign the following targets $t_Y$.
\[
\begin{array}{c|cccccccc}
 Y&d_i-2&\Delta_i&H_i&U_i&V_i&C_0&S_1&S_2\\\hline
 t_Y&0&0&0&r_i&r_i&l&r+l&r+l
\end{array}
\]
The first five columns occur for each side, and the targets sum to
$S\alpha$. Their weights give $\|Y\|\le t_Y+8\epsilon_0$, using
$\|\Delta_i\|\le2\max(0,\|d_i\|)$. Subtracting the other twelve
upper bounds gives
\begin{equation}\label{eq:trtarget}
 t_Y-150\epsilon_0\le v(Y_{[0]})\le\|Y\|\le t_Y+8\epsilon_0 .
\end{equation}

Pass to the fraction field of the quotient by the seminorm kernel.
We may adjoin both square roots while extending the absolute value.
Indeed, first complete the field by Cauchy sequences modulo null
sequences. For a Cauchy sequence not tending to zero, choose $\delta>0$
exceeded by the moduli of infinitely many terms. Beyond the point
where all differences have modulus less than $\delta$, comparison
with any such term gives constant nonzero modulus by the ultrametric
inequality. The reciprocals on this tail form a Cauchy sequence. If $a$ is nonsquare in this completion then
$|x^2-ay^2|=\max(|x|^2,|ay^2|)$. Otherwise $u=y/x$ would satisfy
$|1-au^2|<1$. Replacing $u$ by $u(3-au^2)/2$ preserves its modulus,
squares the error up to the factor $(4-au^2)/4$ of modulus at most
one, and changes $u$ by an amount of modulus $|u|\,|1-au^2|$.
Iteration converges to a root of $au^2=1$. The displayed maximum
formula makes $|x+y\sqrt a|=|x^2-ay^2|^{1/2}$ ultrametric, and the
quadratic norm gives multiplicativity. Repeating this construction
suffices. Lift each first-component root by the formula for $e_{[1]}$.

Distinguish the rows $C_0,S_i$ from the values
$\widetilde C,\widetilde S_i$ recomputed by their defining polynomials.
Their respective differences have size at most $-Kh_*$.
Put $\widetilde H_i=\widehat H_i/(4\Delta_i)$.
By \eqref{eq:wittinv} and \eqref{eq:trtarget},
$\|\Delta_i^{-1}\|\le308\epsilon_0$ and
$\|\widetilde H_i-H_i\|\le-Kh_*+308\epsilon_0<-150\epsilon_0$.
Thus the recomputed rows still satisfy \eqref{eq:trtarget}, with
the same first-component values under $v$. In particular all needed
denominators are units, and
\[
 v(\widehat B_{[0]})\le80\epsilon_0,\qquad
 \|\widetilde S_1-\widetilde S_2\|
 \le r+l-r/\mathcal D+8\epsilon_0 .
\]
The first bound uses $\widehat H_i=4\Delta_i\widetilde H_i$,
and the second uses $R_*$ and the errors of the three relations.
The exact identities of rows are
\[
 \tau^+\tau^-=\widetilde H_i,\qquad
 \beta_i^++\beta_i^-=\widetilde S_i/\widetilde C .
\]

Choose the sign of $e$ separately on each side so that
$v(\tau^+_{[0]})\ge v(V_{[0]})$, possible since $\tau^++\tau^-=V$.
By the root formula and \eqref{eq:trtarget},
$-75\epsilon_0\le v(e_{[0]})\le4\epsilon_0$ and
$\|e\|\le83\epsilon_0$. For any unit $x$ the inverse bound is
$\|x^{-1}\|\le\|x\|-2v(x_{[0]})$. Hence
\[
 \|e^{-1}\|\le233\epsilon_0,\quad \|A_i\|\le16\epsilon_0,\quad
 \|A_i^{-1}\|\le616\epsilon_0,\quad \|\lambda_\pm\|\le83\epsilon_0 .
\]
Inserting these in $\tau^+=(V+U/e)/2$ and using $\eta\ge1000\epsilon_0$
gives
\[
 \begin{gathered}
 v(\tau^+_{[0]})\ge r_i-150\epsilon_0,\quad
 \|\tau^+\|\le r_i+4\eta,\quad \|1/\tau^+\|\le-r_i+6\eta,\\
 -r_i-5\eta\le v(\tau^-_{[0]})\le\|\tau^-\|\le-r_i+7\eta .
 \end{gathered}
\]
For the second line use $\tau^-=\widetilde H_i/\tau^+$ and
\eqref{eq:trtarget}. Consequently for each sign, using
$p_i<q_i\le\mathcal D/4$ and $\lambda_+\lambda_-=1$,
\[
 \sigma r-3\mathcal D\eta\le v(\beta_{i,[0]}^\sigma)
 \le\|\beta_i^\sigma\|\le\sigma r+4\mathcal D\eta .
\]
Indeed each factor $\tau^\sigma/A_i$ has first-component value
at least $\sigma r_i-6\eta$ and size at most $\sigma r_i+8\eta$,
and each unit $\lambda_\pm$ costs at most $\eta$ in either direction.
Also
\begin{equation}\label{eq:trY}
 v(Z_{[0]}^{\sigma\tau})\le2r+7\mathcal D\eta,\qquad
 v\big(Y(Z^{\sigma\tau})\big)/p\le12\eta .
\end{equation}
For the second inequality use $v(Y(x))/p\le\|x\|-v(x_{[0]})$
on each $\tau^\pm,A_i,\lambda_\pm$ separately. Their powers only
multiply $Y(x)$ by a field constant.

If $r>24\mathcal D\eta$, the contribution of $\beta_i^-$ in the
trace is small. More precisely \eqref{eq:trtarget} gives
\[
 v((\widetilde S_i/\widetilde C)_{[0]})\ge r-158\epsilon_0,\qquad
 \|\widetilde S_i/\widetilde C\|\le r+316\epsilon_0 .
\]
Since $\|\beta_i^-\|\le-r+4\mathcal D\eta$,
$v(\beta^+_{i,[0]})\ge r-2\eta$ and
$\|\beta_i^+\|\le r+4\eta$. Hence $\|1/\beta_i^+\|\le-r+8\eta$.
Subtract the two trace identities. Their difference has size at most
$r-r/\mathcal D+316\epsilon_0$, again greater than the upper bound
on the two smaller terms. Dividing by $\beta_2^+$ gives
\begin{equation}\label{eq:trclose}
 \|Z^{++}-1\|\le-r/\mathcal D+12\eta<-r/(2\mathcal D).
\end{equation}

\subsection{Vanishing and the common zero}
For each sign pair, \eqref{eq:trY} bounds the value of its factor in
\eqref{eq:trtest}, divided by $p$, by
\[
 \frac{b_0}{p}(2r+7\mathcal D\eta)+12E\eta .
\]
If $r>24\mathcal D\eta$ we improve the bound for the pair $(+,+)$
to $-r/(6\mathcal D)$. Write $Z^{++}=1+_W(x_0,x_1)$.
The polynomial
\[
 (1+x_0)^{pE}P\big(1+x_0,Y(1+_W(x_0,x_1))\big)
\]
has no monomial of weight below $N$ in weights $1,p$.
In fact terms containing $x_1$ have weight at least $p$.
With $x_1=0$ the second component of the sum is
\[
 -\sum_{j=1}^{p-1}\frac{\binom pj}{p}x_0^j
 =\sum_{j=1}^{p-1}\frac{(-1)^j}{j}x_0^j
 \quad\text{in characteristic }p ,
\]
since $\binom{p-1}{j-1}\equiv(-1)^{j-1}\pmod p$.
The denominator $(1+x_0)^p$ is one modulo $x_0^N$, so the second
argument is $-\log(1+x_0)$ to this order.
Substitute $\zeta=\log(1+x_0)$ in \eqref{eq:trjet}.
The identity $\exp(\log(1+x_0))=1+x_0$ follows over $\Q$ by
$(1+x_0)f'=f$, $f(0)=1$, which determines the coefficients recursively.
In degrees below $N$ all denominators are prime to $p$.
This proves the weight assertion. By \eqref{eq:trclose},
$v(x_0)<-r/(2\mathcal D)$ and $v(x_1)<-pr/(2\mathcal D)$.
Thus $v(1+x_0)=0$ and each monomial contributes at most
$-Nr/(2\mathcal D)$. Now $N/p\ge1/3$ gives the improvement.

The prefactor contributes at most
$4m_0\cdot80\epsilon_0/p\le321\mathcal D\eta$ after division by $p$.
For $r>24\mathcal D\eta$ the net coefficient of $r/\mathcal D$ is at
most $-1/6+6/100<-1/10$. Otherwise use all four ordinary bounds and
$4(2r+7\mathcal D\eta)/(100\mathcal D)\le 3\eta$.
Since $48E=24000\mathcal D$, both cases give
\[
 v(G_P)/p\le -r/(10\mathcal D)+50000\mathcal D\eta
 \le-5\alpha+K\delta .
\]
For the final comparison use $T/(10\mathcal D)\ge10^{16}\mathcal D$
and $5\cdot10^7\mathcal D T\le10^{25}\mathcal D^3$.
Together with \eqref{eq:trpower} this proves \eqref{eq:chaincriterion}.
We conclude $\pi(G_P)=0$ for every $P\in\mathcal V$.

At $\pi$ all first-component relations hold, so
$\widehat H_{i,[0]}=4\Delta_{i,[0]}H_{i,[0]}$ there. Since
$\pi((F_*)_{[0]})\ne0$, the factor $\pi(\widehat B_{[0]})$ is
nonzero. Choose the two square roots in $\overline{\F}_p$ and evaluate
\eqref{eq:trtest}. One sign pair must give a point $(x,y)$ annihilated
by every $P\in\mathcal V$. Otherwise the product of the four nonzero
linear functionals on $\mathcal V$ would be a nonzero polynomial
vanishing everywhere. This is impossible over an infinite field,
by induction on the number of variables and the univariate root bound.
Here $\overline{\F}_p$ contains the $p^j$ distinct roots of
$X^{p^j}-X$ for every $j\ge1$.

Evaluation at $(x,y)$ on the space of bidegrees at most $(b_0,E)$
therefore factors through the map $P\mapsto P(\exp \zeta,-\zeta)\bmod \zeta^N$,
whose kernel is $\mathcal V$. Extend the induced functional to a
linear functional $\mathcal L$ on $\overline{\F}_p[\zeta]/(\zeta^N)$ by
completing a basis. Then
\[
 R(s)=\mathcal L\left(\sum_{j<N}\frac{s^j\zeta^j}{j!}\right),\qquad
 R^{(j)}(a)=\mathcal L(\zeta^j\exp(a\zeta))=x^a(-y)^j
 \quad(0\le a\le b_0,\ 0\le j\le E).
\]
The last identity uses $X_1^a(-X_2)^j$ and
$(\exp \zeta)^a=\exp(a\zeta)\bmod \zeta^N$ by the binomial theorem.
Thus $R(s+1)-xR(s)$ has a zero of multiplicity at least $E+1$
at each of $0,\ldots,b_0-1$, since $E<p$. These points are distinct,
and $b_0(E+1)>N$ by $p>10^6\mathcal D^2$. Its degree is less than $N$,
so this polynomial vanishes identically. Now $R(0)=1$ and comparison of
leading coefficients gives $x=1$. Hence $\beta_{1,[0]}^\sigma$ and
$\beta_{2,[0]}^\tau$ are equal at the chosen signs.
Formula \eqref{eq:trpoly} forces $\pi(\mathcal J_{[0]})=0$, a
contradiction. This proves Proposition~\ref{prop:rel}.\hfill$\square$

\section{Bounding the parameter}\label{sec:param}

\begin{proposition}\label{prop:param}
For a repetition satisfying $L\le Zh$, we have $\log(1+k)\le Z^{1/4}$.
\end{proposition}

We regard the two paths from $(1,1,1)$ as giving polynomials in an indeterminate $K$. We first separate them coefficientwise modulo $81$. We then bound their order of contact at $K=-1$ by recording the lengths of a few long segments in the exponents of a Laurent polynomial. The order controls the size of an integral parameter where the polynomials agree.

\subsection{Paths and segments}
Write the successive maxima as $x_0=1$, $x_1=K+2$, $\ldots$, $x_N$. At a step after $x_1$ write $x_r$ for the entry retained with $x_i$ and $x_b$ for the entry discarded. Thus
\begin{equation}\label{eq:parstep}
 x_{i+1}=3(K+1)x_i x_r-K(x_i+x_r)-x_b,\qquad r,b<i .
\end{equation}
Both initial ones have index zero and are interchangeable. We call $x_r$ the anchor. After this step the next anchor is either $x_r$ again or $x_i$. A segment consists of all consecutive steps with a given anchor, ending at a change or at the end of the path. By Section~\ref{sec:descent} a repetition gives distinct paths. Denote their terminal polynomials by $P_1,P_2$ and put $G=P_1-P_2$.

Give $x_0,x_1$ weights $1,2$ and add the weights of the two retained entries at each step. An entry of weight $n$ has degree at most $n-1$ by \eqref{eq:parstep}, since weights of successive maxima increase strictly. Its value at $k$ is at least $(k+2)^{n-1}$ by \eqref{eq:growth}. As $3(k+1)\le(k+2)^2$, the hypothesis of Proposition~\ref{prop:param} gives a common upper bound
\[
 d=2Z+1
\]
for all weights. In particular $N\le d-1$ on either path.

For a segment of length $q$ let $a$ be the anchor weight and $b'$ the weight of the maximum at its start. We have $b'\ge a$. The terminal weight is $b'+qa$ and, if the path continues, the next anchor has weight $a'=b'+(q-1)a\ge qa$. Thus the product of the segment lengths on each path is at most $d$. The next segment starts with maximum of weight $a'+a$, so two changes at least double the anchor weight. There are at most $2+2\log_2 d<10\log(2d)$ segments per path.

\subsection{Separation of the polynomials}
\begin{lemma}\label{lem:parsep}
For distinct paths, $G\not\equiv0\pmod{81}$ in $\Z[K]$.
\end{lemma}
\begin{proof}
Modulo $3$, the degree of $x_i$ is $i$ and its leading coefficient is $\sigma_i=(-1)^{i-1}$ for $i\ge1$, by \eqref{eq:parstep}. We may therefore suppose both depths equal $N$ and the terminal polynomials equal modulo $3$. Let the last different decision about changing the anchor occur in generating $x_{j+2}$. On the first path take $r=j$ and on the second $r=p<j$. Align the two triples by pairing the latest entries, the two anchors and the two discarded entries. The index pairs are $(j+1,j+1)$, $(j,p)$
and $(p',j)$ with $p,p'<j$. The step producing $x_2$ has no choice, so
$j\ge1$. After this step the decisions agree, so each subsequent operation has corresponding inputs.

Initially the three differences modulo $3$ have degrees at most $j$, by cancellation of the leading terms at $j+1$. The anchor and discarded differences have coefficients $\sigma_j,-\sigma_j$ at $K^j$. All differences continue to have degree at most $j$. Indeed the first difference exceeding this degree would be the unique one of highest degree and would be retained at the next step. The linear recurrence modulo $3$ would then increase the highest degree by one at every step, contradicting terminal equality. Consequently at each step from the different decision onwards the two retained differences have opposite coefficients at $K^j$. These coefficients are nonzero at the first such step and remain so, since one of the two retained entries is retained again. In particular $j\ge2$, since at $j=1$ both copies of $x_2$ would be identical.

Let $l$ be the last index at which the anchor changes, with the convention that the change to $x_l$ generates $x_{l+2}$, and put $l=j$ if there is no later change. Set
\[
 e=l-j,\qquad s=N-l-1\ge1 .
\]
The final anchors have index $l$ on both paths if $e>0$, and indices $l,p$ if $e=0$. Put $w=K^{-1}$, replace only the multiplier $3$ in \eqref{eq:parstep} by $Yw^l$, and leave the initial labels unchanged. The normalized entries $Z_i=w^i x_i$ satisfy
\begin{equation}\label{eq:parnorm}
 Z_{i+1}=-Z_i-w^{i-r}Z_r-w^{i+1-b}Z_b
             +Yw^{l-r}(1+w)Z_iZ_r .
\end{equation}
These are integral polynomials in $w,Y$ since $r\le l$. Through $Z_{l+1}$ we have $r<l$, so $[w^0]Z_i=\sigma_i$ for $1\le i\le l+1$ and $[Y^a]Z_i=O(w^a)$. Here and below $O(w^t)$ denotes divisibility by $w^t$, and we now calculate modulo $3$.

For corresponding entries of different indices use the larger index on both sides for normalization, multiplying the smaller normalized entry by the missing power of $w$. The larger anchor index is initially $j$ and thereafter stays fixed
or becomes the index of the previous maximum. Write $\Delta$ for first minus second. In each paired position
(maximum, anchor or discarded entry), with indices $i',i''$, use
$i=\max(i',i'')$ and $D_i=w^i(x_{i'}^{(1)}-x_{i''}^{(2)})$.
The position specifies the pair even if two positions have the
same larger index. Starting with the aligned triple and through $Z_{l+1}$, we have
\begin{equation}\label{eq:pardiff}
 [Y^0]D_i=O(w^{i-j}),\qquad
 [Y^a]D_i=O(w^{e+a-1})\quad(a\ge1).
\end{equation}
The first assertion is the degree bound modulo $3$. At and before the generation of $x_{j+1}$ every occurrence of $Y$ costs at least $l-(j-1)=e+1$ powers of $w$, proving the second assertion initially. In \eqref{eq:parnorm} use the larger aligned indices for $r,b$ as well. The linear terms preserve the second bound. In the product difference
\[
 Yw^{l-r}(1+w)\big(D_i Z_r^{(1)}+Z_i^{(2)}D_r\big)
\]
each $Z$ uses the larger index of its pair. The constant term in $Y$ of either difference supplies, with $w^{l-r}$, at least $e$ powers of $w$ since $i\ge r\ge j$. A positive degree in that difference uses the inductive bound and $l-r\ge1$. The other factor supplies one power of $w$ per additional $Y$. This proves \eqref{eq:pardiff}.

On each side let $B$ be the final anchor normalized at $l$, and write
\[
 X=Z_{l+1},\qquad M=-1+Y(1+w)B,\qquad W_t=Z_{l+1+t}.
\]
The final $s$ steps on each path give
\begin{equation}\label{eq:parfinal}
 W_s=M^s X-wM^{s-1}B+\mathcal R,\qquad
 \mathcal R=O(w^2),\quad \Delta\mathcal R=O(w^{e+2}).
\end{equation}
Indeed $\Delta B,\Delta X,\Delta M=O(w^e)$. At the first step the discarded term has factor $w^{l+2-b}$ with $b\le l$, and its difference is $O(w^{e+2})$ by \eqref{eq:pardiff}. At the step from $W_t$ for $t\ge1$ the additive terms are $-w^{t+1}B-w^2W_{t-1}$. Hence $\Delta W_t=O(w^e)$ by induction. Each omitted term is divisible by $w^2$ and its difference by $w^{e+2}$, properties preserved on multiplying by $M$.

First suppose $e\ge1$. Put $\sigma=\sigma_l$, $M_0=-1+\sigma Y$. By \eqref{eq:pardiff},
\[
 \Delta B=w^e(\alpha+\beta Y)+O(w^{e+1}),\qquad
 \Delta X=w^e\gamma Y+w^{e+1}P(Y)+O(w^{e+2}),\qquad \deg P\le2 .
\]
Here $\alpha\ne0$ is the coefficient at $K^j$ of the anchor difference modulo $3$. We have $\gamma=-\beta-\sigma\alpha$. Indeed in generating $x_{l+1}$ the other retained difference has coefficient $-\alpha$ at $K^j$. Thus in \eqref{eq:parnorm} its constant term in $Y$ times $w^{l-r}$ starts with $-\alpha w^e$, giving $-\sigma\alpha$ at $w^eY$ in the product term. The contribution from $D_l$ in that product has an extra $w^{l-r}$, and among the linear terms only $-Z_l$ can contribute at $w^eY$.

Since $X$ has constant term $-\sigma$ in $w$, \eqref{eq:parfinal} yields
\[
 [w^e]\Delta W_s=M_0^{s-1}Y\big(M_0\gamma-s\sigma(\alpha+\beta Y)\big).
\]
If $3\nmid s$, vanishing of the bracket would give $\gamma=-s\sigma\alpha=s\beta$, hence $\beta=-\sigma\alpha$ and $\gamma=0$, a contradiction. If $3\mid s$ and $\gamma\ne0$, the bracket has nonzero constant term. In either case some coefficient of $Y$ or $Y^2$ is nonzero. In the remaining case $3\mid s$, $\gamma=0$, so $\alpha+\beta Y=-\alpha M_0$. In characteristic three $\Delta(M^s)=O(w^{3e})=O(w^{e+2})$. This time \eqref{eq:parfinal} gives
\begin{align*}
 [w^{e+1}]\Delta W_s
 &=M_0^sP(Y)-M_0^{s-2}\big(M_0+(s-1)\sigma Y\big)(\alpha+\beta Y)\\
 &=M_0^{s-1}\big(M_0 P(Y)-\alpha\big).
\end{align*}
The last bracket has degree at most three and is nonzero at the root of $M_0$. Multiplication by $M_0^{s-1}$ preserves the least nonzero $Y$-degree.

If $e=0$, the two anchors have constant terms $\sigma_l,0$ in $w$. For $3\nmid s$ the coefficient of $Y$ in $[w^0]\Delta W_s$ is nonzero by \eqref{eq:parfinal}. For $3\mid s$ both powers $M^s$ equal $(-1)^s$ modulo $Y^3$. Dividing $[w]\Delta W_s$ by $(-1)^s$ therefore gives, modulo $Y^3$,
\[
 [w]\Delta X-\frac{\sigma_l}{-1+\sigma_l Y}.
\]
The polynomial $[w]\Delta X$ has degree at most one, so the coefficient of $Y^2$ is nonzero.

In every case a coefficient of $w^aY^b$ survives modulo $3$, with $0\le a\le e+1<l$ and $0\le b\le3$. In the integral expansion substitute $Y=3w^{-l}$ to recover $w^N G(w^{-1})$. Any other monomial giving exponent $a-bl$ must have larger $Y$-degree since $a'-b'l=a-bl$ with $b'<b$ would imply $a'\le a-l<0$.
Terms with $b'>b$ contribute multiples of $3^{b+1}$. Thus the resulting coefficient has $3$-adic valuation exactly $b$. This proves the lemma.
\end{proof}

\subsection{Exponents contributed by long segments}
All auxiliary notation is local from here on. Select any $R\le8$ whole segments from the two paths together, with lengths $Q=(q_1,\ldots,q_R)$. For $R=0$ the empty vector has norm zero. Let $s_0$ count the unselected steps after $x_1$ on both paths together. Set
\[
 H=1000(s_0+R+2),\qquad \Lambda=\lceil\log_3(16d)\rceil,\qquad
 J=\ord_{K=-1}G .
\]
The order $J$ is finite by Lemma~\ref{lem:parsep}. For a Laurent indeterminate $X$ put
\[
 A=X+X^{-1},\quad S=X-X^{-1},\quad W=S^2(A-2),\quad
 f(X)=W^{4RB}G(-A)=\sum_n c_n X^n ,
\]
where $B$ is any positive integer. Write $\nu$ for the $3$-adic valuation with $\nu(0)=+\infty$. The radius of a Laurent polynomial will mean the largest absolute value of an exponent in its support, with radius zero for the zero polynomial.

\begin{lemma}\label{lem:parsupport}
We have $\min_n\nu(c_n)\le3$ and $f$ has radius at most $d+12RB$. Whenever $\nu(c_n)<B$ there is an $a_n\in\Z^R$ such that
\begin{equation}\label{eq:parsupport}
 \|a_n\|_\infty\le \nu(c_n)+1,\qquad |n-a_n\cdot Q|\le BH .
\end{equation}
\end{lemma}
\begin{proof}
Divide $G$ by the largest power of $3$ common to its coefficients and reduce modulo $3$. The highest degree gives a unique highest exponent after substituting $-A$, and $W$ is nonzero modulo $3$. This proves the first assertion using Lemma~\ref{lem:parsep}. The radius bound follows from $\deg G<d$ and the radius three of $W$.

Replace $3$ in \eqref{eq:parstep} by an indeterminate $z$, again keeping the initial entries unchanged. At $K=-A$ one exchange of $u$ across $x,y$ gives
\[
 A(x+y)-u+z(1-A)xy .
\]
For one selected segment of length $q$ and anchor $y$, temporarily denote its successive maxima by $t_0,\ldots,t_q$ and the first discarded entry by $t_{-1}$. Put $V=z(1-A)y$ and $D=A+V$. Then $t_{j+1}=Dt_j-t_{j-1}+Ay$. Treat $V$ initially as independent and take $\lambda+\lambda^{-1}=D$ with constant term $\lambda(0)=X$ in $\Q(X)[[V]]$. Define
\[
 U_j=\frac{\lambda^{j+1}-\lambda^{-j-1}}{\lambda-\lambda^{-1}}\qquad (j\ge-1).
\]
We have $U_{-1}=0$, $U_0=1$, and $U_{j+1}=DU_j-U_{j-1}$, so the solution is
\begin{equation}\label{eq:parU}
 t_j=U_jt_0-U_{j-1}t_{-1}+A\,\frac{U_j-U_{j-1}-1}{D-2}\,y
 \qquad (j\ge0).
\end{equation}
Indeed the last multiplier is zero at $j=0$, equals $A$ at $j=1$, and satisfies the recurrence with added term $A$. We use $j=q,q-1$, including $j=0$ when $q=1$.

For each of the three multipliers in \eqref{eq:parU}, take $[V^a]$ and multiply by $(1-A)^a W^{4(a+1)}$. We claim that the result has the form
\begin{equation}\label{eq:parcentre}
 \sum_{\epsilon=-1}^1 X^{\epsilon q} H_\epsilon(X),
 \qquad H_\epsilon\in\Z[X,X^{-1}]\ \text{of radius at most }100(a+1).
\end{equation}
To see this, put $\lambda=X+T$. Then $ST=VX+VT-T^2$, which determines $T$ with zero constant term uniquely. For $a\ge1$, $S^{2a-1}[V^a]T$ is integral Laurent of radius at most $2a$. The first numerator is $X$. Subsequently the linear term adds one factor $S$, while in the quadratic term the two radii add. The same bound holds for the coefficients of positive degree of $\lambda^{-1}=D-\lambda$ in $V$. Thus for every integer $r\ge0$ the $V^a$ coefficients of $(\lambda/X)^r$ and $(X\lambda^{-1})^r$ have integral numerators of radius at most $4a$ over $S^{2a}$, by expanding the factors. Each positive index $b$ uses radius at most $2b+2$ after normalization and padding to $S^{2b}$.

The reciprocal of $\lambda-\lambda^{-1}$ has $V^a$ coefficient with integral numerator of radius at most $4a$ over $S^{2a+1}$. Indeed expand geometrically after removing the constant term $S$ as a factor. Each coefficient of positive index $b$ of $(\lambda-\lambda^{-1})/S$ has denominator $S^{2b}$ and numerator of radius at most $2b$. Also $[V^a](D-2)^{-1}=(-1)^a/(A-2)^{a+1}$. Hence the denominator powers needed in \eqref{eq:parU} are at most $2a+1$ for $S$ and $a+1$ for $A-2$. The extracted powers have exponents $\pm(j+1)$ or $\pm j$, within one of $\pm q$, or exponent zero for the constant summand. After accounting for the shift, $A$, $(1-A)^a$ and the extra factors of $W^{4(a+1)}$, the radius is at most $4a+2+a+12(a+1)$. This proves \eqref{eq:parcentre} with integral coefficients.

Now follow either path. After $r$ selected segments and $s$ individual unselected steps, for each current entry $x$ every exponent of
\[
 W^{4r(j+1)}[z^j]x
\]
is of the form $a\cdot Q+e$ with
\begin{equation}\label{eq:parpath}
 \|a\|_\infty\le j+1,\qquad |e|\le(2+s+120r)(j+1),
\end{equation}
using zero coordinates for segments not yet traversed. This is true initially. At an individual step, for the product term the two indices add to $j-1$, so their indices increased by one add to $j+1$. This accounts for all factors of $W$ as well as both bounds. The multipliers $A,1-A$ add at most one to the radius.

At a selected segment the $V^b$ term in \eqref{eq:parU} contributes $b$ anchor factors and one input entry, with $z$-indices summing to $j-b$. Increasing each index by one gives sum $j+1$ again. For the segment itself \eqref{eq:parcentre} contributes a new coordinate $0$ or $\pm1$ and error at most $100(b+1)$. Padding $W^{4(b+1)}$ to $W^{4(j+1)}$ costs at most $12(j+1)$ more. The unchanged anchor may also be padded directly. This proves \eqref{eq:parpath}.

Each $[z^j]x$ itself is integral Laurent by the exchange formula. Upon setting $z=3$, a coefficient of valuation $b<B$ must receive a contribution with $j\le b$ on one path. For this term we may pad the power of $W$ in \eqref{eq:parpath} to $4RB$, increasing the error by at most $12RB$. Since $(2+s_0+120R)B+12RB\le BH$, this gives \eqref{eq:parsupport}.
\end{proof}

\subsection{Isolating a coefficient in a congruence class}
Choose the integers
\begin{equation}\label{eq:parB}
 B_0=8,\qquad B_j=10(\Lambda+1)B_{j-1}\big(j!\,B_{j-1}^{\,j}\big)^2
 \quad(1\le j\le R),\qquad B=B_R .
\end{equation}
Let $M$ be the least power of three strictly exceeding $4BH(R+1)!(B+4)^R$.

\begin{lemma}\label{lem:parord}
With these choices,
\[
 J<(M+1)B\le16H(R+1)!\,B^2(B+4)^R .
\]
\end{lemma}
\begin{proof}
The second inequality follows from the minimality of $M$. If $d\le(M+1)B$ the first follows from $J\le d-1$. Otherwise $d+12RB<2d$, since $M>12R$. Choose $n_0$ with $\nu(c_{n_0})\le3$ by Lemma~\ref{lem:parsupport} and fix a corresponding $a_{n_0}$. Consider all other exponents $n$ of $f$ in the same class modulo $M$. Write $\delta_n=n-n_0$ and call $a=\nu(\delta_n)$ the level of $n$. Since $0<|\delta_n|<4d$, we have $0\le a\le\Lambda$. Whenever $\nu(c_n)<B$, choose vectors as in \eqref{eq:parsupport} and put
\[
 v_n=a_n-a_{n_0},\qquad \delta_n=v_n\cdot Q+e_n,\qquad
 |e_n|\le2BH,\qquad \|v_n\|_\infty\le\nu(c_n)+5\le B+4 .
\]
In particular $v_n\ne0$ since $0<|\delta_n|$ is a multiple of $M>2BH$.

Suppose $v_{n_1},\ldots,v_{n_j}$ are independent with norms at most $T\le B+4$. For any $v_n$ in their rational span we claim
\begin{equation}\label{eq:parrank}
 \nu(\delta_n)\ge\min_{1\le i\le j}\nu(\delta_{n_i})
                       -\lfloor\log_3(j!T^j)\rfloor .
\end{equation}
Choose $j$ coordinates on which the columns $v_{n_i}$ have
nonzero determinant $b$. Let $b_i$ be the same determinant with
column $i$ replaced by $v_n$. Expanding that column in the given
basis shows that $b_i/b$ is its $i$th coefficient, since repeated
columns give zero. Thus $b v_n=\sum_i b_i v_{n_i}$. The $j!$ products
in each determinant give $0<|b|\le j!T^j$ and $|b_i|\le j!(B+4)^j$. Then $b\delta_n-\sum_i b_i\delta_{n_i}$ is divisible by $M$, and the errors bound its modulus by $2BH(j+1)!(B+4)^j<M$. It vanishes, proving \eqref{eq:parrank}.

In what follows, a defined vector is one of these $v_n$, for
$n\ne n_0$, $n\equiv n_0\pmod M$ and $\nu(c_n)<B$. In particular
the initial zero span contains no defined vector.
We construct a polynomial $P(U)\in\Q[U]$ of degree $p$ satisfying
\begin{align}
 &8+p\Lambda\le B,\qquad 3^{p\Lambda}P\in\Z[U],\qquad P(n_0)=1,\nonumber\\
 &\nu(c_n P(n))\ge4\qquad(n\ne n_0,\ n\equiv n_0\pmod M).
 \label{eq:parfilter}
\end{align}
Begin with $P=1$. The factors used will be
\[
 F_i(U)=1-\big((U-n_0)/3^i\big)^2,\qquad 0\le i\le\Lambda .
\]
At level $a>i$ the factor is a $3$-adic unit. At $a=i$ it has valuation at least one since every unit square is one modulo three. At $a<i$ its valuation is $-2(i-a)$. The denominator bound in \eqref{eq:parfilter} is automatic at every stage.

At the start of round $j$ let $w'$ be the lower endpoint of the levels already treated, initially $\Lambda+1$. Assume $8+p\Lambda\le B_{j-1}$, where $p$ is the degree at the start of the round. All exponents at levels $\ge w'$ already satisfy the required valuation. Among the remaining exponents consider those with $\nu(c_n)<4+p\Lambda$. If there are none, the denominator bound proves \eqref{eq:parfilter}. Otherwise choose one, $n_j$, of largest level $u$. All levels strictly between $u$ and $w'$ satisfy the bound and will only encounter unit factors. We have
\[
 \|v_{n_j}\|_\infty\le (3+p\Lambda)+5\le B_{j-1}.
\]
The representatives are independent. Indeed the first vector is nonzero, and we maintain that any defined vector in the span of the earlier representatives has level at least $w'$. Thus the new vector at $u<w'$ increases the rank. Define
\[
 D_j=j! B_{j-1}^j,\qquad
 w=\max\{0,u-\lfloor\log_3 D_j\rfloor\}.
\]
The representative levels strictly decrease and the $B_i$ increase. Hence \eqref{eq:parrank} with $T=B_{j-1}$ gives level at least $w$ for every defined vector in the enlarged span, as required for the next round.

For $i=u,u-1,\ldots,w$ multiply $P$ by $F_i^{b_i}$, where
\[
 b_i=4+p\Lambda+\sum_{v=i+1}^u 2(v-i)b_v .
\]
Here $p$ stays fixed at the initial degree for this round. At level $i$ the previous polynomial costs at most $p\Lambda$ in valuation and the higher factors of this round cost exactly the sum. Since $c_n$ is integral, the new valuation is at least four. All later factors are units there.

The recursion gives $b_i\le(4+p\Lambda)4^{u-i}$. At distances zero and one the multipliers are $1$ and $3$. For distance at least two the induction follows by dividing by $(4+p\Lambda)4^{u-i}$ and using
\[
 4^{-2}+\sum_{t\ge1}2t\,4^{-t}=\frac1{16}+\frac89<1 .
\]
Thus the new degree $p'$ satisfies
\[
 p'=p+2\sum_{i=w}^u b_i
 \le p+(4+p\Lambda)4^{u-w+1}
 \le p+4(4+p\Lambda)D_j^2 .
\]
In particular $8+p'\Lambda\le B_{j-1}(1+4\Lambda D_j^2)\le B_j$. Replace $w'$ by $w$ and continue. After at most $R$ rounds all defined vectors lie in the span if the procedure has not stopped earlier. Their levels are then at least the final $w$ and have all been treated. All exponents with $\nu(c_n)\ge B$ meet the bound by the denominator estimate. For $R=0$ there can be no other exponent of valuation below $B$ in the class, so $P=1$ suffices. This establishes \eqref{eq:parfilter}.

Finally let $\mathcal D=X\,d/dX$ on Laurent polynomials, and take the projection to
\[
 \mathcal R=\Z[X,X^{-1}]/(X^M+1).
\]
In this quotient $\tau=1-X-X^{-1}$ satisfies
$\tau^M\equiv1-X^M-X^{-M}=3\equiv0\pmod3$ by the choice of $M$. Monic division by $(K+1)^J$ in $\Z[K]$ gives $\tau^J\mid f$ before projection. Each application of $\mathcal D$ lowers the guaranteed power of $\tau$ by at most one. If $J\ge(M+1)B$, then $J-i\ge MB$ for $0\le i\le p$, whence each $\mathcal D^i f$, differentiated before projection, maps into $3^B\mathcal R$. Thus the image of $P(\mathcal D)f$ in $\Q\otimes_\Z\mathcal R$ belongs to $3^{B-p\Lambda}\mathcal R$.

The quotient is free over $\Z$ on $1,X,\ldots,X^{M-1}$ by monic division and $X^{-1}=-X^{M-1}$. Since $\mathcal D X^n=nX^n$, the coefficient in the class of $n_0$, up to an overall sign, is
\[
 \sum_{n\equiv n_0\bmod M}(-1)^{(n-n_0)/M} c_nP(n).
\]
Its valuation is at most three by \eqref{eq:parfilter}, as only the term at $n_0$ has valuation below four. This contradicts $B-p\Lambda\ge8$.
\end{proof}

\subsection{Integral roots and the choice of segments}
\begin{proof}[Proof of Proposition~\ref{prop:param}]
Set $t=K+1$ and $\rho=1/(32d^2)$. For a polynomial in $t$ put
$\|\sum_i c_i t^i\|_\rho=\sum_i |c_i|\rho^i$.
Convolution gives $\|fg\|_\rho\le\|f\|_\rho\|g\|_\rho$.
A root exchange takes the form
\[
 u'=x+y-u+t(3xy-x-y).
\]
As long as all entries have norm at most two, the correction has
norm at most $16\rho$. Subtracting either retained entry shows that
the greatest pairwise distance in this norm increases by at most
$16\rho$. Starting at $(1,1,1)$ and counting the first exchange to
$K+2$, the new entry at step $i$ is within $16i\rho$ of either
retained entry. Thus all entries stay within
$16\rho\sum_{i=1}^{d-1}i<1/4$ of one, closing the induction.
For $g_J=[t^J]G(-1+t)$ this gives
$|g_J|\rho^J\le\|G(-1+t)\|_\rho<1$.
The integral polynomial $t^{-J}G(-1+t)$ has nonzero constant term $g_J$ and root $1+k$. Hence $1+k$ divides $g_J$, and
\[
 \log(1+k)\le\log|g_J|\le J\log(32d^2).
\]

Select the eight longest segments on the two paths together, or all
if fewer. The product of all lengths is at most $d^2$, so every
unselected segment has length at most $d^{2/9}$. For $x=\log(2d)$
we have $s_0\le20xd^{2/9}$, hence $H\le50000xd^{2/9}$. Since
$d=2Z+1$ and $\log_2 Z=900\cdot10^{18}$,
\[
 \log Z>2^{68},\qquad x<2^{70},\qquad\Lambda<2^{71}.
\]
Using $10(\Lambda+1)(8!)^2<2^{108}<\exp(110)$ in \eqref{eq:parB}
gives $\log B_j\le110+17\log B_{j-1}$. Thus
$\log B\le17^8(3+110/16)<10^{11}$. As $B+4\le2B$ and
$\log(32d^2)\le5x$, Lemma~\ref{lem:parord} gives
\[
 \log(1+k)\le d^{2/9}\big(16\cdot50000\cdot9!\cdot2^8\cdot5x^2 B^{10}\big)
 <d^{2/9}\exp(2\cdot10^{12})<Z^{1/4}.
\]
The last inequality follows from $d<3Z$ and
$(\log Z)/36>2\cdot10^{12}+(2/9)\log3$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:finish}
Let $r_k(m)\ge2$. For $k\ne2$, Proposition~\ref{prop:rel} gives $L\le Zh$. If $k=2$, the two triples of positive square roots from Section~\ref{sec:descent} have the same maximum $\sqrt m$ and remain distinct. Applying the case $k=0$ gives $\tfrac12 L\le Z\log 3$, hence $L\le Z\log9=Zh$.

Proposition~\ref{prop:param} now gives $\log(1+k)\le Z^{1/4}$. Therefore
\[
 L\le Z(\log3+Z^{1/4})<4Z^{5/4},\qquad
 \log_2\log_2m<3+\tfrac54\cdot900\cdot10^{18}<2^{70}.
\]
Here $4/\log2<8$ and $5\cdot900\cdot10^{18}+12<4\cdot2^{70}$.
Since $k<m$, this proves the theorem.\hfill$\square$

\appendix
\section{Finite inequalities for the approximation}\label{sec:cert}
The following SageMath code uses integer arithmetic.
In \texttt{bounds} let $v=x/310500$ and $h/n=\sum_{i=0}^{100}v^i/i!$.
After the first omitted term the successive ratios are at most
$v/102$. Thus
\[
 \frac hn\le e^v\le\frac hn+\frac{v^{101}}{101!(1-v/102)} .
\]
Applying $u\mapsto1-1/u$ gives the two returned fractions.
The letter \texttt{U} denotes $\Theta$, \texttt{V} denotes $\overline W$,
and the last argument of \texttt{check} is the entire factor $\mathcal C_rD^{6-r}$.
The integers \texttt{A,C} are the two coefficients of the order recurrence
multiplied by \texttt{base}. The four outputs give the number $j$ of designated
rows, the floor of $10^{10}$ times the rational lower bound for
the mass ratio, the minimum
excess $t_{10}-W_0-2M$, and the bound $H_{\rm in}$.
\begingroup\small
\begin{verbatim}
from math import factorial
D,S,W,M,U=10**91,900*10**18,4000000,1000000,687250
G,F,V=10**16*D**2,2**1024,100*D*W
def bounds(x):
    y=310500
    h=n=1
    for i in range(1,101):
        h=h*i*y+x**i
        n=n*i*y
    z=101*(102*y-x)
    assert z>0
    return (h-n,h),((h-n)*z+102*x**101,h*z+102*x**101)
def check(j,d,b,a,c):
    n=d+2
    (u,v),_=bounds(W-10)
    (x,y),_=bounds(M-100)
    _,(s,t)=bounds(U+2)
    r=u**(j+1)*x*x*t*10**10//(v**(j+1)*y*y*s)
    assert 1001*(311000-310500)>311000
    assert r**d>1001*70000*50000**2*c*10**(10*d)
    m=j*d
    num=1280*(m+1)*j*V*(311000*m)**m
    den=24999**(m+1)*factorial(d)**j
    assert num<2**b*den
    k=(b+7)//8+4096
    N_in=20*67*16*(a+1)*n
    cost=65537*(N_in+3)*k+2**21*n+10**5
    assert max(cost,10**11*b)<S
    R=100000*d
    base=10**9*R
    least=W
    for i in range(29999,32501):
        H=R*(399985-10*(i+1))//(10*(i+1)) if i<32500 else 0
        assert H==0 or (H>d and 2*H<=R+d)
        A=99999*i*R
        C=100000*(i+1)*(R-H)
        T=W-10
        for step in range(10):
            h=(A*U+(W-340)*base-(base+1000*R)*T)//(base+1000*R+C)
            T+=h
            assert 0<h<U
            assert A*U-C*h+(W-330)*base-(base+1000*R)*T>=10*base
        least=min(least,T-W-2*M)
    assert least>=25558
    assert 12*25000*F*(64*(n+1))**3<2**(8*k-b)
    assert 8*(k-2048)>=b+8192 and k>12048 and n<50000
    assert 30*G*(22*G+R+3)*V<2**1660
    assert 100*(9*V+R*U)*(n+3)<F
    assert max(R*U+161*n*(W+10*U),20*V*G+40*V*G**2+R*U)<2**(k-1)
    assert 60+2*(b+1840)+(127+3*(b+1840))*(102400+1601*2**22)<10**11*b
    print(j,r,least,cost)
for row in [(2,40000,500000,120,2*D**6),(4,32500,925000,160,10**5*D**5),
            (5,26300,980000,180,4*10**7*D**4)]:
    check(*row)
assert 200*D**3*F<2**2048 and 34*10**7*D*2**675<F
assert 4*10**25*(8000*D**6)**2<2**7999 and 8000*D**6<2**1840
assert 5*S+12<4*2**70
\end{verbatim}
\endgroup

\end{document}